\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=14pt,headsep=18pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor}
\definecolor{ink}{RGB}{19,52,76}
\definecolor{link}{RGB}{9,88,100}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Optimal Recovery of Euclidean Lattices from Voronoi Moments},
  pdfauthor={Jianwei Li},
  pdfsubject={Geometry of numbers and inverse problems},
  pdfkeywords={Euclidean lattices, Voronoi cells, moment problems, flat tori, lattice quantization, vonorms}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{extension}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{hybrid}{Theorem}

\newtheorem{facetcor}{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\aff}{\operatorname{aff}}

\newcommand{\cX}{\mathcal X_n}
\newcommand{\cP}{\mathcal P_n}
\newcommand{\cM}{\mathcal M_n}
\newcommand{\pp}{\mathbf p}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\F}{F_{\pp}}
\newcommand{\rel}{\mathcal R}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}{\mathrm{op}}

\title{Optimal Recovery of Euclidean Lattices\\[4pt]from Voronoi Moments}
\author{Jianwei Li}
\newcommand{\authoremail}{lijianweithu@gmail.com}
\date{1 January 2027}

\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \vspace*{0.046\textheight}%
  \begin{center}
  {\LARGE\bfseries\color{ink}\@title\par}
  \vspace{8pt}
  {\large\@author\par}
  \vspace{2pt}
  {\small\ttfamily\authoremail\par}
  \vspace{5pt}
  {\small\@date\par}
  \end{center}%
}
\newcommand{\tocgroup}[1]{%
  \par\addvspace{.72em}\noindent{\color{ink}\bfseries #1}\par\nobreak
  \vspace{.18em}\nobreak}
\newcommand{\tocgroupentry}[1]{\addtocontents{toc}{\protect\tocgroup{#1}}}
\newcommand{\papertoc}{%
  \begingroup\small
  \renewcommand*\l@section{\@dottedtocline{1}{0pt}{2em}}%
  \renewcommand*\@dotsep{6}%
  \tableofcontents\par\endgroup}
\makeatother

\begin{document}
\maketitle

\vspace{9pt}
\begin{abstract}
\linespread{1.08}\selectfont
\setlength{\parskip}{0.48em}
How many moments of the distance between two independent uniform points determine a flat torus up to isometry?

In dimension three the distance distribution determines every flat torus, even when its volume is unknown. The key is to recover both the number and the total area of the Voronoi facets at each distance from the origin. At fixed volume, almost every list of eleven positive orders distinguishes all flat three-tori simultaneously.

At fixed volume in dimension $n\ge3$, the sharp count for recovering almost every flat torus is $N=n(n+1)/2$. Almost every list of $N$ positive orders suffices. For almost every list of $N-1$ orders, the fiber through almost every torus is finite and has positive even cardinality.

In dimension three, suppose we also know the covolume and either the unordered squared lengths of the Voronoi-relevant vectors, one per opposite pair, or the unordered minimum squared lengths in the nonzero classes of $L/2L$. The moments of orders $2,4,6$ then suffice. Omitting any one allows nonisometric examples with seven distinct class minima. Near the body-centered cubic lattice the sharp uniform inverse exponent is $1/4$, even with any fixed finite set of additional positive moments.

We classify the pairs of positive even orders that determine every unit-area planar lattice. We also give sharp counts for adaptive measurements and for recovery with errors and erasures.\par

\end{abstract}

\setcounter{tocdepth}{1}
\clearpage
\pdfbookmark[1]{Contents}{paper.contents}
\papertoc
\clearpage
\tocgroupentry{The moment map and the sharp recovery threshold}
\section{Introduction}\label{sec:intro}
A flat three-torus of fixed volume has five shape parameters. At almost every torus, the first five even moments of the distance between independent uniform points determine these parameters locally. Global recovery requires more information. For every choice of five orders, almost every torus shares its moments with a nonisometric torus.

Six suitably chosen orders determine almost every three-torus of the given volume. Eleven suffice to distinguish \emph{every} pair. We prove that the first count is sharp and find its analogue in every dimension $n\ge3$. The optimal number of fixed orders for universal recovery in dimension three remains open.

\paragraph{The measurements.}
Let $L=B\Z^n$ with $B\in\GL_n(\R)$ and $|\det B|=1$.
The Voronoi cell $V$ at the origin and its radial moment of order $p>0$ are
\begin{equation}\label{eq:moment}
 V=\{x\in\R^n:\norm{x}\le\norm{x-v}\ \text{for all }v\in L\},
 \qquad M_p(L)=\int_V \norm{x}^p\dd x .
\end{equation}
For independent uniform points $X,Y$ on $\R^n/L$, the difference $X-Y$ is uniform. The Voronoi tiling gives it an almost surely unique representative in $V$, uniformly distributed there. The norm of this representative is the intrinsic distance between $X$ and $Y$. Its $p$th moment is therefore $M_p$. In particular, $M_2$ is the mean squared distance to the nearest lattice point. We assume exact measurements and choose the orders in advance unless stated otherwise.

\paragraph{The shape space.}
Bases $B,B'$ define isometric lattices precisely when $B'=UBA$ for some $U\in O(n)$ and $A\in\GL_n(\Z)$. Equivalently, their Gram matrices $Q=B^TB$ and $Q'=B'^TB'$ satisfy $Q'=A^TQA$. Set
\[
 N=\frac{n(n+1)}2,\qquad d=N-1,\qquad
 \cP=\{Q\in\Sym_n(\R):Q>0,\ \det Q=1\}.
\]
The shape space $\cX$ is the quotient of the $d$-dimensional manifold $\cP$ by integral congruence. A set is \emph{null} if its lift to $\cP$ is null in smooth coordinates, or equivalently for the invariant measure class. A \emph{conull} set has null complement. For lists of orders we use Lebesgue measure on $(0,\infty)^k$. Define the moment map by
\[
 \F:\cX\longrightarrow\R^k,\qquad
 \F(L)=(M_{p_1}(L),\ldots,M_{p_k}(L)),\qquad \pp=(p_1,\ldots,p_k).
\]
We identify $L$ with its isometry class. Dimension one has a single shape. Any known covolume $c$ reduces to the unit case by replacing $L$ with $c^{-1/n}L$, which multiplies the integral in \eqref{eq:moment} by $c^{-1-p/n}$.

\subsection{Universal recovery and the generic threshold}

\begin{extension}[Universal recovery in dimension three]\label{th:three}
The distribution of the intrinsic distance between two independent uniform points determines every flat three-torus up to isometry, even at unknown volume. At fixed volume, almost every list of eleven positive orders distinguishes \emph{all} flat three-tori simultaneously.
\end{extension}

To our knowledge, this is the first proof that the distance distribution, also called the \emph{Voronoi spherical CDF}, determines every three-dimensional lattice up to isometry. The proof recovers the following finite data from the distribution.

\begin{facetcor}[Recovery from facet distances, counts and areas]\label{cor:facets}
Let $L\subset\R^3$ have full rank and arbitrary covolume. Group the facets of $V(L)$ by the distance $r_i$ of their planes from the origin. In each group record the number $m_i$ of facets and their total area $S_i$, counting both members of each opposite pair. The resulting triples $(r_i,m_i,S_i)$, at most seven in all, determine $L$ up to isometry. Neither facet normals nor individual areas are required.
\end{facetcor}

Why record the areas? The nonisometric lattices in Example~\ref{ex:equal} have the same covolume, the same seven distinct distances and the same counts. At one distance their total facet areas have ratio $57/49$. In Section~\ref{sec:allthree} the area sums help assign lengths to the seven nonzero classes modulo two. The Fano plane argument also handles repeated distances and missing facets.

\paragraph{Almost-everywhere recovery.}
A count of parameters suggests that $d$ moments might suffice. The obstruction is global. Even when the moment map is locally invertible at every point of a fiber, parity can force the fiber to contain several shapes.

\begin{theorem}[Sharp almost-everywhere recovery threshold]\label{th:main}
Let $n\ge3$.
\begin{enumerate}
\item[(i)] For almost every $\pp\in(0,\infty)^{d+1}$ there is an open conull set of shapes $L$ with $\F^{-1}(\F(L))=\{L\}$. Near each such $\F(L)$, the inverse on the image is Lipschitz in local shape coordinates.
\item[(ii)] For every list of $1\le k\le d$ exponents and every measurable conull set $E\subseteq\cX$, almost every $L\in E$ has a distinct $L'\in E$ with $\F(L')=\F(L)$.
\item[(iii)] For almost every $\pp\in(0,\infty)^d$ and almost every $L$, the fiber $\F^{-1}(\F(L))$ is finite and has positive even cardinality. The map $\F$ is a local $C^1$ diffeomorphism at every point of this fiber.
\end{enumerate}
\end{theorem}

In (i) the exceptional set restricts only the shape to be recovered. Its competitors range over \emph{all} shapes. In (ii) even removing a null set of competitors cannot restore uniqueness. For three-tori the threshold $d+1$ is six, while eleven orders suffice for universal recovery by Theorem~\ref{th:three}.

\subsection{Recovery with unordered length data}
At covolume $c$ we use the probability moment $\mu_p=c^{-1}\int_{V(L)}\|x\|^p\dd x$, which satisfies $\mu_p=M_p$ for $c=1$. Two kinds of length data will be useful. The \emph{vonorm} of $\alpha\in L/2L$ is $\nu_L(\alpha)=\min_{w\in\alpha}\|w\|^2$. A \emph{Voronoi-relevant vector} joins the origin to a lattice site across a facet of $V(L)$.

\begin{hybrid}[Three supplementary moments]\label{th:hybrid}
Every three-dimensional lattice is determined up to isometry by its covolume, $\mu_2,\mu_4,\mu_6$, and either of the following multisets.
\begin{enumerate}
\item The seven vonorms of the nonzero classes, without their labels.
\item The squared lengths of the Voronoi-relevant vectors, one per opposite pair of facets, retaining multiplicities.
\end{enumerate}
If any one of $\{2,4,6\}$ is omitted, there are analytic families of pairs of nonisometric unit-covolume lattices with seven distinct vonorms that agree on \emph{both} multisets and the remaining two moments.
\end{hybrid}

A relevant vector has length twice the distance from the origin to its facet plane. Thus the second multiset gives the distances and counts in Corollary~\ref{cor:facets}. The covolume and three moments take the place of the area sums. The proof combines finite reconstruction with polynomial elimination.

Among initial segments of the positive even orders, $2,4,6$ is therefore the shortest that always works with these data. Could a different pair suffice? Corollary~\ref{cor:persistence} excludes a neighborhood of each of the three pairs.

Table~\ref{tab:orders} separates fixed choices of orders from adaptive choices, which may depend on earlier answers. Here \emph{generic} means almost every list of orders. The first and third rows are sharp. The progression can start at any $p_0>0$.

\begin{table}[htbp]\centering\small
\caption{How many moments suffice in dimension three?}\label{tab:orders}\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llccl@{}}
\toprule
Orders & Lattices & Known volume & Unknown volume & Result\\
\midrule
Generic, fixed & Almost all & 6 & 7 & Thms.~\ref{th:main}, \ref{th:scale}\\
Generic, fixed & All & 11 & 12 & Thms.~\ref{th:three}, \ref{th:scale}\\
Adaptive & All & 6 & 7 & Thm.~\ref{th:adaptive}\\
\midrule
$2,4,\ldots,480$ & All & 240 & 240 & Thm.~\ref{thm:explicitorders}\\
$p_0,p_0+2,\ldots$ & All & 254 & 254 & Thm.~\ref{thm:explicitorders}\\
Any distinct positive & All & 731 & 732 & Thm.~\ref{th:order2}\\
\midrule
$2,4,6$ & All with length data & 3 & \textemdash & Thm.~\ref{th:hybrid}\\
\bottomrule
\end{tabular*}
\end{table}

\noindent\textit{Stability.} The four squared lengths in an obtuse superbase are its \emph{singleton} values. The vectors sum to zero, so complementary pairs have opposite sums. The squared lengths of the sums give three \emph{pair} values. Sort the two lists separately. We measure distortion by
\[
 d_{\rm dist}(L,L')=\inf_{T L=L'}\log\max\{\|T\|_{\rm op},\|T^{-1}\|_{\rm op}\}
\]
where $T$ ranges over invertible linear maps carrying one lattice onto the other.

\begin{hybrid}[Sharp uniform stability]\label{th:stability}
Fix a compact subset of the positive definite cone. Consider marked obtuse superbases $(b_0,b_1,b_2,b_3)$ with $b_0=-b_1-b_2-b_3$ and with the Gram matrix of $(b_1,b_2,b_3)$ in this subset. For each, record the two sorted lists, the covolume and $\mu_2$. If $\delta$ is the sup norm distance between two records, then for a constant $C$ depending only on the compact set,
\[
                       d_{\rm dist}(L,L')\le C\delta^{1/4}.
\]
Near any fixed scaling of the body-centered cubic lattice $A_3^*$, one may sort all seven values together or use the facet list of Theorem~\ref{th:hybrid}. The exponent $1/4$ is optimal in every such neighborhood, even at fixed covolume and with any fixed finite set of additional positive moments.
For the family $L_\tau,L'_\tau$ constructed in Section~\ref{sec:stability}, the data gap is $O(\tau^4)$ as $\tau\downarrow0$. The sharp linear lower bound for its distortion is
\[
 \min_{0<\tau\le1/12}\frac{d_{\rm dist}(L_\tau,L'_\tau)}{\tau}
 =12\,d_{\rm dist}(L_{1/12},L'_{1/12})=6\log\lambda\approx0.53421937,
\]
where $\lambda$ is the largest root of $107638h^3-323639h^2+323627h-107638$. Comparing only the seven squared minima under binary class isomorphisms gives the smaller sharp coefficient $6\log(53/50)\approx0.34961345$ on the same interval.
\end{hybrid}

Near $A_3^*$ the four smallest values are precisely the singletons. The exponent is sharp when both lattices vary. With one lattice fixed, the data of Theorem~\ref{th:hybrid} give a linear bound (Proposition~\ref{prop:anchored}). For moments alone, Theorem~\ref{th:bcc} gives the sharp exponent $1/4$ near $A_3^*$ using the first eight even orders at fixed volume or the first nine at unknown volume.
\subsection{The plane and the radial law}

\begin{theorem}[The plane]\label{th:plane}
The pair $(M_2,M_4)$ determines every shape in $\mathcal X_2$. For any fixed $p>0$, almost every planar shape belongs to a positive-dimensional local fiber of $M_p$.
\end{theorem}

At unit covolume the distribution function of squared distance is
\begin{equation}\label{eq:W}
 W_L(u)=\vol\{x\in V(L):\norm{x}^2\le u\},\qquad u\ge0.
\end{equation}
Write $\rel(L)$ for the set of Voronoi-relevant vectors, including both signs. Thus $v\in L\setminus\{0\}$ belongs to this set precisely when $V\cap(v+V)$ is a facet of $V$.

\begin{theorem}[Radial data]\label{th:radial}
For $n\ge2$, $W_L$ determines the multiset of lengths of vectors in $\rel(L)$. This multiset identifies almost every shape in $\cX$ uniquely among all shapes. For every multiset the number of compatible shapes is bounded in terms of $n$ alone.

For almost every list of $2d+1$ positive exponents, simultaneously for all $L,L'\in\cX$,
\[
 \F(L)=\F(L') \quad\Longleftrightarrow\quad W_L=W_{L'} .
\]
\end{theorem}

In dimension three, $2d+1=11$. This reduces Theorem~\ref{th:three} at fixed volume to recovering the lattice from $W_L$, including the case of coincident facet distances.

\subsection{Even powers, planar stability and unknown scale}

A set of full measure can miss every integer list. Nevertheless, one can attain the sharp count of Theorem~\ref{th:main} using only even powers.

\begin{extension}[Optimal even powers]\label{th:even}
For $n\ge3$ there is an increasing list of $2d+1$ positive even integers starting with $2$ such that the following hold.
\begin{enumerate}
\item[(i)] The first $d$ orders give finite regular fibers of positive even cardinality almost everywhere, as in Theorem~\ref{th:main}(iii). The first $d+1$ yield uniqueness and a locally Lipschitz inverse as in Theorem~\ref{th:main}(i).
\item[(ii)] The full list detects equality of the radial laws simultaneously for all pairs. In dimension three the resulting eleven even powers determine every unit-covolume lattice.
\item[(iii)] For the normalized integer bases of Corollary~\ref{cor:integer}, both conclusions in (i) hold with failure probability $O_{n,\pp}(\log(2H)/H)$ against all real shapes.
\end{enumerate}
After each accepted prefix only finitely many even powers fail the next dimension test in Section~\ref{sec:even}. Dropping the requirement to start at $2$ allows selection from any infinite set of positive even integers.
\end{extension}

Real quantifier elimination makes the selection rule effective. We give no practical cost bound. Proposition~\ref{prop:bound} gives an explicit $K_n=n^{O(n)}$ such that any $K_n$ distinct positive orders test equality of laws.

\begin{extension}[Planar powers, stability and scale]\label{th:moreplane}
Let $n=2$.
\begin{enumerate}
\item[(i)] At unit area, $(M_k,M_l)$ identifies every shape whenever $0<k<l$ and $k\le2$. The pair $(M_{42},M_{44})$ fails to be injective.
\item[(ii)] For two unit-area shapes let $\rho$ be the sup norm distance of their sorted conorm triples and $\Delta$ the sup norm distance of their $(M_2,M_4)$ data. For an absolute $C$,
\[
                       \rho\le C(\Delta^{1/3}+\Delta^{1/2}).
\]
The exponents $1/3$ and $1/2$ are sharp as $\Delta\to0$ and $\Delta\to\infty$, respectively.
\item[(iii)] At unknown area, orders $2,4,6$ determine both area and shape for either probability moments or unnormalized Voronoi integrals. Under either convention, any two fixed positive orders leave positive-dimensional local fibers almost everywhere.
\end{enumerate}
\end{extension}

Part (ii) is uniform even for arbitrarily thin lattices (Section~\ref{sec:moreplane}).

\begin{extension}[Unknown covolume]\label{th:scale}
For $n\ge3$, allow the covolume to vary and use the probability moments
\[
 \mu_p(L)=\frac{1}{\vol V(L)}\int_{V(L)}\norm{x}^p\dd x .
\]
The space of lattices up to isometry now has dimension $N$. Theorem~\ref{th:main} holds with $d$ replaced by $N$, so the sharp almost-everywhere count is $N+1$. Almost every list of $2N$ orders separates all unequal laws. One can also choose $2N$ increasing even powers whose prefixes of lengths $N,N+1,2N$ give parity, almost-everywhere uniqueness and simultaneous separation of unequal laws, respectively. In particular, twelve suitable orders determine every flat three-torus of arbitrary volume.
\end{extension}

When volume varies, a torus can collapse to lower dimension while its probability moments stay bounded. Section~\ref{sec:scale} accounts for these limits in the parity argument. It also proves a uniform H\"older inverse estimate on compact families of three-tori for the selected even powers.

\subsection{Further recovery results}
\paragraph{Adaptive orders.} An adaptive policy chooses each order from earlier answers. For $n\ge3$, Theorem~\ref{th:adaptive} recovers every distance law in $d+1$ steps at known volume or $N+1$ at unknown volume. No Borel policy can use fewer even for almost-everywhere recovery. In dimension three these counts are sharp for universal recovery by Theorem~\ref{th:three}.

\paragraph{Fixed orders.} The pair $(26,126)$ determines every unit-area planar lattice, whereas $(26,128)$ fails. Theorem~\ref{th:class} classifies all pairs of positive even orders. In dimension three at fixed volume, the first five even orders give finite fibers of even cardinality almost everywhere. Adding any sufficiently large even order resolves the ambiguity almost everywhere (Theorem~\ref{th:initial}).

Section~\ref{sec:selection} treats orders drawn from any prescribed infinite set. If the parameter space has dimension $b$, the sharp fixed count for almost-everywhere recovery rises from $b+1$ to $b+1+2e+a$ in the presence of $e$ arbitrary errors and $a$ erasures at known positions.

\paragraph{Orthogonal products.} The radial law determines signed sums over complete face flags, grouped by successive increments in squared projection distance (Theorem~\ref{th:flag}). In particular, it gives the total facet area at each distance in any dimension. Orthogonal sums correspond to shuffle products of these data. Factoring them gives universal recovery within the class of orthogonal sums of factors of dimension at most three (Theorem~\ref{th:product}).
\subsection{Related work and proof strategy}
\paragraph{Distance distributions.}
Conway and Sloane \cite{CS} studied Voronoi regions and their second moments in lattice quantization. In the plane, Osting, Marzuola and Cherkaev \cite[Section~2]{OMC} optimize integrals of $f(\norm{x}^2)$ over Voronoi cells for nonincreasing $f$. Our inverse problem asks which choices of $f(t)=t^{p/2}$ determine the lattice.

M\'emoli and Needham \cite{MN} study distances between independent points of a metric measure space. For a flat torus of volume $c$, uniformity of the difference gives the distribution function
\[
 g_L(r)=\frac{\vol(V(L)\cap B_r)}{c},
 \qquad B_r=\{x\in\R^n:\norm{x}\le r\}.
\]
At unit covolume $g_L(r)=W_L(r^2)$. Hamprecht and Agrell \cite[Section~13.5.3]{HA} study the tail $1-g_L(r)$. For a uniformly translated lattice this is Torquato's \emph{void exclusion probability} $E_V(r)$, the probability that a ball of radius $r$ contains no site \cite[Section~IV.A]{TorquatoVoid}. Integrating $E_V$ against $pr^{p-1}$ gives the $p$th distance moment. Ordentlich \cite{Ord} calls $g_L$ the Voronoi spherical CDF and bounds its expectation for random lattices. Section~\ref{sec:plane} relates our planar inverse to the two versions of \cite{MN}.

\paragraph{Periodic sets.}
For a periodic set, Edelsbrunner, Heiss, Kurlin, Smith and Wintraecken \cite{density} define $\psi_j(r)$ as the volume fraction covered by exactly $j$ balls of radius $r$ centered at its sites. Their Theorem~5.1 distinguishes periodic sets in $\R^3$ under a common genericity condition. Smith \cite[Conjecture~3.19]{Smith} conjectures that the full family separates all nonisometric periodic sets in dimensions at least two. For lattices $g_L(r)=1-\psi_0(r)$. Thus Theorem~\ref{th:three} settles the three-dimensional lattice case using only $\psi_0$, with no genericity assumption.

For lattices, the full density fingerprint determines the length spectrum with multiplicities in every dimension. Section~\ref{sec:faces} proves this and gives an explicit inversion formula in dimension three.

Following \cite{density}, we detect critical radii in the uncovered fraction. Section~\ref{sec:faces} isolates the facet contributions even when lower-dimensional faces share a critical radius. Section~\ref{sec:gram} shows that the unlabeled lengths distinguish a generic shape from every competitor. For distances between sites, Widdowson and Kurlin \cite[Theorem~4.4]{WK} reconstruct a generic periodic set given its period lattice and motif size.

\paragraph{Unordered lengths.}
Conway and Sloane \cite[Section~3]{CSvon} conjectured that the vonorms indexed by $L/2L$ determine the lattice. At fixed covolume, the unlabeled vonorms alone determine almost every lattice. Neither the volume restriction nor the exceptional set can be dropped in dimension three. Oishi-Tomiyasu \cite[Example~3]{OishiTomiyasu} exhibited nonisometric lattices of equal covolume with the same unordered vonorms. Example~\ref{ex:equal} shows that ambiguity persists with seven distinct values. Allowing the competing covolume to vary gives ambiguity on an open set (Remark~\ref{rem:swap}). Section~\ref{sec:vonorms} compares our result with \cite{DK}.

In dimension three Oishi-Tomiyasu \cite[Definition~1 and Theorem~2]{OishiTomiyasu} combines the seven sorted vonorms and six sorted conorms into a complete invariant. The facet distances, counts and area sums of Corollary~\ref{cor:facets} are all recoverable from $g_L$.

\paragraph{Counting measurements.}
For analytic responses with $d$ parameters, Sontag \cite[Theorem~1]{Sontag96} gives $d+1$ experiments for comparison with a fixed parameter and $2d+1$ for simultaneous separation of distinguishable pairs. See also \cite[Theorem~2 and Section~6.10]{Sontag}. Dym and Gortler \cite[Definitions~4.1--4.2 and Theorem~4.3]{DG} obtain $d+1$ generic measurements against arbitrary competitors for strongly generically separating semialgebraic families. A related finite witness theorem appears in Amir et al.\ \cite[Theorem~A.2]{Amir}. In Section~\ref{sec:sample} we use analyticity in the exponent and joint $C^1$ regularity of each exponent derivative. These properties persist when the Voronoi structure changes.

The lower bound uses parity, as in Gortler, Healy and Thurston \cite[Corollary~2.36 and Lemma~2.38]{GHT} and Dewar et al.\ \cite[Section~8]{DSTT}. For smooth proper maps of orbifolds, see Pasquotto and Rot \cite[Theorem~3.8]{PR}. We work on the smooth locus. For $n\ge3$ the image of the singular shapes under $d$ moments has Hausdorff dimension at most $d-2$. A path avoiding this set joins a regular value in $\R^d$ to a point outside the image. The endpoint has empty fiber, so mod-two degree gives even cardinality at the initial value. Sections~\ref{sec:geometry} and~\ref{sec:parity} establish the dimension bound and regularity of the full fiber.

\paragraph{Where to find the proofs.}
Sections~\ref{sec:faces}--\ref{sec:parity} establish the sharp threshold. The geometric proof of universal recovery in dimension three is in Section~\ref{sec:allthree}, following the planar, integer and vonorm results in Sections~\ref{sec:plane}--\ref{sec:vonorms}. Sections~\ref{sec:seven}--\ref{sec:stability} prove Theorems~\ref{th:hybrid} and~\ref{th:stability}. Sections~\ref{sec:ordertest} and~\ref{sec:order2} prove the explicit bounds in Table~\ref{tab:orders}.
\section{Recovering facet distances from ball volumes}\label{sec:faces}

At a shared radius, vanishing orders distinguish facet contributions from those of lower-dimensional faces. The inequalities $2v\cdot x\le\norm{v}^2$ for $v\ne0$ in $L$ define $V$. A basis and its negatives already bound $V$, so finitely many constraints suffice. Thus $V$ is a convex polytope with zero in its interior.

Equality for $v$ holds precisely on $V\cap(v+V)$, where zero and $v$ are nearest sites. Reflection $x\mapsto v-x$ preserves this intersection. If nonempty, it contains its center $v/2$ in its relative interior by convexity.

\subsection{A recurrence for clipped faces}
For every nonempty face $F$ of $V$, including $V$ itself, let $a_F$ be the orthogonal projection of zero onto $\aff F$ and let $h_F=\norm{a_F}^2$. For $k=\dim F$, set
\[
 W_F(u)=\vol_k\{x\in F:\norm{x}^2\le u\},
\]
where we use intrinsic volume and count a vertex by a unit step. In particular, $W_V=W_L$. We call the values $h_F$ the \emph{face levels}. The foot $a_F$ may lie outside $F$.
For a facet $G$ of $F$, let $\nu_{FG}$ be its outward unit normal within $\aff F$ and put
\[
 \delta_{FG}=(x-a_F)\cdot\nu_{FG}\quad(x\in G).
\]
This signed distance is independent of $x$.

\begin{lemma}\label{lem:volume}
For $k\ge1$, away from the face levels,
\begin{equation}\label{eq:ode}
 2(u-h_F)W_F'(u)=kW_F(u)-\sum_{G\text{ facet of }F}\delta_{FG}W_G(u).
\end{equation}
All the functions $W_F$ are real analytic on each interval between consecutive face levels and beyond the last level.
\end{lemma}
\begin{proof}
Below $h_F$ all terms vanish. Above $h_F$ the ball in $\aff F$ has center $a_F$ and radius $s=\sqrt{u-h_F}$. If it misses $F$, both sides of \eqref{eq:ode} vanish. Otherwise the intersection has relative interior in $\aff F$ except at first contact, $u=\min_{x\in F}\norm{x}^2$, since any larger open ball meets the relative interior of $F$. The minimizer lies in the relative interior of a face $H$ of $F$ and is orthogonal to the direction space of $\aff H$. It thus equals $a_H$, and we excluded $u=h_H$.

Apply the divergence theorem in $\aff F$ to $x-a_F$ on the clipped face. The divergence is $k$. Each flat boundary piece contributes $\delta_{FG}W_G(u)$. On the spherical part, the area is $2sW_F'(u)$ and the outward normal component is $s$. Combining these terms gives \eqref{eq:ode}.

For the area formula, integrate in polar coordinates about $a_F$. For $k\ge2$ the boundary hyperplanes of $F$ meet a sphere of positive radius in sets of surface measure zero, so angular area is continuous by dominated convergence. For $k=1$ count the moving endpoints in $\aff F$ that lie in $F$. Their number changes only at face levels. Fixed endpoints of $F$ inside the ball contribute only to the flat part.

Induction from the vertices proves analyticity because \eqref{eq:ode} is a regular linear equation between levels.
\end{proof}

\subsection{The leading term at a critical radius}
Write $\kappa_j$ for the volume of the unit $j$-ball. For any $h>0$ put
\[
 m_L(h)=\#\{v\in\rel(L):\norm{v}^2=4h\}.
\]
The superscript $-$ denotes analytic continuation from just to the left of $h$.

\begin{proposition}\label{prop:jump}
For every $h>0$ the left analytic continuation $W_L^-$ exists near $h$, and as $t\downarrow0$,
\begin{equation}\label{eq:jump}
 W_L(h+t)-W_L^-(h+t)
 =-\frac{\kappa_{n-1}m_L(h)}{(n+1)\sqrt h}\,t^{(n+1)/2}
       +O(t^{(n+2)/2}).
\end{equation}
In particular, the radial distribution determines the lengths of the relevant vectors with multiplicities.
\end{proposition}
\begin{proof}
For a $k$-face write $\Delta_F(t)=W_F(h+t)-W_F^-(h+t)$. We prove by induction on dimension that the continuations exist and satisfy
\begin{equation}\label{eq:orders}
 \Delta_F(t)=
 \begin{cases}
 O(t^{k/2}) &\text{if }h_F=h,\\
 O(t^{(k+1)/2}) &\text{if }h_F\ne h .
 \end{cases}
\end{equation}
If $h_F=h$, the left extension vanishes and the right volume is at most that of a $k$-ball of radius $\sqrt t$. At vertices with $h_F\ne h$ the difference vanishes.

Suppose $k\ge1$ and $h_F\ne h$. Replace the facet volumes of $F$ in \eqref{eq:ode} by their left continuations. The resulting equation is regular at $h$, so its left solution extends analytically across $h$. Since spheres have zero intrinsic $k$-volume in $\aff F$, the actual volume $W_F$ is continuous at $h$. The difference therefore has zero initial value and, by induction, forcing $O(t^{(k-1)/2})$. A bounded integrating factor gives the second estimate.

For a facet $F$ corresponding to $v$, the foot $a_F=v/2$ is in its relative interior. Hence if $h_F=h$, the difference is exactly $\kappa_{n-1}t^{(n-1)/2}$ for small $t>0$, and $\delta_{VF}=\sqrt h$. All other facets contribute $O(t^{n/2})$ by \eqref{eq:orders}. Since $h_V=0$, subtracting the two equations for $V$ yields
\[
 2(h+t)\Delta_V'(t)=n\Delta_V(t)
 -\sqrt h\,m_L(h)\kappa_{n-1}t^{(n-1)/2}+O(t^{n/2}).
\]
Applying \eqref{eq:orders} to $V$ and integrating gives \eqref{eq:jump}. Uniqueness of the left continuation identifies the coefficient even when $(n+1)/2$ is an integer.
\end{proof}

\begin{example}[Coincident levels]\label{ex:box}
Consider the orthogonal lattice whose Voronoi box has half-widths $a,a,\sqrt2a$, with $8\sqrt2a^3=1$. At $h=2a^2$ the sphere meets two new facets and four edge midpoints. Each new spherical cap has volume $\pi t^2/(4\sqrt h)+O(t^3)$. Each overlap near an edge has two widths $O(t)$ and one width $O(\sqrt t)$, so its volume is $O(t^{5/2})$. The leading change is $-\pi t^2/(2\sqrt h)$, as predicted by \eqref{eq:jump} with $m_L(h)=2$.
\end{example}

\subsection*{The length spectrum from the full density fingerprint}
The uncovered fraction gives the relevant lengths. To recover \emph{all} lattice lengths with multiplicity we use the second factorial moment of the coverage count. At covolume $c$, let $\psi_j(r)$ be the fraction of space covered by exactly $j$ balls of radius $r$ centered at lattice sites.

For $s>0$ write $a_L(s)=\#\{v\in L:\norm v=s\}$, counting both signs. Let $N_r$ count the lattice sites within distance $r$ of a uniform point in a fundamental domain. Since $\Pr(N_r=j)=\psi_j(r)$, the fingerprint gives both $\mathbb E N_r$ and the second factorial moment $H_L(r)=\sum_{j\ge0}j(j-1)\psi_j(r)$. Integration over the domain and its translates gives
\[
 \mathbb E N_r=\frac{\vol(B_r)}{c},\qquad
 H_L(r)=\frac1c\sum_{0\ne v\in L}\vol\bigl(B_r\cap(v+B_r)\bigr).
\]
Here $B_r$ is the radius-$r$ ball about zero. The product $N_r(N_r-1)$ counts ordered pairs of distinct sites in range. Writing a pair as $(a,a+v)$ and translating by $-a$ gives the second identity. For the equivalent variance formula see Torquato and Stillinger \cite[equation~(78)]{TS}.

The first identity gives $c$ for any $r>0$. Each overlap depends only on $s=\norm v$ and is positive exactly for $2r>s$. Thus we recover multiplicities successively. If two lattices with the same fingerprint had different length multiplicities, local finiteness would give a first length $s$ of unequal multiplicity. For $2r$ just above $s$ and below the next length in either lattice, shorter contributions cancel and longer ones vanish, leaving a nonzero difference at $s$.

In dimension three we can invert the second identity explicitly. For $r>s/2$ the overlap consists of two spherical caps of height $r-s/2$, with total volume
\[
 V_s(r)=2\pi\int_{s/2}^r (r^2-t^2)\dd t
       =\frac{\pi}{12}(4r+s)(2r-s)^2 .
\]
For $r\le s/2$ the overlap is zero. Since $V_s''(r)=8\pi r-2\pi s$ for $r>s/2$, the second derivative jumps by $2\pi s$ at $r=s/2$. Only finitely many other lengths contribute locally, and their contributions are smooth there. Taking one-sided limits with respect to $r$ gives
\[
 \boxed{\displaystyle
 a_L(s)=\frac{c}{2\pi s}\bigl(H_L''(s/2+)-H_L''(s/2-)\bigr),\qquad s>0.}
\]
The length spectrum with multiplicities is equivalent to the Laplace spectrum of the flat torus \cite{Wolpert,NRR}, so Schiemann's theorem gives isometry in dimension three \cite[Theorem~5.2]{NRR}.

\section{From unlabeled lengths to the Gram matrix}\label{sec:gram}
First, the relevant vectors generate $L$. Join interior points of $V$ and $v+V$ by a polygonal path crossing tile boundaries only inside facets. A small perturbation suffices by local finiteness and codimension at least two of the excluded faces. Successive tile centers differ by relevant vectors summing to $v$.

Second, for $w\ne0$ in $L$, the intersection $V\cap(w+V)$ is nonempty precisely when $w$ minimizes length in its class modulo $2L$. This follows by testing $w/2\in V$, or equivalently
\[
                 \norm{w}\le\norm{w-2z}\qquad(z\in L).
\]
The intersection is a facet exactly when equality holds only for $z=0,w$. A third nearest site would put the midpoint on a second bisector, impossible in the relative interior of a facet. Conversely, with only two sites tied, all other inequalities remain strict locally. Each nonzero class contributes at most one opposite pair, so $|\rel(L)|\le 2(2^n-1)$.

\subsection{A uniform finiteness statement}
\begin{proposition}\label{prop:finite}
The number of shapes in $\cX$ with a prescribed multiset of relevant lengths is bounded solely in terms of $n$.
\end{proposition}
\begin{proof}
We count possible Gram matrices of independent sites, then possible overlattices of their integer span. At a vertex $x$ of $V$ the active normals span $\R^n$, since otherwise a short segment through $x$ perpendicular to them would lie in the cell. Choose independent nearest sites $v_1,\ldots,v_n$ besides $v_0=0$. For each difference $w=v_i-v_j$ with $i\ne j$, we have $V\cap(w+V)\ne\varnothing$, witnessed by $x-v_j$.

If $w$ is not relevant, a third site $z$ ties at $w/2$. This gives a decomposition $w=z+(w-z)$ into nonzero orthogonal summands. Each summand minimizes length in its class modulo $2L$, since the corresponding tiles meet at $w/2$ up to translation. Repeat the decomposition on any nonrelevant summand.

At every stage $\sum_i\norm{w_i}^2=\norm{w}^2$. Every signed sum $\sum_i\epsilon_i w_i$ represents the class of $w$ modulo $2L$. Thus the squared lengths are at least $\norm{w}^2$, and their average over signs is $\norm{w}^2$. All are therefore equal. Multiplying by $\epsilon_i\epsilon_j$ and averaging for $i\ne j$ proves pairwise orthogonality. There are at most $n$ summands, so splitting terminates with relevant vectors.

Consequently every $\norm{v_i-v_j}^2$ is a sum of at most $n$ squared relevant lengths. By polarization, this bounds the number of candidate Gram matrices for the $v_i$ in terms of $n$. Write $D=[v_1\ \cdots\ v_n]$. Since $v_i/2\in V$, the simplex with vertices $0,v_1,\ldots,v_n$ lies in $2V$. Its volume gives
\[
             [L:D\Z^n]=|\det D|\le 2^n n! .
\]
For a given index $m$ we have $\Z^n\subseteq D^{-1}L\subseteq m^{-1}\Z^n$. Each possibility corresponds to a subgroup of $(\Z/m\Z)^n$. The Gram matrix fixes $D$ up to an orthogonal map, proving the assertion.
\end{proof}

\subsection{Rigidity for almost every form}
Call $Q\in\cP$ \emph{arithmetically generic} if its $N$ upper triangular entries satisfy no nonzero homogeneous polynomial relation over $\Q$ of degree between $1$ and $n$. Integral basis changes preserve this condition. A homogeneous polynomial vanishing on $\cP$ vanishes by scaling on the open positive definite cone. Thus the analytic null-set theorem \cite{Mityagin} on the connected manifold $\cP$ excludes only a null set for this countable family of nonzero polynomials. The normalization $\det Q=1$ is inhomogeneous.

The next lemma is a special case of Cao and Tang \cite[Theorem~1.1]{CT}. By linearity, their determinant identity holds for every pencil $X+\lambda Y$. Positivity at $Q$ forces the scalar in their conclusion to be positive, so it can be absorbed into the congruence matrix. We include a direct proof.
\begin{lemma}\label{lem:preserver}
Suppose $T:\Sym_n(\R)\to\Sym_n(\R)$ is linear, $\det T(X)=\det X$ for all symmetric $X$, and $T(Q)>0$ for some $Q>0$. Then $T(X)=A^TXA$ with $|\det A|=1$.
\end{lemma}
\begin{proof}
The segment from $Q$ to $I$ maps to a nonsingular path starting at a positive definite matrix. Hence $T(I)>0$. Replacing $T(X)$ by $T(I)^{-1/2}T(X)T(I)^{-1/2}$ preserves the determinant identity and fixes $I$. Applying this identity to $\lambda I-X$ shows that the map preserves characteristic polynomials. Polarizing $\tr(X^2)$ then shows that it preserves the Frobenius inner product.

The diagonal coordinate projections map to mutually orthogonal rank-one projections. After orthogonal conjugation the map fixes them, hence preserves diagonals by the inner product identity. For $i\ne j$ the image of $(e_i+e_j)(e_i+e_j)^T$ is positive semidefinite of rank one with unchanged diagonal. Thus $e_ie_j^T+e_je_i^T$ is fixed up to a sign $\sigma_{ij}$. The all-ones matrix maps to a rank-one matrix with unit diagonal, forcing $\sigma_{ij}=\epsilon_i\epsilon_j$ for common signs. The normalized map is congruence by $\diag(\epsilon_i)$. Undoing the normalizations proves the claim.
\end{proof}

\begin{proposition}\label{prop:rigid}
If $Q$ is arithmetically generic, then the unlabeled relevant lengths of $Q$ determine its shape among all of $\cX$.
\end{proposition}
\begin{proof}
We recover the rational span of the Gram entries before identifying the vectors. Write $Q[z]=z^TQz$. Orthogonal nonzero lattice vectors would impose a nontrivial rational linear relation on $Q$. Indeed, for nonzero $a,b$ the form $X\mapsto a^TXb$ is nonzero on symmetric matrices, as $X=ab^T+ba^T$ shows. By the splitting argument of Proposition~\ref{prop:finite}, every nonzero difference of the selected nearest sites is therefore relevant.

In integer coordinates write $v_i=Bp_i$ and $P=[p_1\ \cdots\ p_n]$. The squared lengths include $Q[p_i]$ for $1\le i\le n$ and $Q[p_i-p_j]$ for $1\le i<j\le n$. By polarization they span the entries of $P^TQP$ over $\Q$. Since $P^{-1}$ is rational, they also span the entries of $Q$. Conversely, each squared relevant length is a rational linear combination of entries of $Q$. Thus the squared lengths span an $N$-dimensional rational space without labels or a unimodular simplex.

Suppose $Q'\in\cP$ has the same relevant lengths. Its $N$ upper triangular entries span a space containing the preceding one, hence form another rational basis of that space. Thus $Q'=T(Q)$ for an invertible rational linear map on symmetric matrices. The homogeneous polynomial $\det T(X)-\det X$ of degree $n$ vanishes at $Q$, hence identically by arithmetic genericity. Lemma~\ref{lem:preserver} gives $T(X)=A^TXA$ with $|\det A|=1$.

For each relevant integer vector $w$ of $Q'$, choose a relevant integer vector $v$ of $Q$ of equal length. Then $w^TT(X)w=v^TXv$ at $X=Q$. Both sides are rational linear forms in $X$ since $T$ is rational, so the identity holds for every symmetric $X$. Thus $(Aw)(Aw)^T=vv^T$ and $Aw=\pm v$. Relevant vectors generate the lattice, giving $A\Z^n\subseteq\Z^n$. The determinant forces equality, so $Q'$ is integrally congruent to $Q$.
\end{proof}

\section{Separating distance laws by sampling moment orders}\label{sec:sample}
For a marked form $Q$ write $W_Q$ for the distribution function in \eqref{eq:W}. The probability measure $\mathrm dW_Q$ has compact support, above which $W_Q$ equals one. If $M_{2j}(Q)=M_{2j}(Q')$ for all integers $j\ge1$, the measures agree on all monomials, including the constant by normalization. Polynomial approximation on a common compact interval gives equality. Conversely,
\[
                  M_p(Q)=\int_{[0,\infty)}u^{p/2}\dd W_Q(u)
\]
for every $p>0$. Thus distinct radial distributions yield distinct functions of $p$.

\begin{lemma}\label{lem:c1}
The map $(Q,p)\mapsto M_p(Q)$ on $\cP\times(0,\infty)$ is analytic in $p$. Every exponent derivative is jointly $C^1$, and for fixed $Q$ the first shape differential is analytic in $p$.
\end{lemma}
\begin{proof}
Periodicity and unit covolume give the fixed-domain representation
\begin{equation}\label{eq:cube}
 M_p(Q)=\int_{[0,1]^n}s_Q(x)^{p/2}\dd x,\qquad
 s_Q(x)=\min_{z\in\Z^n} Q[x-z].
\end{equation}
Locally, $aI\le Q\le bI$ for some $0<a<b$. Comparison with $z=0$ leaves only finitely many candidates, uniformly on this neighborhood. At each fixed form the minimizer is unique outside finitely many affine hyperplanes. For each such $x$ the minimizing index persists near $Q$. Thus for a symmetric variation $H$,
\[
 \abs{D_Hs_Q(x)}\le a^{-1}\norm{H}_{\op}s_Q(x).
\]
For this and subsequent differentiations, first extend the right side of \eqref{eq:cube} to a neighborhood in the positive cone and then restrict to the determinant-one slice.

The $j$th exponent derivative of the integrand is $2^{-j}s_Q^{p/2}(\log s_Q)^j$, taken to be zero at $s_Q=0$. For bounded shape variations, its directional derivatives are at most $C s_Q^{p/2}(1+|\log s_Q|^j)$ in absolute value. This bound is uniform on compact positive exponent intervals. Indeed, if $\eta=\norm{H}_{\op}/a<1/2$, every candidate in \eqref{eq:cube} lies between $1-\eta$ and $1+\eta$ times its former value. Thus
\[
       (1-\eta)s_Q(x)\le s_{Q+H}(x)\le(1+\eta)s_Q(x).
\]
The mean value theorem gives the same bound on difference quotients even if the minimizing index changes. At $s_Q(x)=0$ both minima vanish. Dominated convergence gives joint $C^1$ regularity since along any convergent sequence of forms the index stabilizes for almost every $x$. For fixed $Q$ the integrand and its shape derivative extend holomorphically in $p$ to $\Re p>0$ off the null set, with the same local domination. Integration proves the remaining assertions.
\end{proof}

\begin{lemma}[Finite sampling]\label{lem:graphs}
If $k>d$, then for almost every $\pp\in(0,\infty)^k$ and almost every $Q\in\cP$, every $Q'$ with $\F(Q')=\F(Q)$ satisfies $W_{Q'}=W_Q$. If $k>2d$, then for almost every $\pp$ this implication holds for all pairs.
\end{lemma}
\begin{proof}
Consider the exceptional triples $(Q,Q',\pp)$ for which the distributions differ but all sampled moments agree. We bound their dimension by treating the exponents as functions of the two shapes. The function
\[
                 f(Q,Q',p)=M_p(Q)-M_p(Q')
\]
is analytic in $p$ and is not identically zero, since the full moment sequence determines a compactly supported law. At a given triple let $m_i$ be the finite multiplicity of the zero at $p_i$. To treat multiple zeros, fix the multiplicities and use the equations
\begin{equation}\label{eq:graphs}
       \partial_p^{m_i-1} f(Q,Q',p_i)=0,\qquad 1\le i\le k,
\end{equation}
whose Jacobian in $(p_1,\ldots,p_k)$ is diagonal with nonzero entries $\partial_p^{m_i}f(Q,Q',p_i)$. By Lemma~\ref{lem:c1} and the implicit function theorem the stratum lies locally in a $C^1$ graph over the $2d$ coordinates of the two marked shapes. Second countability gives a countable cover for each of the countably many multiplicity lists.

For $k>d$, project to $(Q,\pp)$. The target dimension $d+k>2d$ makes every projected graph null. The parametrizations are locally Lipschitz, so compact exhaustion gives a measurable null cover. Projecting out $Q'$ \emph{before} applying Fubini makes the exceptional set independent of the competitor. For $k>2d$, projection to the exponent coordinates alone gives the same dimension bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:radial} and the uniqueness assertion in Theorem~\ref{th:main}(i)]
Proposition~\ref{prop:jump} gives the multiset, and Propositions~\ref{prop:finite} and \ref{prop:rigid} give uniform finiteness and generic uniqueness, respectively. Lemma~\ref{lem:graphs} with $k=2d+1$ finishes Theorem~\ref{th:radial}. With $k=d+1$ it identifies the distribution of almost every shape among all competitors. Intersecting with the arithmetically generic shapes gives singleton fibers almost everywhere. Openness and local stability will follow in Section~\ref{sec:parity}.
\end{proof}

\section{Geometry and regularity of the shape space}\label{sec:geometry}
To count preimages on the noncompact quotient, we first isolate the shapes with extra symmetries. The \emph{singular locus} $\Sigma\subseteq\cX$ consists of shapes with integral stabilizer larger than $\{\pm I\}$. Write $\cM=\cX\setminus\Sigma$. Degeneracy of a Voronoi vertex is a separate condition.

\begin{lemma}\label{lem:quotient}
The space $\cX$ is Hausdorff, locally compact and second countable. The set $\Sigma$ is closed and null for $n\ge2$, and $\cM$ is a smooth $d$-manifold without boundary. For $n\ge3$, the image of $\Sigma$ under any moment map is covered by countably many locally Lipschitz images of sets of dimension at most $d-2$.
\end{lemma}
\begin{proof}
Integral congruence acts properly discontinuously. For $Q,A^TQA$ in a compact subset of $\cP$, eigenvalue bounds leave finitely many possible integer columns of $A$. Hence a small neighborhood meets its translates only under its center's stabilizer. This gives local finite quotients and closedness of $\Sigma$. The same finiteness separates distinct orbits by disjoint quotient neighborhoods. Second countability descends through the open quotient map. Removing $\Sigma$ and factoring out the kernel $\{\pm I\}$ gives the stated manifold.

At a form with extra symmetries, choose coordinates in which the base form is $I$ and the stabilizer acts by orthogonal conjugation. Use the trace-$n$ slice of positive symmetric forms, rescaled to determinant one. For an orthogonal stabilizer $O\ne\pm I$, an invariant symmetric matrix commutes with $O$.

If $O$ has a real eigenvalue, its eigenspace has dimension $a$ with $0<a<n$. The cross block with its orthogonal complement vanishes, imposing $a(n-a)$ conditions. Otherwise restrict the form to a real invariant plane on which $O$ rotates by an angle different from $0$ and $\pi$. The restriction must be scalar, imposing two conditions. Each fixed space contains $I$, so passing to the trace slice preserves these codimensions. The minimum is at least one in dimension two and at least two in dimensions $n\ge3$. The countable chart cover and Lemma~\ref{lem:c1} prove the claims.
\end{proof}

\begin{lemma}[Properness]\label{lem:proper}
Every nonempty finite list of positive exponents defines a proper map $\F:\cX\to\R^k$.
\end{lemma}
\begin{proof}
Let $R=\max_{x\in V}\norm{x}$ and choose $v\in V$ of norm $R$. By convexity the set
\[
             \tfrac12v+\tfrac12\{x\in V:v\cdot x\ge0\}
\]
lies in $V$. By symmetry it has volume $2^{-n-1}$, and every point has norm at least $R/2$. Hence $M_p\ge 2^{-n-1-p}R^p$.

For compactness of $\{R\le C\}$, choose independent sites at a Voronoi vertex as in Proposition~\ref{prop:finite}. The matrix $D$ with these columns has column norms at most $2C$ and satisfies $1\le|\det D|\le 2^n n!$. The index bound leaves finitely many possibilities for $D^{-1}L$. Pass to a subsequence with fixed group and $D$ converging to an invertible matrix. Multiplying by a fixed basis matrix of the group gives convergent lattice bases. Maximizing $s_Q^{1/2}$ over the cube in \eqref{eq:cube} gives continuity of the radius, hence compactness of the sublevel.

The preimage of any compact set is closed and lies in such a sublevel by the moment bound. Hence $\F$ maps closed sets to closed sets. Indeed, a convergent sequence and its limit form a compact set, so preimages in a closed set have a subsequence converging there.
\end{proof}

\begin{lemma}[Local rank]\label{lem:rank}
For any fixed finite list of exponents, almost every shape belongs to an open subset of $\cM$ on which $\F$ is real analytic and has constant rank.
\end{lemma}
\begin{proof}
Call a vertex nondegenerate if exactly $n$ nonzero lattice inequalities are active there, counting even redundant inequalities. Almost every form has only nondegenerate vertices. Indeed, an extra nearest site would give a common sphere in the marked metric for $0,v_1,\ldots,v_n,w$, with $v_i\in\Z^n$ independent and $w=\sum_i b_i v_i$ distinct from all these sites. Eliminating the center gives
\[
             \tr\left(Q\left(ww^T-\sum_i b_i v_i v_i^T\right)\right)=0 .
\]
The coefficient is nonzero since $bb^T=\diag(b)$ forces $b=0$ or a coordinate vector. Countably many proper hyperplanes suffice.

For a form with only nondegenerate vertices, use basis coordinates $x$ and put $z=Qx$. The transformed cell is
\[
 P_Q=\{z:2v^Tz\le Q[v]\ \text{for every }v\in\Z^n\setminus\{0\}\}.
\]
The signed coordinate inequalities bound $P_Q$ uniformly nearby, leaving finitely many constraints. Each independent set of $n$ constraints gives a candidate vertex linear in $Q$. Feasible candidates satisfy all remaining inequalities strictly, and infeasible ones strictly violate some inequality. Thus feasibility and incidences persist. Redundant active constraints matter. The cube is simple, yet every cubic lattice Voronoi vertex has extra nearest sites.

Triangulate by flags of faces, using vertex averages as centers and zero for the whole cell. Each full simplex is $z=Y(Q)t$ for $t_i\ge0$, $\sum t_i\le1$, with $Y$ invertible and linear in $Q$. Since $\det Q=1$, its contribution to $M_p$ is
\[
 |\det Y|\int_{\sum t_i\le1,\ t_i\ge0}\norm{t}^p
 \left(\frac{t^TY^TQ^{-1}Yt}{\norm{t}^2}\right)^{p/2}\dd t .
\]
The quotient is uniformly positive on unit directions for all real forms sufficiently close to the base point. In a common small complex neighborhood in analytic coordinates it admits a single logarithm. The real sign of $\det Y$ is locally fixed. Domination by a constant times $\norm{t}^p$ proves real analyticity after integration.

On each such connected chart in $\cM$, let $r$ be the maximum rank. If $r>0$, some $r$-minor is nonzero somewhere, so the lower-rank set is null by \cite{Mityagin}. At a point of maximal rank the rank is locally constant, also when $r=0$. A countable cover and Lemma~\ref{lem:quotient} finish the proof.
\end{proof}

\section{The parity obstruction and the exact threshold}\label{sec:parity}
Throughout this section $n\ge3$. Fix an arbitrary list of $d$ exponents and write $F=\F$. A regular fiber here means a fiber contained in $\cM$ on which $DF$ is invertible at every point.

\begin{lemma}[Parity]\label{lem:degree}
Every regular fiber of $F$ is finite and has even cardinality.
\end{lemma}
\begin{proof}
A regular fiber is compact by properness and discrete by local invertibility, hence finite. We compare its parity with that of an empty fiber by moving the target outside the closed singular image $F(\Sigma)$. To see that the complement $Y$ is path connected, fix $y\in Y$ and consider the rays
\[
 \{y+s(z-y):z\in F(\Sigma),\ s\ge1\}
\]
By Lemma~\ref{lem:quotient}, countably many locally Lipschitz images of dimension at most $d-2$ cover $F(\Sigma)$. The ray parameter adds at most one dimension, so the union of the rays is null in $\R^d$. Given two endpoints in $Y$, choose an intermediate point outside both unions of rays. The two segments to it avoid $F(\Sigma)$.

Let $y$ be the value of a regular fiber. It lies in $Y$. Join $y$ to a point of the negative orthant by a path $\gamma$ in $Y$. We apply mod-two degree to $F|_{\cM}$ with moving target $\gamma(t)$, using the continuous-map formulation of \cite[Section~2]{degree}. The relevant coincidence set is
\[
 \{(x,t)\in\cM\times[0,1]: F(x)=\gamma(t)\}.
\]
The path avoids $F(\Sigma)$, so the coincidence set is closed in $F^{-1}(\gamma([0,1]))\times[0,1]$, which is compact by properness. Hence the degree is constant along $\gamma$. Only the endpoints require regularity, so the path may cross critical values on $\cM$.

Positivity of moments gives degree zero at the negative endpoint. At $y$, excision, additivity and local invertibility give one modulo two per preimage. Thus the fiber has even cardinality.
\end{proof}

Parity applies only when the entire fiber is regular. We now show that points on mixed fibers can be discarded up to a null set in the full-rank locus. On open sets of lower rank, nonuniqueness follows directly from the constant rank theorem.

\begin{proposition}\label{prop:dichotomy}
For each fixed $d$-tuple of exponents there are disjoint open sets $C,R\subseteq\cX$ whose union is conull. Each shape in $C$ lies in a positive-dimensional local fiber. The set $R$ consists of the shapes whose entire fiber is regular. On $R$ the fiber cardinality is positive, finite, even and locally constant. For every measurable conull $E\subseteq\cX$, almost every point of $E$ has a distinct point of its fiber in $E$.
\end{proposition}
\begin{proof}
Let $U\subseteq\cM$ be the open set where $DF$ is invertible. Let $C$ be the union of the open subsets of $\cM$ on which $F$ has constant rank less than $d$. The constant rank theorem gives the claim about local fibers on $C$. Put
\[
 D=F(\cX\setminus U),\qquad R=F^{-1}(\R^d\setminus D).
\]
The set $D$ is closed by Lemma~\ref{lem:proper}. It is also null. Indeed, the exceptional null set in Lemma~\ref{lem:rank} has null image by local Lipschitz continuity on the $d$-dimensional marked space. The remaining rank-deficient points lie in $C$, whose image is covered by countably many lower-dimensional submanifolds by the constant rank theorem.

The set $R$ is open and contained in $U$. Covering $U$ by countably many local diffeomorphism charts shows that $U\cap F^{-1}(D)$ is null. Since $C\cup U$ is conull by Lemma~\ref{lem:rank}, so is $C\cup R$.

For $x\in R$, Lemma~\ref{lem:degree} gives a positive even number of preimages of $F(x)$. Choose disjoint inverse charts about them. The image of their complement is closed and misses $F(x)$. Shrinking the common target neighborhood to avoid this image leaves one preimage per chart and none elsewhere, proving local constancy.

For any measurable conull $E$, the image $F(\cX\setminus E)$ is null by the same local Lipschitz argument. Its preimage within $U$ is again null. At every remaining point of $R$ the whole fiber lies in $E$, so it contains another point of $E$.

Cover $C$ by countably many product charts whose fibers are slices with $d-r$ free coordinates, where $r<d$ is the local rank. By Fubini, $E$ is conull in almost every slice and hence meets each such slice infinitely often. This proves the assertion on $C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Proposition~\ref{prop:dichotomy} proves (ii) for $k=d$. Extend any shorter list to length $d$. A competitor for the extended list also matches every original measurement.

For (i), fix a $(d+1)$-tuple giving singleton fibers almost everywhere, as proved in Section~\ref{sec:sample}. Its map $G$ has rank $d$ almost everywhere by Lemma~\ref{lem:rank}. An open patch of constant rank below $d$ would have positive-dimensional local fibers throughout, contradicting almost-everywhere uniqueness.

At a full-rank point $x\in\cM$ with singleton fiber, project by $\pi$ onto $d$ coordinates for which $\pi G$ has invertible differential. Choose a chart $U$ about $x$ on which $\pi G$ maps diffeomorphically onto a ball. Shrink the ball so its closure lies in the original image. The inverse is then Lipschitz in shape coordinates.

It remains to exclude competitors outside the chart. By Lemma~\ref{lem:proper}, $G(\cX\setminus U)$ is closed and misses $G(x)$. Thus some neighborhood $W$ of $G(x)$ satisfies $G^{-1}(W)\subset U$. All attainable $y,z\in W$ have unique preimages, and in the chosen coordinates $q$,
\[
 \norm{q(G^{-1}(y))-q(G^{-1}(z))}
 \le C_x\norm{\pi y-\pi z}\le C_x\norm{y-z}.
\]
Here the inverse denotes the unique preimage. Taking the union of these preimage neighborhoods proves (i), with the constant depending on the point and on the exponent tuple.

For (iii), fix one $(d+1)$-tuple as in (i). At each point $x$ where its map has rank $d$, use local coordinates $q_j$ and consider
\begin{equation}\label{eq:jacobian}
 (p_1,\ldots,p_d)\longmapsto
 \det\left[\frac{\partial M_{p_i}}{\partial q_j}(x)\right]_{1\le i,j\le d}.
\end{equation}
By Lemma~\ref{lem:c1} this function is real analytic. At $x$, some $d$ rows of the fixed differential have nonzero determinant. Choosing their exponents gives a nonzero value of \eqref{eq:jacobian}, so its zero set is null in the connected positive orthant. Joint continuity in exponents and chart coordinates allows Fubini in countably many charts, giving full rank almost everywhere for almost every $d$-tuple. For each such tuple the open rank-deficient set $C$ in Proposition~\ref{prop:dichotomy} is empty, so $R$ is open and conull. This proves (iii).
\end{proof}

\begin{corollary}\label{cor:lower}
For $n\ge3$ and $1\le k<d$, almost every $k$-tuple has local fibers of dimension $d-k$ at almost every shape. For each fixed $k$-tuple local injectivity fails almost everywhere.
\end{corollary}
\begin{proof}
Extend a generic $k$-tuple to a $d$-tuple satisfying Theorem~\ref{th:main}(iii), which is possible by Fubini. The first $k$ rows of the differential are independent almost everywhere. For any fixed $k$-tuple the locally constant ranks in Lemma~\ref{lem:rank} are at most $k<d$. Both conclusions follow from the constant rank theorem.
\end{proof}
\tocgroupentry{Reconstructing lattices from distance data}
\section{Explicit recovery in dimension two}\label{sec:plane}
In the plane a reflection can fix a codimension-one set of forms, so the path argument of Lemma~\ref{lem:degree} may fail. Instead, the covolume and two moments give a cubic whose roots are the conorms of an obtuse superbase. These unordered conorms, or their square roots, classify planar lattices \cite[Section~6]{CSvon}, \cite[Lemma~4.1 and Theorem~4.2]{Kurlin2}.

\begin{proof}[Proof of Theorem~\ref{th:plane}]
By discreteness, choose a basis $u,v$ minimizing $\norm{u}^2+\norm{v}^2$. Choose signs so that $p=-u\cdot v\ge0$. The three conorms $p,q,r$ are
\[
 p=-u\cdot v,\qquad q=\norm{u}^2-p,\qquad r=\norm{v}^2-p .
\]
Replacing either basis vector by $u+v$ gives $2p\le\min(\norm{u}^2,\norm{v}^2)$, so $q,r>0$. The Gram matrix and its determinant are
\[
  Q=\begin{pmatrix}p+q&-p\\-p&p+r\end{pmatrix},\qquad
  \det Q=pq+pr+qr=1 .
\]
The vectors $u,v,-u-v$ sum to zero, any two form a basis, and their pairwise inner products are $-p,-q,-r$. Permuting the vectors realizes every permutation of the pairs, so $\{p,q,r\}$ determines the shape.

The six inequalities for $\pm u,\pm v,\pm(u+v)$ define the cell. In the cyclic list $u,u+v,v,-u,-u-v,-v$, each consecutive pair $w,z$ forms a basis with $w\cdot z\ge0$. Each lattice vector in their cone is $iw+jz$ for nonnegative integers $i,j$. Its inequality follows from the two basis inequalities since $\norm{iw+jz}^2\ge i\norm{w}^2+j\norm{z}^2$.

Put $\ell=p+q=\norm{u}^2$, and choose a unit vector $e$ perpendicular to $u$ with $e\cdot v=1/\sqrt{\ell}$. On the bisector of $u$ write $x=u/2+te$. The other two strips give
\[
 \left|-\frac p2+\frac{t}{\sqrt{\ell}}\right|\le\frac{p+r}{2},
 \qquad
 \left|\frac q2+\frac{t}{\sqrt{\ell}}\right|\le\frac{q+r}{2}.
\]
Intersecting $[-r/2,p+r/2]$ and $[-q-r/2,r/2]$ for $t/\sqrt{\ell}$ gives $|t|\le r\sqrt{\ell}/2$. Permutation gives the other two pairs of sides. A zero conorm collapses a side to a point, contributing no flux.

Apply the divergence theorem to $x\norm{x}^{2m}$ for integers $m\ge1$. The divergence is $(2m+2)\norm{x}^{2m}$. With support distance $\sqrt{\ell}/2$, the flux through this segment and its opposite is
\[
 \sqrt\ell\int_{-r\sqrt\ell/2}^{r\sqrt\ell/2}(\ell/4+t^2)^m\dd t
   =\frac{r\ell^{m+1}}{4^m}\sum_{j=0}^m\binom mj\frac{r^{2j}}{2j+1}.
\]
Cyclic summation gives
\begin{equation}\label{eq:planeint}
 M_{2m}=\frac{1}{(2m+2)4^m}
 \sum_{\mathrm{cyc}} r(p+q)^{m+1}
       \sum_{j=0}^{m}\binom mj\frac{r^{2j}}{2j+1}.
\end{equation}
Set $a=p+q+r$, $b=pqr$, $c=a-b$, and $S_i=\sum_{\mathrm{cyc}}r(p+q)^i$. Using $pq+pr+qr=1$ gives
\[
 (p+q)(1+r^2)=c,\qquad S_1=2,\quad S_2=a+3b,\quad S_3=a^2+5ab-2.
\]
To verify these identities, expand $S_i=\sum_{\rho\in\{p,q,r\}}\rho(a-\rho)^i$ with repetitions counted. The power sums of orders two, three and four are $a^2-2$, $a^3-3a+3b$ and $a^4-4a^2+4ab+2$. Substitution into \eqref{eq:planeint} gives
\begin{align*}
 M_2&=\frac{2S_2+cS_1}{48}=\frac{a+b}{12},\\
 M_4&=\frac{8S_3+4cS_2+3c^2S_1}{1440}
     =\frac{(a+b)^2}{80}-\frac{b^2}{60}-\frac1{90}.
\end{align*}
To invert these relations, set $s=12M_2$. Then
\[
 b=\sqrt{60\left(\frac{s^2}{80}-\frac1{90}-M_4\right)},\qquad a=s-b,
\]
where the sign is fixed by $b\ge0$. The roots, with multiplicities, of
\[
                         X^3-aX^2+X-b
\]
are precisely $p,q,r$. In any order they give the basis
\[
 u=(\sqrt{p+q},0),\qquad v=\frac{1}{\sqrt{p+q}}(-p,1).
\]
Indeed, $p+q>0$ since $pq+pr+qr=1$, and $(p+q)(p+r)=1+p^2$ gives the required Gram matrix. The inversion also covers $b=0$ and repeated roots, including rectangles, the square and the hexagonal lattice.

One moment cannot suffice. On the two-dimensional shape space its rank is locally constant and at most one almost everywhere by Lemma~\ref{lem:rank}, giving positive-dimensional local fibers.
\end{proof}

The formula for $M_2$ agrees with de Jong and Shokrieh's tropical moment formula \cite[Example~8.3 and Section~10]{dJS}. For $p,q,r>0$, join two vertices by three parallel edges of these lengths with a common orientation. In the edge metric with diagonal $p,q,r$, the cycles $e_1-e_2,e_3-e_1$ have Gram matrix $Q$. Their formula gives $(p+q+r+pqr/(pq+pr+qr))/12$, or $(a+b)/12$ at unit area. The fourth moment provides the second equation for inversion.

\begin{remark}[Flat tori]\label{rem:tori}
Two distance moments distinguish all unit-area flat two-tori by Theorem~\ref{th:plane}. Proposition~5.16 of the third preprint version of \cite{MN} discusses reconstruction from the full law using critical radii. Example~3.18 of the fifth version proposes two nonisometric tori with the same law. For the stated generators $u=(1,0)$, $v=(1/3,1)$ and $v'=(2/3,1)$, however,
\[
 \diag(-1,1)[u\ v]=[u\ v']\begin{pmatrix}-1&-1\\0&1\end{pmatrix}.
\]
The reflection on the left and unimodular basis change on the right give an isometry.
\end{remark}

\section{The sharp threshold for random integer bases}\label{sec:integer}

A conull set can miss every normalized integer basis. Indeed, their Gram matrices are proportional to rational matrices, violating the genericity condition of Section~\ref{sec:gram}. The key to transferring Theorem~\ref{th:main} to integer bases is the \emph{openness} of its conull sets.

\begin{corollary}[Integer bases]\label{cor:integer}
Let $n\ge3$. For $H\in\Z_{>0}$, draw $B_H$ uniformly from the nonsingular integer $n\times n$ matrices with entries in $[-H,H]$. Put
\[
 L_H=|\det B_H|^{-1/n}B_H\Z^n,\qquad
 \mathcal A_H(\pp)=\{L'\in\cX:\F(L')=\F(L_H)\}.
\]
Allow all real unit-covolume shapes as competitors. Fix each exponent list independently of $H$. The following events have probability tending to one as $H\to\infty$.
\begin{enumerate}
\item[(i)] For almost every list of $d+1$ positive exponents, $\mathcal A_H(\pp)=\{L_H\}$.
\item[(ii)] For every fixed list of $1\le k\le d$ positive exponents, $\mathcal A_H(\pp)$ contains a shape distinct from $L_H$. If $k<d$, the local fiber at $L_H$ has dimension at least $d-k$.
\item[(iii)] For almost every list of $d$ positive exponents, $\mathcal A_H(\pp)$ is finite and has positive even cardinality, and $\F$ is a local $C^1$ diffeomorphism at each of its points.
\end{enumerate}
\end{corollary}

\begin{proof}
For each list we seek an open conull set $\mathcal U\subseteq\cX$ where the conclusion holds. For (i) apply Theorem~\ref{th:main}(i). For (ii) with $k<d$, use the constant rank neighborhoods of Lemma~\ref{lem:rank}. At rank $r\le k$ the local fiber has dimension $d-r\ge d-k$. For $k=d$ use $C\cup R$ from Proposition~\ref{prop:dichotomy}. On $C$ the local fiber has positive dimension, and on $R$ parity gives at least two shapes. For (iii) the open set $R$ is conull by Theorem~\ref{th:main}(iii).

To pass from shapes to matrices, put $m=n^2$ and lift $\mathcal U$ to $\widetilde{\mathcal U}\subseteq\cP$. On $\GL_n(\R)$ consider the normalized Gram map
\[
 \Phi(B)=|\det B|^{-2/n}B^TB .
\]
The coordinates $s=|\det B|^{1/n}$, $Q=\Phi(B)$ and $O=s^{-1}BQ^{-1/2}$ give a smooth product parametrization $B=sOQ^{1/2}$ with $s>0$, $O\in O(n)$ and $Q\in\cP$. In these coordinates $\Phi$ projects onto $Q$, so $\Phi^{-1}(\widetilde{\mathcal U})$ is open and conull.

In $[-1,1]^m$ let $K$ be the complement of this open set. Since the singular matrices also form a null set, $K$ is closed and null. Its indicator is Riemann integrable with integral zero, so its left-endpoint sums satisfy
\[
 \frac1{H^m}\sum_{j\in\{-H,\ldots,H-1\}^m}\mathbf 1_K(j/H)\longrightarrow0 .
\]
Upper faces add at most $(2H+1)^m-(2H)^m=O_m(H^{m-1})$ points. Only $o(H^m)$ grid points lie in $K$, including all singular ones. Thus $(2H+1)^m-o(H^m)$ points are nonsingular. Conditioning on nonsingularity preserves the limit, and $\Phi(B_H/H)=\Phi(B_H)$.
\end{proof}

This sampling weights each shape by the number of bases representing it in the box. Section~\ref{sec:grid} gives a convergence rate for fixed real orders.

\begin{remark}[Restricting the competitors]\label{rem:countable}
Let $\mathcal I_n$ consist of the shapes of all normalized nonsingular integer bases, with no height bound. For every $p>0$ outside a countable set, $M_p$ identifies $L_H$ among $\mathcal I_n$ with probability tending to one.

Each pair in $\mathcal I_n$ with distinct radial laws gives, by Section~\ref{sec:sample}, a nonzero analytic moment difference in $p$. Its zeros are isolated. Outside the countable union of these zero sets, a single order $p$ determines the law within $\mathcal I_n$.

Fix a successful list from Corollary~\ref{cor:integer}(i). Whenever that list identifies $L_H$ among all real shapes, so does its radial distribution, which determines every moment. This proves the claim.
\end{remark}

\section{Vonorms and the Conway--Sloane conjecture}\label{sec:vonorms}

The \emph{vonorm} of $c\in L/2L$ is $\nu_L(c)=\min_{v\in c}\norm{v}^2$. Conway and Sloane \cite[Section~3]{CSvon} conjectured that this function determines $L$ up to isometry. Two indexed tables agree if $\nu_L=\nu_{L'}\circ\alpha$ for some $\mathbb F_2$-linear isomorphism $\alpha:L/2L\to L'/2L'$.

In bases $B,B'$ of $L,L'$, let $A\in\GL_n(\mathbb F_2)$ represent $\alpha$. Row swaps and additions generate $\GL_n(\mathbb F_2)$ and lift to unimodular operations over $\Z$. Thus some $U\in\GL_n(\Z)$ reduces to $A$ modulo two. Replacing $B'$ by $B'U$ makes $\alpha$ the identity in coordinates, aligning the labels.

Using tropical theta constants, Dutour Sikiri\'c and Kummer \cite[Lemma~5.2, Theorem~5.3 and Corollary~6.3]{DK} prove injectivity on each iso-edge domain and establish the conjecture in dimension five and for pairs of matroidal forms. Mandelshtam \cite[Corollaries~6.6 and~7.2]{Mandelshtam} characterizes matroidal forms by nonnegativity of their conorms. Thus for two forms with nonnegative conorms, equality of indexed vonorm tables implies integral equivalence.

With covolume fixed, what survives the loss of class labels? Let $\mathcal V(L)$ be the multiset of $\nu_L(c)$ over nonzero classes $c$. By Section~\ref{sec:gram}, a class contributes a relevant pair exactly when its minimizers form one opposite pair $\pm v$.

\begin{corollary}[Unordered vonorms]\label{cor:vonorms}
For $n\ge2$, let $L\in\cX$ have an arithmetically generic Gram matrix. If $L'\in\cX$ satisfies $\mathcal V(L')=\mathcal V(L)$, then $L'$ is isometric to $L$. Thus at any fixed covolume the unordered vonorms determine almost every lattice among all lattices of that covolume.
\end{corollary}

\begin{proof}
For a Gram matrix $G$, the vonorms and the entries of $G$ have the same $\Q$-span. Each vonorm is $G[v]$ for some $v\in\Z^n$. For the reverse inclusion, following \cite[Lemma~3.1]{DK} and \cite[Lemma~6.4]{Mandelshtam}, choose a minimizer $v$ in each of the $N$ classes $e_i$ and $e_i+e_j$ $(i<j)$. The chosen values form $Aq$, where $q=((G_{ii})_i,(2G_{ij})_{i<j})^T$ and the rows of $A$ are $((v_i^2)_i,(v_i v_j)_{i<j})$. Modulo two, $A$ is block lower triangular with identity diagonal blocks. Thus $\det A$ is odd, so the chosen values span the entries of $q$ over the rationals.

This span is independent of the labeling. Let $Q,Q'$ be Gram matrices of $L,L'$. By genericity the $N$ upper triangular entries of $Q$ are rationally independent. The common vonorms therefore span a space of dimension $N$, forcing the same independence for $Q'$. For either form a tie between $v$ and $w\ne\pm v$ would give a nontrivial rational relation since $vv^T\ne ww^T$. Thus each nonzero class gives a single relevant pair. Taking square roots and counting both signs yields identical relevant length multisets. Proposition~\ref{prop:rigid} gives an isometry. Common rescaling handles any fixed covolume.
\end{proof}

\subsection{Equal relevant lengths and different radial distributions}

Kurlin \cite[Example~6.5]{Kurlin3} exhibits a transposition of vonorms. Bright's example, recorded by Bernstein, Andrews and Xerri \cite[Section~3.2]{BAX}, has equal sorted lists but reduced Gram determinants $358$ and $366$. Oishi-Tomiyasu \cite[Example~3]{OishiTomiyasu} showed that equal determinants and equal sorted vonorms need not imply isometry. Her family has two repeated pairs of vonorms. We compute the distinguishing facet areas at $t=1$.

\paragraph{Facet areas in Oishi-Tomiyasu's example.}
In the order of \cite[Example~3]{OishiTomiyasu}, the Gram matrices at $t=1$ are
\[
 Q_1=\begin{pmatrix}6&-2&-2\\-2&12&-3\\-2&-3&12\end{pmatrix},
 \qquad
 Q_2=\begin{pmatrix}6&-3&-1\\-3&12&-5\\-1&-5&14\end{pmatrix}.
\]
Both have determinant $690$ and sorted vonorms $(6,12,12,14,14,16,18)$. For the basis $b_1,b_2,b_3$ of either form, put $b_0=-b_1-b_2-b_3$ and $p_{ij}=-b_i\cdot b_j$ for $i\ne j$. All six weights are positive in each case. The unique class of value $6$ is represented by $\pm b_1$, so the nearest two facets lie at distance $\sqrt6/2$. For the cut $\{1\}\mid\{0,2,3\}$ the internal weights $(p_{02},p_{03},p_{23})$ are $(7,7,3)$ and $(4,8,5)$, respectively. Their pairwise products sum to
\[
 q_1=7\cdot7+2\cdot7\cdot3=91,\qquad
 q_2=4\cdot8+4\cdot5+8\cdot5=92 .
\]
By the facet-area formula of Lemma~\ref{lem:cuts}, with the original covolume $\sqrt{690}$ restored, the two opposite facets together have area $\mathcal A_i=2q_i\sqrt6/\sqrt{690}$ for $Q_i$. Thus
\[
             \frac{\mathcal A_1}{\mathcal A_2}=\frac{91}{92}.
\]
The ratio is unchanged by common rescaling to unit covolume.

\paragraph{Seven distinct vonorms.}
The next two lattices have equal determinants and seven distinct vonorms. Either the second moment or the total facet area at one distance distinguishes them.

\begin{example}[An equal-covolume pair]\label{ex:equal}
Consider the positive definite Gram matrices
\[
 G_1=\begin{pmatrix}13&-4&-8\\-4&15&-8\\-8&-8&19\end{pmatrix},
 \qquad
 G_2=\begin{pmatrix}13&-5&-6\\-5&15&-9\\-6&-9&19\end{pmatrix}.
\]
Both have determinant $D=1097$. The unit-covolume lattices $L_i$ with Gram matrices $D^{-1/3}G_i$ have identical multisets of vonorms and of relevant lengths. They are nonisometric and satisfy $M_2(L_1)-M_2(L_2)=2/1097^{4/3}$. At the common facet distance $\sqrt{13}/(2D^{1/6})$, the ratio of the total facet areas of $L_1$ and $L_2$ is $57/49$.
\end{example}

\begin{proof}
First use the unscaled basis vectors $b_1,b_2,b_3$ for either matrix $G$. Set $b_0=-b_1-b_2-b_3$ and $p_{ij}=-b_i\cdot b_j$ for $i\ne j$. The weights in the order $01,02,03,12,13,23$ are respectively
\[
          (1,3,3,4,8,8),\qquad (2,1,4,5,6,9).
\]
For $x\in\Z^3$ put $x_0=0$. Expanding gives
\[
             x^TGx=\sum_{0\le i<j\le3}p_{ij}(x_i-x_j)^2 .
\]
The binary representative minimizes every summand. Positivity forces equal coordinates within parity groups and absolute differences one across groups. Since the even group contains $x_0=0$, only the binary representative and its negative minimize in a nonzero class. All seven classes give relevant pairs.

For $S\subseteq\{1,2,3\}$ write $b_S=\sum_{i\in S}b_i$. Before normalization the squared lengths are as follows.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
$S$ & $\{1\}$ & $\{2\}$ & $\{3\}$ & $\{1,2\}$ & $\{1,3\}$ & $\{2,3\}$ & $\{1,2,3\}$\\
\midrule
$\norm{b_S}^2$ for $G_1$ & 13&15&19&20&16&18&7\\
$\norm{b_S}^2$ for $G_2$ & 13&15&19&18&20&16&7\\
\bottomrule
\end{tabular}
\end{center}
The rows agree as multisets. An isometry must match the unique relevant pairs of squared lengths $13$ and $15$ up to sign, yet their absolute inner products are $4$ and $5$. Nor can an additive map match the indexed vonorms. The sums of the classes of values $13$ and $15$ have respective values $20$ and $18$. Rescaling multiplies squared lengths and inner products by $D^{-1/3}$, preserving both conclusions.

The table gives identical facet distances and counts in Corollary~\ref{cor:facets}. For the areas consider the cut $\{1\}\mid\{0,2,3\}$ of squared length $13$ before normalization. Its internal edges are $02,03,23$. The pairwise products of their weights sum to
\[
 q_1=3\cdot3+3\cdot8+3\cdot8=57,\qquad
 q_2=1\cdot4+1\cdot9+4\cdot9=49 .
\]
Only the two opposite facets for this cut lie at distance $\sqrt{13}/2$ before normalization. For Lemma~\ref{lem:cuts}, dilate by $D^{-1/6}$ to unit covolume. Edge weights scale by $D^{-1/3}$ and pairwise products by $D^{-2/3}$, giving $v_I=13D^{-1/3}$ and $A_I=q_iD^{-2/3}$ in the lemma's notation. At distance $\sqrt{13}/(2D^{1/6})$ the combined facet area is
\[
             2A_I\sqrt{v_I}=2q_i\sqrt{13}\,D^{-5/6}.
\]
The ratio of the total areas for $L_1$ and $L_2$ is therefore $q_1/q_2=57/49$.

View the six $p_{ij}$ as edge weights on the complete graph on $\{0,1,2,3\}$. Let $S_1$ be their sum and $S_2$ the sum of their products around the three undirected four-cycles. For $K$, sum over vertices the product of the three incident weights times the sum of the three nonincident ones. The Barnes--Sloane formula \cite{BS} in the form \cite[equations (1) and (6)]{CSiso} gives for the normalized lattice
\[
        M_2(L_i)=\frac{DS_1+2S_2+K}{12D^{4/3}} .
\]
Here the weights come from $G_i$ before normalization, and $M_2$ at unit covolume is three times the normalized second moment per coordinate in \cite{CSiso}. Substitution gives
\[
\begin{array}{c|rrr|r}
 &S_1&S_2&K&DS_1+2S_2+K\\ \hline
 G_1&27&576&3316&34087\\
 G_2&27&588&3268&34063
\end{array}
\]
and the difference of the numerators is $24$, as required.
\end{proof}

Thus distances and counts alone in Corollary~\ref{cor:facets} do not suffice, even at fixed covolume. Both radial laws and indexed vonorms distinguish this pair, in agreement with Theorem~\ref{th:radial} and the Conway--Sloane conjecture.

\subsection{The effect of a transposition on the covolume}

\begin{remark}[Why the covolume matters]\label{rem:swap}
The fixed-covolume hypothesis of Corollary~\ref{cor:vonorms} is essential in dimension three. On a nonempty open set of unit-covolume shapes, every lattice has a competitor of different covolume with the same unordered vonorms.

To analyze the transposition in \cite[Example~6.5]{Kurlin3}, write
\[
 X=\begin{pmatrix}a&s&t\\ s&b&u\\ t&u&c\end{pmatrix},
 \qquad V_S=\mathbf{1}_S^T X\mathbf{1}_S
 \quad(\varnothing\ne S\subseteq\{1,2,3\}),
\]
where $X$ is real symmetric and $\mathbf{1}_S$ is the indicator vector of $S$. We omit braces and commas in subscripts, writing $V_{12}$ for $V_{\{1,2\}}$. Set
\[
 \delta=\frac{V_{23}-V_{12}}2=u-s+\frac{c-a}{2}.
\]
Let $T$ replace $(s,u)$ by $(s+\delta,u-\delta)$, fixing $a,b,c,t$. The new pair values are $V_{12}+2\delta=V_{23}$ and $V_{23}-2\delta=V_{12}$. The other five are fixed, including $V_{123}$ since $s+u$ is unchanged. The swap negates $\delta$, so $T$ is a rational linear involution. Its effect on the determinant is
\begin{equation}\label{eq:transposition}
 4\bigl(\det(TX)-\det X\bigr)
   =(V_{23}-V_{12})(V_1-V_3)(V_{123}-V_2).
\end{equation}
Indeed, substituting in $\det X=abc+2stu-au^2-bt^2-cs^2$ gives
\begin{align*}
 \det(TX)-\det X
 &=\delta\bigl(2t(u-s-\delta)+2au-2cs-(a+c)\delta\bigr)\\
 &=\tfrac12\delta(a-c)(a+c+2s+2t+2u),
\end{align*}
which proves \eqref{eq:transposition}.

Suppose $X$ and $TX$ both have strictly negative off-diagonal entries and positive row sums. The row sums give the weights $p_{0i}$ of Example~\ref{ex:equal} and the negated off-diagonal entries give $p_{ij}$ for $1\le i<j\le 3$. All weights are positive. The same sum of squares proves positive definiteness, and the parity argument identifies the seven binary values as the nonzero-class vonorms. For distinct values, \eqref{eq:transposition} forces different covolumes. In Example~\ref{ex:equal} the pair values undergo a three-cycle from $(20,16,18)$ to $(18,20,16)$ with equal determinants.

Now apply the transposition to the unscaled $X=G_2$ alone. Then $\delta=-1$, the off-diagonal entries $(s,t,u)$ of $TX$ are $(-6,-6,-8)$ and its row sums are $(1,1,5)$. Thus
\[
 \det(TG_2)=1097+\tfrac14(16-18)(13-19)(7-15)=1073 .
\]
The strict inequalities and distinctness persist near $G_2$. Scaling both forms by $(\det X)^{-1/3}$ normalizes the source and rescales both lists equally. The sources fill a neighborhood of $1097^{-1/3}G_2$ in $\mathcal P_3$, since for every nearby $Q$ we may take $X=1097^{1/3}Q$. Its projection to $\mathcal X_3$ is open.

Almost every such source is arithmetically generic. For any nonzero homogeneous polynomial $P$ over $\Q$, the composition $P\circ T$ is nonzero and homogeneous of the same degree since $T$ is invertible over $\Q$. Positive scaling preserves genericity, so a generic source has a generic rival.
\end{remark}

\section{Universal recovery in dimension three}\label{sec:allthree}

The proof of Theorem~\ref{th:three} has two steps. We extract the facet count and \emph{total} area at each distance from the radial law. We then use these data to recover the lattice (Corollary~\ref{cor:facets}), allowing missing classes and repeated distances. We assume unit covolume until the final rescaling.

\subsection{Recovering facet areas}

\begin{lemma}\label{lem:area}
In dimension three, $W_L$ determines the sum of the areas of the facets at each distance from zero.
\end{lemma}
\begin{proof}
Write $h=h_F$ for the squared distance to a facet plane and $g=h_E$ for the squared distance to the line of an edge $E$ of $F$. The foot on $F$ is in its relative interior, so $g>h$ and $\delta_{FE}=\sqrt{g-h}$. Off the face levels, put
\[
 H(u)=3W_L(u)-2uW_L'(u)=\sum_F\sqrt{h_F}\,W_F(u).
\]
Let $m_E(u)$ count points of $E$ at squared radius $u$. It vanishes for $u<g$ and is constant between face levels even if the foot lies outside $E$. For $u>g$ off the levels, each intersection contributes $1/(2\sqrt{u-g})$ to the clipped-length derivative, giving $W_E'(u)=m_E(u)/(2\sqrt{u-g})$. The derivative may fail to exist at an endpoint level.

Differentiate \eqref{eq:ode} for $F$. The terms $2W_F'$ cancel. On each interval avoiding all face levels this gives
\begin{equation}\label{eq:partial}
 -4H''(u)=
 \sum_{h<g<u}\frac{\sqrt{h(g-h)}\,m_{h,g}(u)}
                       {(u-h)\sqrt{u-g}},\qquad
 m_{h,g}(u)=\sum_{\substack{E\subset F\\ h_F=h,\ h_E=g}}m_E(u),
\end{equation}
where the last sum is over facet--edge incidences.

To compare two cells, remove the face levels of both. On each remaining interval the functions $1/((u-h)\sqrt{u-g})$ for distinct pairs in \eqref{eq:partial} are linearly independent over the constants. Indeed, group a relation as $\sum_g R_g(u)/\sqrt{u-g}=0$ with rational $R_g$. Analytic continuation around one $g$ changes the sign of that summand alone. Subtracting the two relations forces each $R_g$ to vanish. Partial fractions then separate the values of $h$.

Set the counts for absent pairs to zero. Equal radial laws now give equal $m_{h,g}$ almost everywhere.

Integrating the clipped-length derivatives gives the total edge length for each group of incidences. Triangulating each facet from its foot gives
\[
 2\sum_{F:\,h_F=h}\vol_2(F)=
 \sum_{g>h}\sqrt{g-h}\int_g^\infty\frac{m_{h,g}(u)}{2\sqrt{u-g}}\,\dd u .
\]
This argument uses no separation assumption on the face levels.
\end{proof}

\subsection{Seven classes and their facet areas}

In the superbase description \cite{CSvon,Kurlin3}, four vectors $b_0,b_1,b_2,b_3$ sum to zero and any three form a basis. By discreteness choose a superbase minimizing $\sum_i\norm{b_i}^2$. It is obtuse, meaning $p_{ij}=-b_i\cdot b_j\ge0$ for $i\ne j$. Indeed, if $b_i\cdot b_j>0$, replacing $(b_i,b_j,b_k,b_l)$ by $(-b_i,b_j,b_k+b_i,b_l+b_i)$ preserves the superbase property and decreases the sum by $2b_i\cdot b_j$. Put $S=\sum_{i<j}p_{ij}$.

The graph of positive weights on $\{0,1,2,3\}$ is connected, since
\[
 \Big\|\sum_i t_i b_i\Big\|^2=\sum_{i<j}p_{ij}(t_i-t_j)^2
\]
vanishes only when all $t_i$ agree.

A nonempty proper subset $I$ of the four indices, identified with its complement, represents the nonzero class of $b_I=\sum_{i\in I} b_i$ modulo $2L$. These are the seven cuts. The binary representative minimizes each summand above, so its vonorm is
\[
             v_I=\norm{b_I}^2=\sum_{i\in I,\,j\notin I}p_{ij}.
\]
Let $A_I$ be the facet area for $b_I$ divided by $\sqrt{v_I}$, or zero for a missing facet. By Section~\ref{sec:gram}, each facet class has exactly two minimizers $\pm b_I$, giving opposite facets of equal area. For every squared length $v>0$, Proposition~\ref{prop:jump} and Lemma~\ref{lem:area} thus determine
\[
 \#\{I:v_I=v,\ A_I>0\}=\frac{m_L(v/4)}{2},\qquad
 \sum_{I:\,v_I=v} A_I=\frac{1}{2\sqrt v}\sum_{F:\,h_F=v/4}\vol_2(F).
\]
Here $I$ runs over cuts modulo complementation and $F$ over both signs. A class without a facet contributes zero even if its vonorm coincides with an observed value.

The formula for $A_I$ specializes the facet-area formula of Cesaroni and Novaga \cite[Section~2, equations (4)--(8)]{CNlocal} to unit covolume. Their zonotope description also identifies the facet cuts \cite[Propositions~2.3--2.5]{CNarea}. In their notation a face has area $q_i\sqrt{c_i}/\sqrt{D}$, with Gram determinant $D$ and $c_i=v_I$. Thus $A_I=q_i$ when $D=1$. We give the calculation to explain how the area sums encode the quadratic data $B_I$ needed to recover the labels.

\begin{lemma}\label{lem:cuts}
Let $E_I$ be the edges of the complete graph internal to either side of the cut. Then
\[
 A_I=\sum_{\{e,f\}\subseteq E_I}p_e p_f,\qquad
 B_I:=(S-v_I)^2-2A_I=\sum_{e\in E_I}p_e^2.
\]
In particular $A_I>0$ exactly when the positive edges connect each side internally.
\end{lemma}
\begin{proof}
Let $d_1,d_2,d_3$ be dual to $b_1,b_2,b_3$ and put $d_0=0$. We claim that the Voronoi cell is the sum of the centered segments with vectors $p_{ij}(d_i-d_j)$. In direction $y=\sum_i t_i b_i$ this sum has support function $\frac12\sum p_{ij}|t_i-t_j|$. For integral $t_i$ the support is at most $\norm{y}^2/2$, proving inclusion in $V$.

For the reverse inclusion, subtract the minimum from arbitrary real $t_i$ and express the result as a nonnegative combination of indicators of nested upper level sets. Summing the corresponding Voronoi inequalities for $b_I$ gives the desired support bound because the absolute differences $|t_i-t_j|$ add under this decomposition.

The supporting face for $b_I$ is a translate of the sum of segments indexed by $E_I$. Its area is the sum of their pairwise parallelogram areas, since each segment adds its length times the perpendicular projection length of the preceding sum.

Two distinct internal edges and a crossing edge form a tree. Deleting leaves and using unit covolume gives absolute determinant one for the three unweighted dual differences. The internal differences are perpendicular to $b_I$, and the crossing difference pairs with $b_I$ to $\pm1$. Dividing this volume by the absolute normal component of the crossing difference gives area $\sqrt{v_I}$ for the internal parallelogram. This proves the area formula even for degenerate faces. The remaining claims follow since the internal edges form a triangle or two disjoint edges.
\end{proof}

Identify the seven cuts with the points of the Fano plane, whose lines are the triples $\{x,y,x+y\}$ of distinct nonzero classes. Write $i$ for a singleton and $ij$ for the cut $\{i,j\}\mid\{k,l\}$. Give the line of pair cuts weight zero and the line $\{i,j,ij\}$ weight $p_{kl}$, with $\{k,l\}$ complementary to $\{i,j\}$. Denote these weights by $p_\ell$. Positive-weight lines through $x$ correspond to its positive internal edges. Hence
\begin{equation}\label{eq:fano}
 S-v_x=\sum_{\ell\ni x}p_\ell,\qquad
 B_x=\sum_{\ell\ni x}p_\ell^2,\qquad
 \sum_x v_x=4S,\qquad p_\ell=S-\tfrac12\sum_{x\in\ell}v_x .
\end{equation}
The last two identities use three points on each line and one intersection point for every two distinct lines.

\subsection{Missing classes}

\begin{lemma}\label{lem:missing}
For a unit-covolume lattice, suppose we know at each observed squared length $v$ the number of opposite facet pairs with $v_I=v$ and the sum of $A_I$ over those pairs. These data either determine the shape directly or recover the multiset of all seven $v_x$ and the sum of $B_x$ at each distinct value of $v_x$.
\end{lemma}
\begin{proof}
Classify the connected positive graph by edge count. It is a tree, a triangle with a pendant edge, a four-cycle, the complete graph minus one edge, or the complete graph. Counting cuts with both sides connected gives $3,4,6,6,7$ relevant pairs, respectively. In the first two cases the count identifies the graph and we recover the shape directly.

For a tree the three edge differences $t_i-t_j$ are independent integral coordinates modulo constants. The lattice is orthogonal with the three observed squared lengths.

For a triangle with a pendant edge, the pendant edge difference is a free integral coordinate. The lattice splits orthogonally into a line of squared length $t$ and a plane with relevant squared lengths $a,b,c$. These satisfy strict triangle inequalities since each sums two of the three positive planar weights. Four times the Gram determinant equals
\[
      t D(a,b,c),\qquad D(a,b,c)=2(ab+bc+ca)-a^2-b^2-c^2.
\]
If $a$ is also a candidate for the line, subtraction gives
\[
 0=tD(a,b,c)-aD(t,b,c)=(t-a)\bigl(ta-(b-c)^2\bigr).
\]
As $a,t>|b-c|$, the line value is unique. The three planar weights are then $(a+b-c)/2$ and its cyclic analogues.

Six relevant pairs leave two possible graphs. We recover the missing vonorm without choosing between them. Write $m$ for that vonorm and $J,K$ for the sum and sum of squares of the six observed values. From \eqref{eq:fano},
\[
 \sum_x B_x=3\sum_\ell p_\ell^2,\qquad
 \sum_x v_x^2=2S^2+2\sum_\ell p_\ell^2,\qquad
 \sum_x A_x=S^2-\tfrac14\sum_x v_x^2.
\]
The missing area is zero. Using $4S=J+m$ yields
\[
 16\sum_x A_x=J^2-4K+2Jm-3m^2 .
\]
Since $m\le S$, we have $m\le J/3$. The right side is strictly increasing on this range, so it determines $m$ even if the missing value coincides with an observed one.

For seven relevant pairs all seven values are already observed. In either case $4S=\sum_x v_x$ is now known. For each distinct value $v$, put $k_v=\#\{x:v_x=v\}$, counting also any missing class. Then
\[
 \sum_{x:\,v_x=v} B_x=k_v(S-v)^2-2\sum_{x:\,v_x=v} A_x .
\]
The last sum is known since a missing class contributes zero.
\end{proof}

\subsection{Restoring the labels, including repeated values}

\begin{lemma}\label{lem:fanomatch}
Let two Fano planes on the same seven points have the same values $v_x$. Suppose both satisfy \eqref{eq:fano} with nonnegative line weights, including a zero in each plane. If the sums of $B_x$ agree for each point value, there is a value-preserving isomorphism.
\end{lemma}
\begin{proof}
Write $\mathcal F,\mathcal G$ for the two line sets. We first align one line by permuting points of equal value. Once this line is fixed, each of its three points determines a pairing of the four points off it. Matching these pairings will align all six remaining lines.

\emph{Obtaining a common line.}
First suppose the values are distinct. Choose a zero-weight line $T$ of $\mathcal G$, so that $\sum_{x\in T}v_x=2S$. In $\mathcal G$,
\[
 \sum_{x\in T}B_x=\sum_{\ell\in\mathcal G}p_\ell^2=\tfrac13\sum_xB_x .
\]
These sums agree in $\mathcal F$ because the point values are distinct. If $T$ is not a line of $\mathcal F$, three lines of $\mathcal F$ meet it twice, three meet it once and one misses it. Write $a,b,c$ for the first three weights and $e$ for the last one. Summing $S-v_x$ and $B_x$ over $T$ and subtracting the respective total line weights and total squared weights yields
\[
                  a+b+c=e,\qquad a^2+b^2+c^2=e^2.
\]
All three weights $a,b,c$ are positive. A zero weight would give a second triple of sum $2S$ sharing two points with $T$, forcing the remaining points to have equal values. Squaring the first equality now contradicts the second.

Now suppose two values coincide. If the planes already share a line, we are done with this step. Otherwise each unordered pair lies on two distinct lines, one in each plane. Map it to the pair of third points on these lines. We prove injectivity on the 21 pairs.

Suppose distinct pairs have the same image $\{a,b\}$. There are two cases, according to which third point each plane supplies.

If both pairs give $a$ in $\mathcal F$, they are disjoint. The remaining lines through $a$ in $\mathcal F$ and $b$ in $\mathcal G$ both consist of $a,b$ and the unused point.

If the third points occur in opposite orders, the two lines in $\mathcal F$ intersect in a point of both original pairs. In either plane the third line through this intersection must contain the two unused points.

Either case gives a common line, a contradiction. Thus the map is bijective. Take the preimage of two equal-valued points. Swapping these points in one plane preserves the data and aligns the lines through the preimage pair.

\emph{Matching the other six lines.}
For a plane $\mathcal F$ introduce the cubic
\[
 C_{\mathcal F}(v)=\sum_{\ell\in\mathcal F}\prod_{x\in\ell}v_x .
\]
Expand $B_x=\sum_{\ell\ni x}(S-\frac12\sum_{y\in\ell}v_y)^2$. Apart from the cross terms $\frac12\partial_{v_x} C_{\mathcal F}$, the result depends only on $v_x$ and the multiset of the other six values, since the lines through $x$ partition the remaining points into pairs. Grouping by equal values, we see that for every scalar function $f$ the two planes agree on
$\sum_x f(v_x)\partial_{v_x}C$. Taking $f(t)=t$ gives equality of the cubics at $v$ by homogeneity.

Write $x_1,\ldots,x_4$ for the values off the common line. The two other lines through each point on it define a pairing $r=ij\mid kl$ of the four points. Each pairing occurs exactly once, since each pair of points lies on a unique line. Put $q_r=x_ix_j+x_kx_l$ and let $P_r$ and $P'_r$ be the values assigned to pairing $r$ in the two planes. The first cubic is $\prod_r P_r+\sum_r P_r q_r$, with product independent of the assignment. We claim that
\[
 \sum_r P_r q_r=\sum_r P'_r q_r,\qquad
 \sum_r P_r^2 q_r=\sum_r (P'_r)^2 q_r .
\]
Comparing cubics gives the first identity. For the second take $f(t)=t^2$. The common line contributes equally in both planes. For $P_r q_r$ the four derivatives off the common line contribute $P_r(e_1 q_r-e_3)$, where $e_1,e_3$ are elementary symmetric functions of the four $x_i$. These terms cancel by the first identity and equality of the sums on the common line. The derivatives at the line points give the second identity.

Together with $\sum_r q_r$, these identities form a Vandermonde system for the sum of $q_r$ at each distinct line value. Three distinct values determine each $q_r$. If two agree, the unique value receives the same $q_r$ in both planes, leaving the same multiset of two $q_r$ values. If all agree, any assignment works.

Thus the assignments differ only by interchanges of equal line values or equal $q_r$'s. We can realize each interchange of equal $q_r$'s by permuting equal off-line values, since
\[
 q_{12\mid34}-q_{13\mid24}=(x_1-x_4)(x_2-x_3)
\]
and either transposition from a vanishing factor interchanges just those two pairings. Such swaps generate all permutations within each block of equal $q_r$'s. We can then match the line points according to the pairings while preserving their values, giving the required isomorphism.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:facets}]
Each opposite pair corresponds to a different nonzero class modulo $2L$, so there are at most seven pairs. Decomposing the cell into pyramids with common apex at the origin gives its volume
\[
                         c=\tfrac13\sum_i r_iS_i .
\]
Scale the lattice by $c^{-1/3}$. In the resulting unit-covolume lattice the observed squared lengths, pair counts and sums of normalized areas are
\[
 w_i=\frac{4r_i^2}{c^{2/3}},\qquad
 \#\{I:v_I=w_i,\ A_I>0\}=\frac{m_i}{2},\qquad
 \sum_{I:\,v_I=w_i}A_I=\frac{S_i}{2c^{2/3}\sqrt{w_i}} .
\]
Indeed, the facet plane bisects its relevant vector, and each opposite pair has two equal areas.

Apply Lemma~\ref{lem:missing} to two lattices with the same triples. Unless it already determines the shape, label the seven values in the same order. Lemma~\ref{lem:fanomatch} gives a value-preserving isomorphism $\phi$ of Fano planes. Extend it by $\phi(0)=0$. For distinct nonzero $x,y$, the third point on their line is $x+y$, so $\phi(x+y)=\phi(x)+\phi(y)$. This also holds if $x=y$ or either class is zero. Thus $\phi$ is $\mathbb F_2$-linear and preserves line weights by \eqref{eq:fano}.

To match the Gram matrices, choose the pair line in one plane and transport it to the other. Its image has weight zero, so it suffices to realize any zero-weight line as the pair cuts of an obtuse superbase. The original pair line needs no change. For the line $\{i,j,ij\}$ we have $p_{kl}=0$. Replace the superbase by
\[
             b_k,\quad -b_l,\quad b_i+b_l,\quad b_j+b_l .
\]
These vectors sum to zero, the first three form a basis, and all six inner products are nonpositive by $b_k\cdot b_l=0$ and the original superbase relations. Their classes form the complement of the chosen line.

Now match the four singleton classes by $\phi$. Additivity matches each $ij$ to the sum of the corresponding singletons. Singleton values give the diagonal entries, and $2b_i\cdot b_j=v_{ij}-v_i-v_j$ gives the rest. Thus the normalized lattices are isometric. Restoring the common scale proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:three}]
For volume $c$ the probability of distance at most $r$ equals $\kappa_3r^3/c$ for small $r$. This determines $c$ and hence the unit-covolume law $W_L$. Proposition~\ref{prop:jump} recovers facet distances and multiplicities, Lemma~\ref{lem:area} the total area at each distance, and Corollary~\ref{cor:facets} the isometry class. At fixed covolume Theorem~\ref{th:radial} shows that almost every list of $2d+1=11$ positive exponents tests equality of laws for all pairs simultaneously.
\end{proof}
\tocgroupentry{Supplementary lengths and stability in dimension three}
\section{Three moments supplement the unordered vonorms}\label{sec:seven}

Recovering the lattice from unordered vonorms requires two steps. We first partition the values into singleton and pair cuts, then assign the pair values to slots. The second moment resolves the assignment for a fixed partition. It separates the lattices in Example~\ref{ex:equal} but fails for the integral pair below. The fourth and sixth moments resolve competing partitions. Section~\ref{sec:six} treats missing classes. Section~\ref{sec:sharp} shows why each order is needed.

\subsection{The cut partition and the second moment}
Use the obtuse superbase of Section~\ref{sec:allthree}. At $p_{ij}=0$ the replacement
\begin{equation}\label{eq:flip}
   (b_i,b_j,b_k,b_l)\ \longmapsto\
   (-b_i,b_j,b_k+b_i,b_l+b_i).
\end{equation}
preserves both the lattice and obtuseness. Taking inner products shows that it exchanges $p_{ik},p_{il}$ and fixes the other weights. We call this operation a \emph{flip}. Write $P$ for the total conorm and $v$ for the covolume.
Assign the singleton values $a,b,c,d$ to labels $1,2,3,0$ and the pair values $x,y,z$ to slots $12,13,23$, respectively. Counting crossing edges gives
\[
 a+b+c+d=x+y+z=2P,\qquad P=\sum_{i<j}p_{ij}.
\]
A choice of slots gives the Gram matrix
\begin{equation}\label{eq:form}
 \Gamma(a,b,c\,;x,y,z)=\frac12
 \begin{pmatrix}
 2a&x-a-b&y-a-c\\
 x-a-b&2b&z-b-c\\
 y-a-c&z-b-c&2c
 \end{pmatrix}.
\end{equation}
Its row sums are $p_{01},p_{02},p_{03}$ and its off-diagonal entries are the negatives of the remaining weights. At $p_{ij}=0$, the flip \eqref{eq:flip} replaces the pair triple by the old $ij$ value and the two old singletons $k,l$.

Write $D=\det\Gamma=v^2$. Let $S_2$ sum the weight products around the three undirected four-cycles. For $K$, sum over vertices the product of the incident weights times the sum of the nonincident weights. The Barnes--Sloane identity \cite{BS,CSiso} gives
\begin{equation}\label{eq:bs2}
     12D\mu_2=DP+W,\qquad W=2S_2+K .
\end{equation}
Thus the covolume, vonorm multiset and second moment determine $D,P,W$. In each comparison $\Delta$ denotes the first quantity minus the second.

\subsection{An integral collision and its deformations}
\begin{theorem}[Equal second moments with seven distinct values]\label{th:collision}
Consider lattices with the integral Gram matrices
\[
 G_1=\begin{pmatrix}70&-11&-30\\-11&66&-49\\-30&-49&126\end{pmatrix},
 \qquad
 G_2=\begin{pmatrix}70&-5&-51\\-5&66&-22\\-51&-22&114\end{pmatrix}.
\]
Both have Gram determinant $307064$, sorted vonorms
$(66,70,82,94,114,126,136)$ and probability second moment
\[
               \mu_2=\frac{10035851}{614128}.
\]
All seven classes give facet pairs. The ratio of the total areas of the nearest facets, in the displayed order, is $3643/3379$. The fourth moments satisfy
\[
                  \mu_4(G_1)-\mu_4(G_2)=-\frac{11852148}{38383^2}.
\]
The fourth moments thus rule out an isometry. The covolumes, vonorm multisets and second moments remain equal in a one-parameter family containing infinitely many pairs up to common scaling.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{th:collision}]
In the order $01,02,03,12,13,23$ the two lists of conorms are
\[
        (29,6,47,11,30,49),\qquad(14,39,41,5,51,22).
\]
All are positive, so each binary cut is the unique minimum up to sign in its parity class. The ordered singleton and pair lists are
\[
 \begin{array}{c|c|c}
   & (a,b,c,d)&(x,y,z)\\\hline
   G_1 &(70,66,126,82)&(114,136,94)\\
   G_2 &(70,66,114,94)&(126,82,136)
 \end{array}
\]
Both forms give $D=307064$, $P=172$ and $DP+W=60215106$ by expansion. The values $66$ and $70$ each occur once. Their minimizing representatives have absolute inner product $11$ in one lattice and $5$ in the other, ruling out isometry.

The nearest facets correspond to singleton $2$, with internal edges $01,03,13$. By Lemma~\ref{lem:cuts} their combined area is $2q\sqrt{66}/\sqrt D$, where $q$ sums the three pairwise products of internal weights. Thus
\[
       q_1=29\cdot47+29\cdot30+47\cdot30=3643,\quad
       q_2=14\cdot41+14\cdot51+41\cdot51=3379 .
\]

Section~\ref{sub:integral} gives the exact fourth-moment formula. Independently, \texttt{check\_cells.py} uses the original Gram matrices and both facets per pair. Over the denominator $1414324501440$ the numerators $465536615375537$ and $465547993437617$ give the claimed difference.
For the family, let $t$ be near $1/8$, put $B=\sqrt{5+4t^2}$, $T=B+2$, and set
\[
\begin{array}{lll}
 a=T+t,&c=T+B+1+3t,&x=T+B+1-3t,\\
 b=T-t,&d=T+B-1-3t,&y=T+B-1+3t,\qquad z=2T .
\end{array}
\]
Compare $\Gamma(a,b,c\,;x,z,y)$ and $\Gamma(a,b,x\,;c,d,z)$. The omitted singleton values are $d$ and $y$, respectively. The unordered data agree since $a+b=z$ and $c+d=x+y$. With $B$ free, direct expansion gives the differences
\[
 \Delta P=0,\qquad \Delta D=\tfrac32 t(B^2-5-4t^2),\qquad
                  \Delta W=(2B+3)\Delta D .
\]
Our choice of $B$ therefore gives equal second moments. At $t=1/8$, multiplying both Gram matrices by $16$ recovers the integral pair. Continuity preserves positivity of the conorms, distinctness of the seven values and the strict differences in area and fourth moment.

The ratio $a/b$ increases strictly near $1/8$ while the seven values retain their order, so distinct parameters give distinct pairs up to scaling. Parametrizing $(B-2t)(B+2t)=5$ by rational values of $B+2t$ near $5/2$ gives infinitely many rational specializations.
\end{proof}
\subsection{The full positive family of Oishi-Tomiyasu}

Oishi-Tomiyasu's equal-determinant family \cite[Example 3]{OishiTomiyasu} predates Example~\ref{ex:equal}. The area ratio $91/92$ in Section~\ref{sec:vonorms} occurs at $t=1$. We show that the areas differ for every $t>0$. In the same edge order the original conorms are
\[
\begin{aligned}
 &(2,4+t+2/t,4+t+2/t,1+t,1+t,1+2/t),\\
 &(1+t,2+2/t,5+t+2/t,2+t,1,2+t+2/t).
\end{aligned}
\]
The unique smallest vonorm is $4+2t$ at singleton $1$, since each of the other six is at least $4/t+6+2t$. The internal edges are $02,03,23$. Their pairwise weight products give
\[
 q_1=t^2+10t+32+36/t+12/t^2,\qquad q_2=q_1+t,\qquad
 \frac{\mathcal A_1}{\mathcal A_2}=\frac{q_1}{q_1+t}<1.
\]
Using the common Gram determinant $D$ of the unscaled forms, \eqref{eq:bs2} yields
\[
                   \mu_2^{(1)}-\mu_2^{(2)}
                    =\frac{(t+1)(t+2)}{3tD}>0,
\]
because $\Delta P=0$ and $\Delta W=4(t+1)(t+2)/t$. Thus the second moment separates the entire positive family of \cite{OishiTomiyasu} whereas it agrees throughout the family in Theorem~\ref{th:collision}.

\subsection{Recovery when the two groups are known}

\begin{theorem}\label{th:split}
The covolume, probability moment $\mu_2$ and \emph{separate multisets} of singleton and pair vonorms of an obtuse superbase determine a three-dimensional lattice up to isometry, even with repeated values or zero conorms. Given the covolume, second moment and seven unordered vonorms, it suffices to know the additional quantity
\[
             \sigma(L)=\min_{\text{obtuse superbases}}\sum_{i=0}^3\|b_i\|^4 .
\]
The extra information is unnecessary whenever there is only one three-element submultiset summing to half the total.
\end{theorem}
\begin{proof}
Fix the singleton labels. To distinguish pair assignments, isolate the terms of the determinant and second moment affected by a permutation. These identities also give stability in Theorem~\ref{th:stability}. Write
\[
 (x_1,x_2,x_3)=(x,y,z),\qquad
 (X_1,X_2,X_3)=(ab+cd,ac+bd,ad+bc).
\]
For the matchings $12\mid30$, $13\mid20$, $10\mid23$, write $A_i$ and $d_i$ for the sum and difference of the two weights, taking the edge through $1$ first. The weights have product $q_i=(A_i^2-d_i^2)/4$. The pair values give $A_i=P-x_i$, and the singletons give $d_i$. For instance, $2d_1=a+b-c-d$. Squaring gives $d_i^2-d_j^2=X_i-X_j$.

Group the terms of the spanning-tree expansion of $D$ and of \eqref{eq:bs2} by matchings. With $\{j,k\}$ complementary to $i$ in each single sum,
\[
 D=\sum_i q_i x_i+\tfrac12\left(\prod_i A_i+\prod_i d_i\right),
 \qquad W=2\sum_{i<j}q_iq_j+\sum_i q_i A_j A_k .
\]
Each path uses an opposite pair and one of four other edges whose weights sum to $x_i$. A star chooses the edge away from $1$ in an even number of matchings, giving the two products in $D$. A four-cycle uses two complete matchings. In $K$, group the extra nonincident edge with its opposite star edge. The remaining star edges run through all four choices in the other matchings, yielding $q_i A_j A_k$.

In $4D$ only $-\sum_i d_i^2 x_i$ depends on the assignment. In $8W$ the coefficient of $d_i^2$ is $-(A_j^2+A_k^2+2A_jA_k)=-x_i^2$, and terms of degrees zero and four in the $d_i$ are invariant under reassigning the $x_i$. Since $d_i^2-X_i$ is independent of $i$, two assignments $x_i,x'_i$ of the same triple give
\begin{equation}\label{eq:slot-differences}
 4\Delta D=-\sum_i X_i(x_i-x'_i),\qquad
 8\Delta W=-\sum_i X_i\bigl(x_i^2-(x'_i)^2\bigr).
\end{equation}
These polynomial identities require only the sum constraint on the seven values. They are checked for all six permutations in \texttt{check\_split\_identities.py}.

Relabel to align singletons. Both differences in \eqref{eq:slot-differences} vanish. For a transposition of $i,j$ this gives $(X_i-X_j)(x_i-x_j)=0$. Equal pair values need no change. Otherwise, for instance, $X_1-X_2=(d-a)(c-b)$ forces $d=a$ or $c=b$. Swapping equal singletons realizes the transposition. Relabeling covers the other slots.

A repeated pair value leaves at most one transposition. With a repeated singleton, exchanging equal singletons realizes a transposition, reducing any three-cycle to a transposition. This settles all repetitions.

Suppose values within each group are distinct. The factorization above makes the $X_i$ distinct. For each pair value subtract its assigned $X_i$ in one arrangement from that in the other. By permutation invariance and \eqref{eq:slot-differences} these differences sum to zero against $1,t,t^2$ at the pair values $t$. Invertibility of the Vandermonde matrix forces all differences to vanish, so the assignments agree.

To see that the scalar identifies the partition, note that finiteness of the submultisets guarantees a minimum $\sigma$. Choose minimizing superbases. Their pair triples share an occurrence, since disjoint triples would exhaust the sum while leaving a positive seventh entry. Subtract $\sigma$ from the total sum of squares to obtain each triple's sum of squares. Removing the shared occurrence leaves two values determined up to order by their sum and sum of squares. The first assertion applies.
\end{proof}

\subsection{Comparing different partitions}
We now prove the seven-vonorm assertion of Theorem~\ref{th:hybrid}. Suppose two lattices agree in covolume, the multiset of seven vonorms and all three moments. Theorem~\ref{th:split} settles the case of identical pair triples. We use flips to reduce to that case whenever possible, then exclude the remaining arrangement by the moment equations.

Distinct pair triples share exactly one occurrence. Both sum to half the total, so positivity excludes disjoint triples and two shared occurrences force a third. Write $z$ for the common pair value, $a,b$ for the common singletons and $c,d,x,y$ for the remaining values. Then
\[
 \begin{array}{c|cc}
  &\text{singletons}&\text{pairs}\\ \hline
  1&a,b,c,d&x,y,z\\
  2&a,b,x,y&c,d,z
 \end{array}
 \qquad z=a+b,\qquad c+d=x+y .
\]
Treat repeated entries as distinct occurrences. Put $a,b$ at labels $1,2$ in both descriptions. If $z$ occupies slot $12$ in either description, then $p_{12}=0$ there and one flip gives the other split.

Otherwise denote the value at slot $12$ by $x$ in the first description and $c$ in the second. Swap $3,0$ independently as needed to place $c$ at label $3$ in the first and $x$ at label $3$ in the second, preserving slot $12$. If necessary swap $a,b$ simultaneously to put $z$ at $13$ in the first.

If $z$ is at $13$ in both, compare $\Gamma(a,b,c\,;x,z,y)$ and $\Gamma(a,b,x\,;c,z,d)$. Direct expansion gives
\[
   8\Delta W-4(b+c+d)\Delta D=-(c-x)a(d-a)(y-a).
\]
Since $c\ne x$, we have $d=a$ or $y=a$. In the first case $2p_{02}=b+d-z=0$ in the first lattice, so the flip gives the other split. In the second case use the second lattice in the same way.

The only remaining arrangement is
\begin{equation}\label{eq:opposite}
  \Gamma_1=\Gamma(a,b,c\,;x,z,y),\qquad
  \Gamma_2=\Gamma(a,b,x\,;c,d,z).
\end{equation}
We may assume $a\ne b$, since otherwise a swap in the second lattice gives the preceding case. We may also assume that all four internal weights for the cut of value $z$ are positive. Indeed, a zero on $02,13$ in the first lattice gives $d=a$ or $c=b$, respectively. A zero on $01,23$ in the second gives $y=b$ or $x=a$. In each case a flip gives the other split.

\subsection{Equations for the remaining arrangements}

We first impose the determinant and second-moment equations. Introduce $A,B,J,S,H$ by the invertible linear parametrization
\begin{equation}\label{eq:param}
 \begin{aligned}
  T&=B+J,& a&=T+A,& b&=T-A,& z&=2T,\\
  c&=T+B+S+H-A,& d&=T+B-S-H+A,\\
  x&=T+B+S-H+A,& y&=T+B-S+H-A.
 \end{aligned}
\end{equation}
In particular $4S=c-d+x-y$ and $4(H-A)=c-d-x+y$. We have $A\ne0$, $S\ne0$ and $A\ne H$, since either of the last two exceptions gives identical multisets $\{c,d\}=\{x,y\}$.

The four strict inequalities on the internal edges read $B\pm(S+H)>0$, $B\pm(S-H)>0$. The two weights $2p_{12}$ are $J-S\pm(A-H)$. Hence
\begin{equation}\label{eq:feas0}
                 B>|S|+|H|,\qquad J-S\ge|A-H|>0 .
\end{equation}
Substitution into \eqref{eq:form} and \eqref{eq:bs2} gives the identities below. The routine \texttt{preliminary} in \texttt{certify\_moments.py} and the script \texttt{check\_pairs.py} verify the expansions in this section.
\[
\begin{aligned}
 P_0&=4A^3-8A^2H-AB^2+5AH^2-3AS^2+B^2H-H^3-2HJS+HS^2,\\
 R_0&=(H-A)B^2-HJ^2+AS^2+AH(A-H),\\
 2\Delta D&=P_0,\qquad 4\Delta W=(2J+4B)P_0+2S R_0 .
\end{aligned}
\]
Consequently $P_0=R_0=0$. We can exclude $H=0$ since it would give $R_0=A(S^2-B^2)\ne0$. Put $k=A/H\notin\{0,1\}$.

By homogeneity divide all five variables by $S$ and write $S=1$. For negative $S$ this is only an algebraic normalization. The sign and size conditions inherited from \eqref{eq:feas0} are
\begin{equation}\label{eq:feas}
                   |B|>1+|H|,\qquad B(J-1)>0 .
\end{equation}
Division by $H$ yields
\begin{equation}\label{eq:two}
 \begin{aligned}
  0&=(1-k)B^2+(k-1)(2k-1)^2H^2-2J+1-3k,\\
  0&=(1-k)B^2-J^2+k+k(k-1)H^2 .
 \end{aligned}
\end{equation}

\subsection{Exact moment polynomials}\label{sub:integral}

One integration formula gives the fourth and sixth moments and checks the second independently. To avoid fractions put $G=2\Gamma$ and $D'=\det G$. For a basis $U$ with $U^TU=G$ use coordinates $s=2U^Tu$ on the cell. Then $\|u\|^2=s^T\operatorname{adj}(G)s/(4D')$ and the volume in $s$ coordinates is $8D'$. For each nonempty proper $I\subset\{0,1,2,3\}$ put $w_I=(\mathbf1_{i\in I}-\mathbf1_{0\in I})_{i=1}^3$. The inequality for $I$ is $w_I^Ts\le w_I^TGw_I$.

With positive weights these inequalities define all facets. Their right sides are cut weights, zero for the empty and full sets. Incomparable subsets cannot both be tight since their combined weights exceed those of their union and intersection by twice the weight between the two nonempty differences.

Each permutation gives a vertex by making its three nonempty proper initial segments tight. Assign each label the increment in cut weight when added. These increments sum to zero and on any subset sum to at most its cut weight, since each increment decreases as the preceding set grows. The coordinates labeled $1,2,3$ give $s$. Consecutive differences give determinant $\pm1$. Conversely, any vertex requires three tight inequalities, hence such a chain. Edges retain two sets, so adjacent vertices differ by an adjacent transposition.

Choose the facet with $0\notin I$ from each opposite pair. Join its center $Gw_I$ to each edge and cone the triangles from zero. This gives $36$ tetrahedra up to inversion, since each of the $36$ edges belongs to two facets. For each tetrahedron let $Y$ have columns $Gw_I$ and both edge endpoints. Put $C=Y^T\operatorname{adj}(G)Y$. With $m_i$ the multiplicity of $i$ in $(i_1,\ldots,i_{2r})$, set
\begin{equation}\label{eq:integration}
 \begin{aligned}
 I_r(G)&=2\sum_Y|\det Y|\!
  \sum_{i_1,\ldots,i_{2r}=1}^{3}
       \Big(\prod_{j=1}^r C_{i_{2j-1},i_{2j}}\Big)\prod_{i=1}^3m_i!\\
       &=8\cdot 4^r(3+2r)!\,(D')^{r+1}\mu_{2r}(G).
 \end{aligned}
\end{equation}
Here $\mu_{2r}(G)$ refers to the doubled Gram matrix. This follows by expanding the quadratic power and integrating each monomial on the standard simplex, where its integral is $\prod m_i!/(3+2r)!$. The factor two accounts for the opposite facets.

Fix determinant signs at $G$ with diagonal $6$ and off-diagonal $-2$. All tetrahedra have positive volume throughout the connected cone of positive weights. Thus the signs are constant and $I_r$ is polynomial. Convergence of the bounded cells off the limiting boundary extends the formula by continuity to positive definite forms with zero weights. The polynomial identities allow the signed normalization above.

For $G_i=2\Gamma_i$ in \eqref{eq:opposite} define
\[
          E_r=\frac{I_r(G_1)}{\det G_1}-\frac{I_r(G_2)}{\det G_2}
                 \qquad (1\le r\le3).
\]
Direct verification gives exact division in the polynomial ring and homogeneous quotients of degree $4r$. At equal determinants, $E_r=0$ is equivalent to equality of the original moments of order $2r$, since doubling both Gram matrices scales both moments by $2^r$.

\subsection{Excluding simultaneous equality of the fourth and sixth moments}\label{sub:res}

Except at one parameter value, the determinant and second-moment equations determine two squares. We use these to reduce the fourth- and sixth-moment equations, then eliminate variables by resultants. The routine \texttt{upper} in \texttt{certify\_moments.py} implements the calculation.

For $k=1/4$, \eqref{eq:two} gives $J=0$ or $2$. The former gives $B^2=H^2/4-1/3$, impossible. The latter gives $B^2=5+H^2/4$, so $B>0$ and $|H|<4/3$ by \eqref{eq:feas}. Reducing $E_2$ modulo this equation gives
\[
     -84H(H^2-16)(9H^2-16)(704B+27H^2+1616)\ne0 .
\]
Otherwise write
\[
 d_0=(1-k)^2(4k-1),\qquad h_0=4k-1-J^2+2J,\qquad
 b_0=(1-k)(4k-1)(J^2-k)+k h_0 .
\]
Solving \eqref{eq:two} gives $H^2=h_0/d_0$ and $B^2=b_0/d_0$. At $J=0,2,1/k-2$ the ordered pairs $(H^2,B^2)$ are respectively
\[
 \frac{(1,k^2)}{(k-1)^2},\qquad
 \frac{(1,(k-2)^2)}{(k-1)^2},\qquad
 \frac{(1,(k-1)^2)}{k^2}.
\]
In each case the triangle inequality contradicts the strict size bound.

For $r=2,3$ substitute $S=1,A=kH$ into $E_r$. Every term is odd in $H$. Divide by $H$, reduce every even power using the two square identities, multiply by $d_0^{2r}$ and divide exactly by
\[
             k(k-1)^{r+3}(4k-1)J(J-2)(Jk+2k-1).
\]
Removing integer content gives $f=f_0+Bf_1$ and $g=g_0+Bg_1$ with coefficients in $\Z[J,k]$. Every removed factor is nonzero here. We eliminate the remaining linear variable twice, first using its known square and then taking the resultant of the two linear equations. Thus both polynomials below must vanish, where $\operatorname{pp}$ removes integer content.
\[
 X=\operatorname{pp}\frac{d_0 f_0^2-b_0 f_1^2}{k(k-1)^2(4k-1)},\qquad
 Y=\operatorname{pp}\frac{\operatorname{Res}_B(f,g)}{k(k-1)(4k-1)J}.
\]
Their bidegrees in $(J,k)$ are $(6,7)$ and $(8,10)$. The subresultant sequence in $J$ has degrees $8,6,5,4,3,2,1,0$. The resultant, up to a nonzero constant, is
\[
               k^{18}(k-1)^{22}(4k-1)^{22}P_8(k)^2 P_{38}(k),
\]
where $P_i$ denotes the irreducible factor of degree $i$. To recover the other coordinate, use the linear subresultant $L_1(k)J+L_0(k)$. It vanishes at every common solution, even if specialization lowers either degree. Indeed, its determinant expresses it as a polynomial combination of $X,Y$, using rows $J^i X$ for $0\le i\le6$ and $J^jY$ for $0\le j\le4$ to cancel degrees $12$ through $2$.

Isolate all real roots of $P_8,P_{38}$ separately in disjoint rational intervals of width at most $10^{-100}$. The root bound $10^{14}$ follows from the coefficient ratios, and an independent real-root count on this range agrees with the number of sign-changing intervals. Evaluate successively
\[
     J=-L_0/L_1,\qquad H^2=h_0/d_0,\qquad B=-g_0/g_1 .
\]
Every divisor interval excludes zero. The table records the first contradiction in the order of the tests.
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
Factor&Real roots&$H^2<0$&$B(J-1)<0$&$|B|<1+\sqrt{H^2}$\\
\midrule
$P_8$&6&2&4&0\\
$P_{38}$&16&3&9&4\\
\bottomrule
\end{tabular}
\end{center}
We round all interval endpoints outwards on the grid $10^{-160}\Z$ using integer arithmetic and integer square roots. Every real root thus violates \eqref{eq:feas} or the reality of $H$. This proves the seven-vonorm assertion of Theorem~\ref{th:hybrid}.

\section{Replacing vonorms by distances to facets}\label{sec:six}

In the second part of Theorem~\ref{th:hybrid} only relevant classes supply vonorms. By Lemma~\ref{lem:missing} a tree, a triangle with a pendant edge, a four-cycle, a complete graph minus one edge and a complete graph give $3,4,6,6,7$ opposite facet pairs, respectively.

At unit covolume Lemma~\ref{lem:missing} handles the first two cases without areas. Section~\ref{sec:seven} covers seven pairs. For six pairs it suffices to match the missing value.
\subsection{The missing class for six pairs}

With six pairs the absent class is a pair cut. Choose labels so that $p_{12}=0$ and write
\begin{equation}\label{eq:six}
 v_0=(a,b,c,d,x,y),\qquad
 \Gamma(v_0)=\Gamma(a,b,c\,;a+b,x,y),\qquad c+d=x+y .
\end{equation}
Here $x,y$ occupy slots $13,23$. The missing value is $a+b$ and $2p_{03}=c+d-a-b\ge0$. This works also for a four-cycle, when both internal weights of the missing cut vanish.

A second assignment $w$ permutes $v_0$ and satisfies the same balance on its last four entries. Set $\delta=w_1+w_2-a-b$ with one-based positions. If $\delta=0$, append the common missing value and apply Section~\ref{sec:seven}. To classify the remaining assignments up to symmetry, consider the following slot permutations of $v_0$,
\[
              (a\,b)(x\,y),\quad (c\,d)(x\,y),\quad(c\,x)(d\,y).
\]
The first two exchange labels $1,2$ or $3,0$. The last is \eqref{eq:flip} at $12$. They preserve the missing value and generate a group of order eight. Independent changes of description act by left and right multiplication on the matching permutation. Interchanging the lattices acts by inversion.

To choose representatives, repeatedly take the lexicographically first unused permutation and remove its double coset and that of its inverse. Solve both balance equations for each representative. Discard cases in which they force $\delta$ to vanish identically. In the remaining cases $c=x+y-d$ and one further relation holds per row. The second column gives the entries of $w$ in order.
\begin{center}
\begin{tabular}{@{}rllll@{}}
\toprule
Case&$w$&Relation&$\delta/2$&Obstruction\\
\midrule
1&$acbxdy$&$b=d-x+y$&$x-d$&unit ideal\\
2&$acbxyd$&$b=d-x+y$&$x-d$&unit ideal\\
3&$acbyxd$&$b=d+x-y$&$y-d$&unit ideal\\
4&$cdaxby$&$a=b-x+y$&$x-b$&opposite signs\\
5&$cdaxyb$&$a=b-x+y$&$x-b$&opposite signs\\
6&$cxadby$&$a=b-d+y$&$x-b$&negative product\\
7&$cxadyb$&$a=b-d+y$&$x-b$&$d+y=0$\\
\bottomrule
\end{tabular}
\end{center}

Of the $720$ assignments, $208$ satisfy $\delta=0$ identically under the two balance equations. The remaining assignments fall into the seven rows with counts $64,128,64,64,64,64,64$, respectively. We count repeated values separately. The script \texttt{check\_split\_identities.py} independently counts the orbits and tests whether the missing-value difference lies in the span of the two balance equations.

In cases 4 and 5 the two nonnegative values of $2p_{03}$ would be $\delta$ and $-\delta/2$, which have opposite signs. In all other cases multiply the six entries by $2/\delta$ to make $\delta$ equal $2$. This algebraic normalization preserves the homogeneous moment and determinant equations. Even for a negative factor the entries have a common strict sign and the product of corresponding conorms stays nonnegative.

Use \eqref{eq:integration} with $G_1=2\Gamma(v_0)$ and $G_2=2\Gamma(w)$ to form the ideal over $\Q$ generated by
\[
       \det G_1-\det G_2,\quad E_1,\quad E_2,\quad E_3 .
\]
Eliminate $d$ in cases 1--3 or $b$ in cases 6 and 7 by $\delta=2$. The script \texttt{certify\_six.py} uses graded reverse lexicographic order in $(a,x,y)$ or $(d,x,y)$, respectively. For the first three cases the reduced Gr\"obner basis is $\{1\}$. In case 7 the remainder of $d+y$ is zero, contradicting the common strict sign. In case 6 the following three polynomials have zero remainder,
\[
       x^2-x-1,\qquad xy-y^2/3-y/2-15/16,\qquad d-x/2-y+1/4 .
\]
Since $(x-1/2)^2=5/4$, the quadratic in $y$ has zero discriminant, giving $y=3(x-1/2)/2$ and $d=2x-1$. The doubled conorms $d-x+2=x+1$ and $d-x-1=x-2$ have product $-1$, again impossible. This covers all $720$ assignments, including ties, and proves the second uniqueness assertion.

\subsection{A short finite reconstruction}

\begin{corollary}\label{cor:candidates}
Given covolume and second moment, seven vonorms allow at most four isometry classes, or three if all classes are relevant. Six observed facet pairs allow at most five even without the second moment.
\end{corollary}
\begin{proof}
For seven entries of total sum $M$, choose labeled representatives of all distinct triple multisets of sum $M/2$. Any two share exactly one label, as shown above. Each label belongs to at most three triples. If it belongs to three, the other six labels split into three pairs. Adding the equations forces the shared value to equal $M/4=P$. Two such labels must share a triple, leaving no room for its positive third entry.

In a subfamily of five triples let $n_i$ count labels of degree $i$. Counting incidences and pairwise intersections gives $n_1+2n_2+3n_3=15$ and $n_2+3n_3=10$. Thus $n_1=3n_3-5$, requiring at least two labels of degree three.

For a complete positive graph every cut has weight below $P$ because some edge is internal. This excludes labels of degree three. In four triples of maximum degree two, the six pairwise intersections are distinct and exhaust all twelve incidences. Treat them as edge weights on a complete graph with the four triples as vertices. Adding two incident-sum equations and subtracting the other two gives equal weights on opposite edges. All four triple multisets would coincide. Uniqueness for a fixed split proves both bounds.

For six entries sort the four assigned to $c,d,x,y$ as $u\le v\le w\le t$. Up to ties the only possible balance is $u+t=v+w$, and $u+t\ge a+b$. If $t$ is below the global maximum, $u$ must exceed the global minimum, or the omitted pair would have larger sum. This leaves only the middle four entries.

If $t$ is a global maximum, place it last and choose the earliest occurrence of $u$ in position $i\le3$. Choose $v,w$ from positions $i+1,\ldots,5$. Distinct value pairs with the same sum have no common value, giving at most $\lfloor(5-i)/2\rfloor$ choices. In total there are at most $1+2+1+1=5$ quadruples. For each, a flip can exchange the balanced pairs and label changes can order $a,b$ and $c,d$. The two orientations of $x,y$ differ by a transposition, so if both have the required determinant they are isometric.
\end{proof}

Reconstruction needs no high-degree elimination. Enumerate splits and assignments, retaining positive definite forms with nonnegative conorms, the prescribed determinant and any specified relevant cuts. Compare moments by \eqref{eq:bs2} and \eqref{eq:integration}. Uniqueness ensures all surviving Gram matrices represent isometric lattices.

\section{Why each of the three moments is needed}\label{sec:sharp}

To finish Theorem~\ref{th:hybrid}, construct a counterexample for each two-element sublist of $\{2,4,6\}$. Enforce determinant equality first, leaving two parameters to match the retained moments. Use \eqref{eq:opposite}--\eqref{eq:param} with $S=1$, $H=1/2$, $A=kH$ and
\begin{equation}\label{eq:bchoice}
            B=\sqrt{\frac{2J-1+3k}{1-k}+(2k-1)^2H^2}.
\end{equation}
The first equation of \eqref{eq:two} now holds identically. We impose the second only when the second moment is retained. For the retained orders $2r,2s$, set $F(k,J)=(E_r,E_s)$ after these substitutions. The table gives rational centers $z_0$ of closed squares of radius $\eta=10^{-14}$ in the maximum norm.
\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
Retained orders&$k_0$&$J_0$\\
\midrule
$2,4$&$0.525342438964827375$&$2.428052925966252725$\\
$2,6$&$0.519006932171040620$&$2.419081325991148993$\\
$4,6$&$0.512510072586417594$&$2.408589087018759172$\\
\bottomrule
\end{tabular}
\end{center}

The routine \texttt{lower} uses the rational intervals of Section~\ref{sub:res}. For each square $Q_0$ it verifies a strictly positive radicand, strictly positive conorms in both descriptions and the strict order
\[
                        b<a<d<y<x<c<z .
\]
The omitted polynomial $E_{6-r-s}$ has an interval excluding zero on the whole square. For $C=DF(z_0)^{-1}$ the inverse exists and the interval bounds are
\[
       \|CF(z_0)\|_\infty<\eta/10,\qquad
       \sup_{\xi\in Q_0}\|I-CDF(\xi)\|_\infty<1/10 ,
\]
using the maximum absolute row sum for matrices. In computing $DF$ the additional derivatives from \eqref{eq:bchoice} are $B_J=1/((1-k)B)$ and $2BB_k=(2+2J)/(1-k)^2+2k-1$ at $H=1/2$.

More precisely, let $m=\|CF(z_0)\|_\infty/\eta$ and $\lambda=\sup_{\xi\in Q_0}\|I-CDF(\xi)\|_\infty$. Using the same polynomial generator, \texttt{check\_deletions.py} gives the following strict bounds by outward interval evaluation. The final column bounds the omitted polynomial on the entire square.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Retained orders & Upper bound on $m$ & Upper bound on $\lambda$ & Lower bound on $|E_{6-r-s}|$\\
\midrule
$2,4$ & $3.40\cdot 10^{-5}$ & $1.94\cdot 10^{-9}$ & $5.80\cdot 10^{13}$\\
$2,6$ & $3.72\cdot 10^{-5}$ & $1.51\cdot 10^{-9}$ & $6.91\cdot 10^6$\\
$4,6$ & $4.56\cdot 10^{-5}$ & $4.15\cdot 10^{-9}$ & $4.52$\\
\bottomrule
\end{tabular}
\end{center}
Since $m+\lambda<1$, the map $\xi\mapsto\xi-CF(\xi)$ is a strict contraction of the square into itself. Its unique fixed point gives exact parameters with $F=0$. Equations \eqref{eq:param} and \eqref{eq:opposite} define the lattices without rounding. The omitted moment distinguishes them, proving nonisometry.

Scaling by $s>0$ multiplies squared lengths by $s^2$ and probability moments $\mu_p$ by $s^p$. Unit-covolume normalization preserves both lists of equalities, the strict order of the seven values and the omitted moment discrepancy. The table bounds the omitted polynomial before rescaling.

\begin{corollary}[Persistence of the counterexamples]\label{cor:persistence}
Each pair in the table has an open neighborhood in $\R_{>0}^2$ where the two orders fail to determine the lattice even given both multisets and the covolume. Every pair in these neighborhoods admits infinitely many counterexamples up to common scaling.
\end{corollary}
\begin{proof}
Use $H$ near $1/2$ in \eqref{eq:bchoice}. Replace the two polynomial equations by the differences of the probability moments at variable orders. At the certified solution and original orders the two rows of their derivative in $(k,J)$ are nonzero multiples of those of $DF$, by \eqref{eq:integration} and the determinant identity throughout the parametrization. The interval norm bound implies invertibility at the solution.

The moment differences are jointly real analytic near the solution. On each tetrahedron in Section~\ref{sub:integral} separate the radial coordinate $t$ from the barycentric coordinates on its outer face. Integrating in $t$ gives $1/(p+3)$. The squared norm on the triangle stays uniformly positive, so the remaining integrand has a locally uniformly convergent power series in the parameters.

The analytic implicit function theorem now gives $k,J$ as functions of $H$ and the two exponents. The strict inequalities and the difference at the original omitted order persist. The displayed strict order lets us recover every label locally from the sorted values. The ratio
\[
         \frac{H}{S}=\frac{2(a-b)+c-d-x+y}{c-d+x-y}
\]
is invariant under common scaling and varies with $H$ because $S=1$. This proves the assertion.
\end{proof}
\section{Sharp stability near the body-centered cubic lattice}\label{sec:stability}

We first obtain a linear bound on the distortion $d_{\rm dist}$ when one lattice is fixed. When both vary, the sharp uniform exponent drops to a quarter.
\begin{proposition}[Error relative to a fixed lattice]\label{prop:anchored}
Let $\mathcal D$ denote either data list of Theorem~\ref{th:hybrid}, including covolume and all three moments. For each fixed $L$ there exist $C_L,\epsilon_L>0$ such that
\[
       d_{\rm dist}(L,L')\le C_L\|\mathcal D(L')-\mathcal D(L)\|_\infty
       \qquad\text{if }\|\mathcal D(L')-\mathcal D(L)\|_\infty<\epsilon_L .
\]
For facet data, assume that the lists have the same length.
\end{proposition}

\begin{proof}
For each list length a finite collection of linear maps takes the observed squared lengths to candidate Gram matrices. Use \eqref{eq:form}, \eqref{eq:six}, an orthogonal sum for four entries, or a diagonal matrix for three. The key point is that every limiting candidate represents the fixed lattice.

Suppose the bound fails. Take a sequence with data gap tending to zero and distortion divided by gap tending to infinity. Pass to a subsequence using one map. The limiting Gram matrix is positive semidefinite with determinant $(\vol V(L))^2>0$, hence positive definite. Continuity gives the limiting moments and, for seven entries, the limiting vonorms.

For facet data we must allow additional weights to vanish in the limit. With seven entries the proof uses every cut and already allows zero weights. With six entries Section~\ref{sec:six} needs only a representation \eqref{eq:six} with nonnegative weights and positive determinant.

With four entries a triangle inequality may become an equality, but the factorization in Lemma~\ref{lem:missing} still gives uniqueness. Indeed, $a>|b-c|$ in the original plane and $t\ge|b-c|$ in the limit, with both lengths positive. The three-entry case is immediate. Thus the limit represents $L$.

The fixed linear map gives a matrix error at most proportional to the data gap. On compact sets of positive definite forms this also bounds distortion, since for $G,G'$ the extreme squared singular values of the basis-matching map are the extreme eigenvalues of $G^{-1/2}G'G^{-1/2}$. This contradicts our choice of sequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:stability}]
\emph{Matching the two lists.}
Theorem~\ref{th:split} covers $\delta=0$, and compactness reduces the rest to $0<\delta<1$. We first arrange to compare assignments of the same values. Order each superbase's singletons as $a\le b\le c\le d$ and match pair values by rank. Keeping the pair slots fixed, replace each value in the second description by its match in the first. By \eqref{eq:form} each Gram entry changes by $O(\delta)$.

Before replacement, boundedness, the covolume data and \eqref{eq:bs2} bound the differences in $D$ and $W$ by $O(\delta)$. Since both are polynomials, the bounds persist after replacement even if some adjusted weights become negative.

It suffices to find a relabeling with entrywise discrepancies $O(\delta^{1/4})$. Undoing the replacement costs only $O(\delta)$ per entry, so the singular-value estimate in Proposition~\ref{prop:anchored} applies to the original forms. Finitely many relabelings preserve compactness.

Identical assignments need no adjustment. For a transposition, \eqref{eq:slot-differences} expresses $4\Delta D$ up to sign as the product of one pair difference and two singleton differences. Some factor is $O(\delta^{1/3})$. Thus either the transposed values agree to this accuracy or swapping equally close singletons realizes the transposition.

\emph{The three-cycle.}
For a three-cycle we use both polynomial identities. Interchange the descriptions if necessary to compare $(x,y,z)$ with $(z,x,y)$. Write
\[
 \ell=X_1-X_2=(d-a)(c-b),\qquad r=X_2-X_3=(b-a)(d-c).
\]
Both are nonnegative. By \eqref{eq:slot-differences},
\[
 4\Delta D=-\ell(x-z)-r(y-z),\qquad
 8\Delta W=-\ell(x^2-z^2)-r(y^2-z^2).
\]
Eliminating the linear terms gives
\begin{equation}\label{eq:cycle-squares}
 \ell(x-z)^2+r(y-z)^2=8(z\Delta D-\Delta W)=O(\delta).
\end{equation}
Both terms on the left are nonnegative. Each controls either a pair difference or the cost of a singleton swap. If $\ell\ge\sqrt\delta$, then $|x-z|=O(\delta^{1/4})$. Otherwise swapping $b,c$ exchanges the first two slots at cost $c-b\le\sqrt\ell<\delta^{1/4}$. Likewise, if $r\ge\sqrt\delta$, then $|y-z|=O(\delta^{1/4})$. Otherwise swapping $a,b$ or $c,d$ exchanges the last two slots at cost $\min(b-a,d-c)\le\sqrt r<\delta^{1/4}$.

If both coefficients are large, all three values agree within $O(\delta^{1/4})$. If only $\ell$ is small, swapping to $(y,x,z)$ leaves discrepancy $|y-z|$. If only $r$ is small, swapping to $(x,z,y)$ leaves $|x-z|$. If both are small, the two swaps realize the cycle at no more than their combined cost. This proves the bound even with ties.

\emph{Near the body-centered cubic lattice.}
At $A_3^*$ with unit weights, singletons have value $3$ and pairs value $4$. In a small distortion neighborhood the transported superbase retains this separation and its weights stay in a compact positive range. All seven cuts remain relevant, so sorting recovers the partition.

\emph{The sharpness family.}
To prove sharpness we need a pair whose data differ only at fourth order while the lattices separate at first order. For $0<\tau\le 1/12$ define $L_\tau$ by
\[
 (a,b,c,d)=(3,3,3,3)+\tau(-3,-1,1,3),\qquad
 (x,y,z)=(4,4,4)+\tau(5,-7,2)
\]
and $L'_\tau$ by the same singletons with pair values $(z,x,y)$. Twice each edge weight is its singleton sum minus its pair value. The smallest singleton sum is $6-4\tau$ and the largest pair value $4+5\tau$. Every weight is therefore at least $1-9\tau/2\ge5/8$, so both superbases are strictly obtuse. Substitution gives
\[
             D_1=D_2=16-59\tau^2-\tfrac{61}{2}\tau^3,\qquad
             W_1-W_2=-54\tau^4 .
\]
The absolute second-moment gap is therefore $9\tau^4/(2D_1)$. A common smooth rescaling fixes the covolume at its limiting value and preserves the order of the gap.

\emph{Additional moments.}
For each fixed positive order the moment difference is $O(\tau^4)$. By analyticity as in Corollary~\ref{cor:persistence} it suffices to compare terms through degree three. At the symmetric point each homogeneous term is invariant under simultaneous label permutations.

Write $\alpha=(-3,-1,1,3)$ for the singleton direction and $\beta$ for either pair direction. Both have coordinate sum zero. Pure terms agree since the singleton directions coincide and label permutations induce every slot permutation.

For the mixed terms, average over the group generated by double transpositions. It fixes the matchings and acts transitively on labels, so the average of any term linear in $\alpha$ vanishes. Through degree three only terms quadratic in $\alpha$ and linear in $\beta$ remain. Up to a constant their sum is
\[
  \sum_{i=1}^3\beta_i X_i(\alpha),\qquad
  (X_1,X_2,X_3)=(ab+cd,ac+bd,ad+bc).
\]
The stabilizer of a matching acts transitively on vertices with two edge orbits, inside and outside the matching. Thus the coefficient of $\beta_i$ combines the sum of squares, the sum of all edge products and $X_i$ linearly. The first two contributions cancel since $\sum\beta_i=0$. The vector $(X_1,X_2,X_3)(\alpha)=(6,-6,-10)$ is orthogonal to $(5,-7,2)-(2,5,-7)=(3,-12,9)$. This proves agreement through degree three.

\emph{Distortion from class minima.}
Before common rescaling, both lattices have the following squared minima for the seven nonzero classes modulo two, in increasing order
\[
 3-3\tau,\quad 3-\tau,\quad 3+\tau,\quad 3+3\tau,\quad
 4-7\tau,\quad 4+2\tau,\quad 4+5\tau .
\]
The gap between the two groups is $1-10\tau\ge2\tau$.

For each pair of classes matched by a binary class isomorphism $\phi$, divide the larger squared minimum by the smaller. Let $R(\phi)$ be the largest ratio. We claim that some matched minima differ by at least $3\tau$.

Otherwise the two largest values must match exactly, since each differs from every other value by at least $3\tau$. Their classes sum modulo two to the third pair class. Thus $\phi$ permutes the pair classes, and the reassignment $(x,y,z)\mapsto(z,x,y)$ forces a three-cycle on their labels.

By additivity the permutation of the four singleton classes induces this three-cycle on matchings. Its order is therefore divisible by three, so it too is a three-cycle. Among the three moved values the largest and smallest must be matched in one direction. Their difference is at least $4\tau$, a contradiction.

For any $T$ with $TL_\tau=L'_\tau$, write $\phi_T$ for its induced map and put $K=\max\{\|T\|_{\rm op},\|T^{-1}\|_{\rm op}\}$. Apply $T$ or $T^{-1}$ to a minimizing representative in the class with smaller minimum. This gives $K^2\ge R(\phi_T)$. For \emph{any} $\phi$, take a mismatched pair $M>m$ as above. Since $M\le4+5\tau$ and $M-m\ge3\tau$,
\[
 R(\phi)\ge\frac{M}{m}\ge\frac{M}{M-3\tau}
 \ge\frac{4+5\tau}{4+2\tau}.
\]
Taking logarithms and the infimum over $T$ gives
\[
 d_{\rm dist}(L_\tau,L'_\tau)\ge f(\tau),
 \qquad f(\tau)=\frac12\log\frac{4+5\tau}{4+2\tau}.
\]
Since $f'(\tau)=6/((4+5\tau)(4+2\tau))$ is decreasing, $f$ is concave on $[0,1/12]$. The chord from $0$ to $1/12$ and $f(0)=0$ give
\[
 f(\tau)\ge 12\tau f(1/12)=6\log(53/50)\,\tau .
\]
Common scaling preserves distortion. Since all the specified data gaps are $O(\tau^4)$, no uniform exponent greater than $1/4$ is possible.

\emph{Optimality of the class comparison.}
To attain the lower bound on $R(\phi)$, exchange singleton labels $3$ and $0$ in the second superbase. This fixes the first pair slot and exchanges the last two. The matched lists become
\[
 (a,b,c,d\,;x,y,z)\qquad\text{and}\qquad(a,b,d,c\,;z,y,x).
\]
Thus
\[
 R(\phi)=\max\left\{\frac{3+3\tau}{3+\tau},\frac{4+5\tau}{4+2\tau}\right\}
        =\frac{4+5\tau}{4+2\tau},
\]
since cross multiplication gives the positive difference $\tau(1-\tau)$. At $\tau=1/12$ the two ratios are $39/37$ and $53/50$. Thus $\frac12\log\min_\phi R(\phi)=f(\tau)$ throughout the interval. Equality at the endpoint makes $6\log(53/50)$ the best uniform linear coefficient for the class comparison.

\emph{From class minima to linear maps.}
The class comparison proves sharpness of the exponent. To obtain the optimal linear coefficient we must also compare real linear combinations of basis vectors. We first restrict the possible class permutations, then show that each determines a map up to sign. Put $\tau_*=1/12$ and let $\lambda$ be the root in the theorem. We show below that $1.093<\lambda<1.094$. If $K^2\ge1+7\tau/6$, the chord bound for the logarithm gives
\[
 \log K\ge\tfrac12\log(1+7\tau/6)
 \ge 6\tau\log(79/72)>6\tau\log\lambda .
\]
We may therefore assume $K^2<1+7\tau/6$. This restriction leaves just two possible maps up to sign.

Since $z/y=1+9\tau/(4-7\tau)>1+7\tau/6$, the two largest values $x,z$ must swap or remain fixed. Their classes sum to the class of $y$, so $y$ matches itself.

The singletons permute, and moving two or more ranks costs a ratio at least $1+4\tau/(3-\tau)>1+7\tau/6$. Thus only disjoint adjacent swaps are possible. The permutation is the identity, an adjacent transposition or $(a\,b)(c\,d)$. Only $(a\,b)$ and $(c\,d)$ send the source matching $13\mid20$ for $y$ to its target $23\mid10$.

This argument uses only ratios of class minima. At $\tau_*$ the permutations $(a\,b)$ and $(c\,d)$ give ratios $35/33$ and $53/50$, respectively, both below $79/72$. Thus $(c\,d)$ uniquely minimizes the class ratio at the endpoint.

Each of the two permutations determines the corresponding linear map up to a global sign. Indeed, in either superbase the squared length of a vector with integer coordinates $t_i$ and $t_0=0$ is
\[
 \sum_{i<j}p_{ij}(t_i-t_j)^2 .
\]
The $0,1$ representative minimizes each squared difference in its parity class. Since all $p_{ij}>0$, equality requires equal coordinates for like parities and an absolute difference of one for opposite parities. Thus each nonzero class has a unique minimizer up to sign. Any other representative increases some squared difference by at least four, giving squared length at least $3-3\tau+4(5/8)\ge21/4$.

Each singleton image has squared length at most $K^2(3+3\tau)<(79/72)(13/4)<4$, so it must be the prescribed target superbase vector up to sign. All signs agree since the four images sum to zero and this relation is unique up to scale.

\emph{The two Gram comparisons.}
Let $A$ be the source Gram matrix and $B,C$ the target Gram matrices in the orders given by $(c\,d)$ and $(a\,b)$, respectively. With $G=4I-\mathbf1\mathbf1^T$, formula~\eqref{eq:form} gives $A=G+\tau A_1$, $B=G+\tau B_1$ and $C=G+\tau C_1$, where
\[
 2A_1=\begin{pmatrix}-6&9&-5\\9&-2&2\\-5&2&2\end{pmatrix},\quad
 2B_1=\begin{pmatrix}-6&6&-7\\6&-2&3\\-7&3&6\end{pmatrix},\quad
 2C_1=\begin{pmatrix}-2&6&-7\\6&-6&7\\-7&7&2\end{pmatrix}.
\]
Write $A[v]=v^TAv$ and similarly for the other forms. For $E=B$ or $C$ the corresponding map has
\[
 K^2=\max_{v\in\R^3\setminus\{0\}}\max\{A[v]/E[v],E[v]/A[v]\}.
\]
At $\tau=\tau_*$ we have
\[
 \det\bigl(24(A-hB)\bigr)=-2P(h),\qquad
 P(h)=107638h^3-323639h^2+323627h-107638 .
\]
The signs of $P$ at $0.930,0.931,0.982,0.983,1.093,1.094$ are $-,+,+,-,-,+$. These isolate the three roots in $(0.930,0.931)$, $(0.982,0.983)$ and $(1.093,1.094)$. The largest root $\lambda$ exceeds the reciprocal of the smallest since $1.093\cdot0.930>1$. Thus the map for $B$ attains $K^2=\lambda$ at $\tau_*$.

\emph{The bound throughout the interval.}
It suffices to find one test vector $v$ for each map whose logarithmic ratio lies above its endpoint chord throughout the interval of $\tau$. Write
\[
 r(\tau)=\frac{A[v]}{E[v]}=\frac{H+u\tau}{H+w\tau},\qquad
 H=G[v],\quad u=A_1[v],\quad w=E_1[v],\quad r_*=r(\tau_*).
\]
If $r_*>1$, then $u>w$ and $1\le r(\tau)\le r_*$. Moreover,
\[
 (\log r)'=\frac{H(u-w)}{(H+u\tau)(H+w\tau)} .
\]
The derivative of the denominator is $(H+w\tau)(u+rw)$. The second factor is affine in the ratio. Thus the two endpoint inequalities $u+w>0$ and $u+r_*w>0$ imply strict concavity of $\log r$. Its chord from $0$ to $\tau_*$ then gives
\[
 \log K\ge\tfrac12\log r(\tau)\ge 6\tau\log r_* .
\]

For $E=B$ take $q=\lambda-1$ and use the cross product of the first two rows of $24(A-\lambda B)$ at $\tau_*$,
\[
 v=(2548q^2+185q-3,\ 1944q^2+63q+6,\ 4296q^2-108q-9)^T .
\]
For $0.093<q<0.094$ the three coordinates increase and lie in $(36,37)$, $(28,30)$ and $(18,19)$, respectively. Thus $v$ is a nonzero kernel vector and $r_*=\lambda$. Bounding each monomial of the two quadratic forms on this box gives $u\ge1882$ and $w\ge-1396$. Both concavity tests follow from $1882-1.094\cdot1396>0$.

For $E=C$ take $v=(2,5,-1)^T$. Then
\[
 r(\tau)=\frac{84+54\tau}{84-39\tau},\qquad
 r_*=\frac{354}{323}>\lambda,\qquad 54-39r_*>0 .
\]
Thus every admissible map satisfies $\log K\ge6\tau\log\lambda$. Taking the infimum gives the lower bound, and the map for $B$ attains it at $\tau_*$. Common rescaling preserves this coefficient.
\end{proof}
\tocgroupentry{Choosing the orders and recovering the scale}
\section{Finite tests for the law and optimal lists of even powers}\label{sec:even}

Theorem~\ref{th:even} has two steps. First, \emph{any} sufficiently long list of distinct powers tests equality of radial laws. We then exploit polynomiality of the even moments to choose a shorter list. Each new power reduces the dimension of the set of ambiguous pairs.

\subsection{An exact count of face classes}\label{sec:face-compression}

Each face class under $x\mapsto\pm x+z$, $z\in L$, contributes one equation to the moment tests. We first count these classes. For $n\ge2$ put
\[
 F_n=\sum_{j=0}^n j!\left\{\begin{matrix} n\\j\end{matrix}\right\},
 \qquad t_n=F_n+2^{n-1}-1,
\]
where the braces denote Stirling numbers of the second kind. Thus $F_n$ counts ordered partitions of $n$ elements.

\begin{theorem}[Number of face classes]\label{th:exactfaces}
A lattice Voronoi tiling has at most $t_n$ classes of nonempty proper faces under lattice translations and inversion. Under translations alone the maximum number of classes of codimension $j$ is
$j!\left\{\begin{smallmatrix}n+1\\j+1\end{smallmatrix}\right\}$
for $0\le j\le n$. The lattice $A_n^*$ attains all these bounds simultaneously.
\end{theorem}
\begin{proof}
\emph{Duality and triangulation.}
For $x\in\R^n$, let $D_x$ be the convex hull of its nearest lattice sites. These polytopes form the Delaunay subdivision, dual to the Voronoi tiling. Indeed, the function
\[
 \ell_x(y)=2x\cdot y-\|x\|^2+\operatorname{dist}(x,L)^2
          =\min_{w\in L}\bigl(\|w\|^2+2x\cdot(y-w)\bigr)
\]
is affine in $y$ and lies below the squared norm on lattice sites, with equality precisely at the sites of $D_x$. On $D_x$ the equality $\ell_x=\ell_z$ therefore cuts out $D_x\cap D_z$, a common face when nonempty.

To prove coverage, fix $y$ and maximize $\ell_x(y)$ over $x$. Bounded distance to $L$ gives $\ell_x(y)\to-\infty$ as $\|x\|\to\infty$. At a maximum, $y$ lies in the convex hull of the active sites. Otherwise a separating direction would increase all active terms simultaneously. Only finitely many sites matter locally, so the minimum would also increase.

A face of $D_x$ exposed by $v$ is $D_{x+\epsilon v}$ for small $\epsilon>0$. The nearest-site set is constant on each relatively open Voronoi face and determines it. Differences of nearest sites span its normal space, giving the reversal of dimensions.

Order sites lexicographically in lattice coordinates. In each cell, cone the least vertex over the recursively triangulated facets omitting it. By induction the triangulations agree on common faces. They commute with translations and add no vertices. A $j$-simplex in a $j$-cell determines the cell, so counting simplex classes suffices.

\emph{Counting modulo translations.}
For each integer $m\ge1$, partition the $m^n$ points of $m^{-1}L/L$ by the relative interiors of the simplices. In a representative with vertices $v_0,\ldots,v_j$, the lifts $w/m$ in the relative interior correspond to
\[
 (w,m)=\sum_{i=0}^j(k_i+\lambda_i)(v_i,1),
 \quad w\in L,\quad k_i\in\Z_{\ge0},\quad 0<\lambda_i\le1 .
\]
Barycentric coordinates are unique and the relative interiors of distinct translates are disjoint. There are finitely many allowed fractional parts, specified by
$\sum_i\lambda_i(v_i,1)\in L\times\Z$. For any such choice, $s=\sum_i\lambda_i$ lies in $\{1,\ldots,j+1\}$. Counting the $k_i$ gives
\[
 \binom{m-s+j}{j}=\sum_{i=0}^j
        \binom{j+1-s}{j-i}\binom{m-1}{i}.
\]
All coefficients in this basis are nonnegative, and taking all $\lambda_i=1$ contributes $\binom{m-1}{j}$. On the other hand
\[
 m^n=\sum_{j=0}^n j!\left\{\begin{matrix}n+1\\j+1\end{matrix}\right\}
                       \binom{m-1}{j}.
\]
To verify the identity, count maps from $n$ elements to $m$ labels. Adjoin an extra element with label one and partition into nonempty fibers. The block containing the extra element has its label fixed. Assign distinct labels other than one to the remaining blocks. Comparing coefficients proves the translation bounds.

\emph{Attainment.}
Take $A_n^*=\pi\Z^{n+1}$ with $\pi$ the orthogonal projection onto $\mathbf1^\perp$. For $\varnothing\subsetneq I\subsetneq\{1,\ldots,n+1\}$ set $p_I=\pi\mathbf1_I$. Subtract the smallest coordinate from an integral lift. For each positive integer $k$ up to the largest remaining coordinate, let $I_k$ index the coordinates at least $k$. The site is then the sum of the $p_{I_k}$ over these nested sets. Any two nested summands have strictly positive inner product, even when equal. Thus only single cuts $p_I$ can tie with zero in the origin cell. Incomparable cuts cannot tie simultaneously, since
\[
 \|p_I\|^2+\|p_J\|^2-\|p_{I\cap J}\|^2-\|p_{I\cup J}\|^2
      =\frac{2|I\setminus J|\,|J\setminus I|}{n+1}>0
\]
and $p_I+p_J=p_{I\cap J}+p_{I\cup J}$, with the empty and full cuts zero. At a vertex at least $n$ cuts tie, so they are the proper nonempty initial segments of one permutation. Their successive differences, starting at zero, are a lattice basis. Hence all maximal Delaunay cells are unimodular simplices. Every face of such a simplex has only the fractional choice $\lambda_i=1$ above, since the lifted vertices of the full simplex form a basis of $L\times\Z$. This gives equality in each dimension.

\emph{Counting modulo inversion.}
The translation bounds sum to $2F_n$. Order the blocks with the extra element in the first block, then delete that element. Each ordered partition of the original $n$ elements has two preimages, according as the first block survives or disappears.

Inversion fixes exactly $2^n$ translation classes, including the full cell. If $F=z-F$ with $z\in L$, then $z/2$ is the unique center of $F$ and lies in its relative interior. Conversely, each lift of a torus point of order dividing two lies in a unique relatively open face fixed by reflection in that lift. Changing the lift translates the face. Pairing the remaining classes and excluding the full cell gives the bound $t_n$, attained by the lattice above.
\end{proof}

The exponential generating function $\sum_{n\ge0}F_n z^n/n!=1/(2-e^z)$ gives
$t_n\sim n!/(2(\log 2)^{n+1})$ by subtracting its simple pole at $\log 2$.

\subsection{Explicit tests for the distance law}

With at most $t$ equations, the test lengths are quadratic in $t$ for progressions and cubic for arbitrary orders. For integers $t\ge1$, $e\in\{0,1\}$ put
\[
\begin{split}
 R_n(j)&=\left\lfloor\frac{\max(0,j+1-n)^2}{4}\right\rfloor
                   \quad(j\in\Z),\\
 K_{n,e}(t)&=\max_{1\le j\le t+e}
     \left((t+e)(j-1)-\binom j2-R_n(j-1-e)\right),\\
 C_n(t)&=\frac{2t(t^2+2)}3-2\sum_{j=1}^t R_n(j)-1.
\end{split}
\]
For fixed $n$, maximizing the quadratic leading term gives $K_{n,e}(t)=t^2/3+O_n(t)$. Summing squares gives $C_n(t)=t^3/2+O_n(t^2)$.

Write $\mu_p$ for the probability moment at arbitrary covolume, and put
$\Phi_L(p)=(\mu_p(L)-1)/p$, continued at $p=0$. The small-ball formula gives real analyticity on $p>-n$.

\begin{theorem}[Prescribed moment lists]\label{th:propertests}
Let $n\ge2$ and $t=2t_n$. Two $n$-dimensional lattices of arbitrary covolumes have the same distance law if any one of the following conditions holds.
\begin{enumerate}
\item[(i)] Their first $K_{n,0}(t)$ positive even moments agree.
\item[(ii)] Their moments agree at $p_0+2j$, $0\le j\le K_{n,1}(t)$, for some $p_0>0$.
\item[(iii)] Their functions $\Phi_L$ agree at $C_n(t)$ orders in $(-n,\infty)$ counted with multiplicity. Multiplicity $k$ requires agreement through derivative $k-1$.
\end{enumerate}
\end{theorem}

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$n$&$t_n$&First even&Shifted&Arbitrary\\
\midrule
3&16&351&384&17\,167\\
4&82&9\,073&9\,238&2\,238\,847\\
5&556&413\,290&414\,403&689\,677\,417\\
\bottomrule
\end{tabular}
\end{center}
The last three columns count measurements. Sections~\ref{sec:ordertest} and~\ref{sec:order2} sharpen the bounds in dimension three. Concentrating the multiplicity in (iii) at zero shows that the first $C_n(2t_n)$ positive integer moments of log distance also suffice.

\paragraph{Reduction to proper faces.}
We compare two lattices through one signed measure. The same differential system bounds the decay of its Cauchy transform for progressions and the sign changes of its density for arbitrary orders.
For each face $F$ let $\nu_F$ be the pushforward of intrinsic volume under $u=\|x\|^2$, with unit mass at a vertex. Equivalently, $\nu_F$ is the distributional derivative of $W_F$. For a lattice of covolume $c$, the divergence theorem applied to $x\|x\|^p$ gives
\[
     (n+p)\mu_p(L)=\frac1c\sum_{F\text{ facet}}\sqrt{h_F}
                                    \int u^{p/2}\dd\nu_F(u) .
\]
For $p>-n$ we may excise a small ball about the origin because its boundary term tends to zero. Let $\nu$ be the difference of the two weighted facet measures on the right. It has compact support in $(0,\infty)$ and total mass zero. Hence
\[
       \int u^{p/2}\dd\nu(u)=p(n+p)\bigl(\Phi_L(p)-\Phi_{L'}(p)\bigr).
\]
If $\nu=0$, the probability moments agree at all positive orders, so the distance laws agree by polynomial approximation in squared distance.

Differentiating \eqref{eq:ode} in the sense of distributions on a $k$-face $F$ gives
\[
 2(u-h_F)\nu_F'=(k-2)\nu_F-\sum_{G\text{ facet of }F}\delta_{FG}\nu_G .
\]
Indeed, apply the divergence theorem in $F$ to $(x-a_F)\varphi(\|x\|^2)$ for a smooth test function $\varphi$, in the notation of Lemma~\ref{lem:volume}. This also covers the face levels. At a vertex the identity reduces to $(u-h)\delta_h'=-\delta_h$.

Suppose two faces of the origin cell satisfy $F'=\pm F+z$ with $z\in L$. Corresponding points have equal distance to $L$, hence equal norm. The difference of squared norms is affine, so equality extends to the affine hulls. The measures and levels therefore agree. Keeping one representative per proper face class in each cell, in decreasing dimension, gives
\[
       (u-h_i)\nu_i'=\sum_j c_{ij}\nu_j,\qquad
       c_{ii}=\alpha_i=(\dim F_i-2)/2 .
\]
Off-diagonal terms involve only lower-dimensional faces. Each cell contributes at most $t_n$ rows by Theorem~\ref{th:exactfaces}, hence $t=2t_n$ suffices. The measure $\nu$ is a constant linear combination of the $\nu_i$.

\paragraph{A Wronskian estimate.}
For a nonzero analytic function $g$ on an interval let $z(g)$ count its distinct zeros there.

\begin{lemma}\label{lem:oscill}
Let $f_1,\ldots,f_r$ be linearly independent real analytic functions on an open interval. For the initial Wronskians $W_j=\operatorname{Wr}(f_1,\ldots,f_j)$ every nonzero $y$ in the span satisfies
\[
          z(y)\le r-1+2\sum_{j=1}^r z(W_j).
\]
\end{lemma}
\begin{proof}
In each initial segment, take constant linear combinations with distinct orders of vanishing at an interior point. The Vandermonde determinant gives a nonzero leading term, so no initial Wronskian vanishes identically. Write $y=\sum_{i=1}^j\lambda_i f_i$ with $\lambda_j\ne0$. The case $j=1$ is immediate. For $j\ge2$ apply Koiran, Portier and Tavenas \cite[Theorem~9 in the arXiv version]{KPT} to the independent functions
\[
     f_1,\ldots,f_{j-1},\qquad y-\sum_{i<j}f_i .
\]
These functions sum to $y$ and their last Wronskian is $\lambda_jW_j$. The resulting bound
$z(y)\le j-1+z(W_j)+z(W_{j-1})+2\sum_{i=1}^{j-2}z(W_i)$ gives the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:propertests}]
\emph{The common differential system.}
For (i) and (ii) we arrange that the moments appear as consecutive coefficients at infinity. Fix $a\ge0$. For $x$ to the right of all supports, define
\[
 Y_i(x)=x^{-a}\int\frac{u^a}{x-u}\,\dd\nu_i(u).
\]
Pairing the measure equations with $u^a/(x-u)$ yields
\[
 (x-h_i)Y_i'=\sum_jc_{ij}Y_j
                 -ah_i x^{-a-1}\int u^{a-1}\,\dd\nu_i(u).
\]
For instance the unscaled transform $T_i=x^aY_i$ contributes on the left
$(x-h_i)T_i'-aT_i+ah_i\int u^{a-1}(x-u)^{-1}\dd\nu_i$ before partial fractions. All supports stay away from zero.

For $a>0$ append $Y_*=x^{-a-1}$ with $xY_*'=(-a-1)Y_*$. Put $e=\mathbf1_{\{a>0\}}$. The triangular system $Y'=\mathcal B Y$ has $m\le t+e$ rows. Row $i$ is constant apart from the denominator $x-h_i$, with $h_*=0$ and $\alpha_*=-a-1$ in the extra row. Every nonzero entry above the diagonal in position $(i,j)$ satisfies $\alpha_i>\alpha_j$.

\emph{A polynomial bound for the minors.}
At a pole belonging to a single row, a local change of basis confines the singularity to one column. We prove the bound for distinct poles and then pass to the limit.
Let $w$ be the coefficient row of $\nu$ in the face measures, extended by zero if needed. Set $b_0=w$, $b_{j+1}=b_j'+b_j\mathcal B$. The matrix $D_k$ with rows $b_0,\ldots,b_{k-1}$ maps $Y$ to the derivatives of $wY$ through order $k-1$. Put $P(x)=\prod_{i=1}^m(x-h_i)$ with repetitions. For each $k$-column minor $M$ of $D_k$,
\begin{equation}\label{eq:minor-test}
 P^{k-1}M\text{ is a polynomial of degree at most }
 B_k=m(k-1)-\binom{k}{2}.
\end{equation}
First separate the poles and perturb the row numerators so that the residues have no positive integer eigenvalues. At one pole use $s=x-h_i$ and $s\mathcal B=R+\sum_{\ell\ge1}R_\ell s^\ell$. Since $R$ has rank at most one, choose $m-1$ independent vectors $y_0$ in its kernel. Extend each to $y=\sum_{j=0}^{k-1}y_js^j$ by
\[
 (jI-R)y_j=\sum_{\ell=1}^jR_\ell y_{j-\ell}\qquad(1\le j<k).
\]
Then $y'-\mathcal B y=O(s^{k-1})$. As $b_j=O(s^{-j})$, the identity
$b_{j+1}y=(b_jy)'+b_j(\mathcal B y-y')$ gives
$b_jy=(wy)^{(j)}+O(s^{k-j})$ for $j<k$ by induction on Laurent expansions. Complete these columns to a matrix invertible at zero. After right multiplication by this matrix, at most one column of $D_k$ has a pole, of order at most $k-1$. Expanding minors after multiplication by the analytic inverse gives the same bound for $M$.

At infinity $b_j=O(x^{-j})$ gives the degree bound in \eqref{eq:minor-test}. To remove the perturbation, interpolate at $B_k+1$ regular points of the limiting system. The values there converge, so the coefficients converge as well. Evaluation at every other regular point identifies the limit.

\emph{Leading exponents at infinity.}
Near positive infinity choose an upper triangular fundamental matrix $U$ with diagonal $(x-h_i)^{\alpha_i}$ and column $i$ equal to $x^{\alpha_i}$ times a convergent series in $1/x$. Construct the column upwards from the diagonal. Each higher row $j$ reached by a path of nonzero entries satisfies $\alpha_j>\alpha_i$. After division by $(x-h_j)^{\alpha_j}$ the derivative is $x^{\alpha_i-\alpha_j-1}$ times a convergent series in $1/x$. Integration from infinity introduces no logarithm. Set unreached entries to zero.

Read $wU$ from left to right, retaining each function outside the constant span of its predecessors. If $I$ indexes the first $k$ retained columns, their Wronskian satisfies
\[
          W_k=\det((D_k)_I)\prod_{i\in I}(x-h_i)^{\alpha_i}.
\]
Indeed, $D_k U$ lists the derivatives of the functions in $wU$. Each skipped column is a constant linear combination of earlier retained columns. Right multiplication by $U^{-1}$ thus acts triangularly on the retained columns with the indicated diagonal factors. Since the Wronskian is not identically zero, \eqref{eq:minor-test} gives
\[
            |W_k|\gg x^{-m(k-1)+\sum_{i\in I}\alpha_i}.
\]

Take $j$ independent ordinary columns of $wU$, omitting the extra one if present. When leading powers coincide, subtract a multiple of the earlier column from the later one. Ties require face dimensions of the same parity. Within each parity, removing a common fractional power leaves convergent Laurent series, so elimination separates the leading powers while preserving each exponent modulo one.

This lowers the sum of the original exponents $\alpha_i$ by at least $R_n(j)$. Indeed, at most $n$ distinct exponents in $\frac12\Z$ lie between $-1$ and $(n-3)/2$. The $r$th largest exponent below $-1$ is at most $-1-r/2$. Its loss is integral by parity, hence at least $\lceil r/2\rceil$. Summing through $(j-n)_+$ gives $R_n(j)$.

\emph{Consecutive moments.}
Suppose $wY\ne0$ and let $k$ be the number of retained columns. The coefficients of $x^{a+1}wY$ in powers of $x^{-1}$ are precisely $\int u^{a+j}\dd\nu$ for $j=0,1,\ldots$. If the first $K$ vanish, then $wY=O(x^{-a-1-K})$, with termwise differentiation valid.

Since $U$ is fundamental, $wY$ is a constant combination of the retained functions. Replacing a function with nonzero coefficient by $wY$ multiplies the Wronskian by that coefficient. At least $k-1-e$ remaining columns admit the preceding elimination. If $i$ indexes the replaced column, then
\[
 |W_k|\ll x^{-a-1-K+\sum_{j\in I\setminus\{i\}}\alpha_j
                     -R_n(k-1-e)-\binom{k}{2}} .
\]
Since $\alpha_i\ge-a-1$, comparison with the lower bound gives
\[
 K\le m(k-1)-\binom k2-R_n(k-1-e)\le K_{n,e}(t).
\]
For $a=0$ the constant term vanishes by zero total mass and list (i) gives $K_{n,0}(t)$ further zeros. For $a=p_0/2$ list (ii) gives $K_{n,1}(t)+1$ zeros directly. Both counts exceed the bound. Thus the transform vanishes, and polynomial approximation gives $\nu=0$ since $u^a>0$ on its compact support.

\emph{Arbitrary orders.}
For arbitrary orders, set $e=0$ and apply the system to the densities, analytic between consecutive levels by Lemma~\ref{lem:volume}. For each $k$ up to the retained rank, elimination on all $k$ ordinary columns gives
\[
             \deg\big(P^{k-1}\det((D_k)_I)\big)
             \le m(k-1)-\binom k2-R_n(k).
\]
Indeed, at infinity the Wronskian loses $R_n(k)$ in addition to the $\binom k2$ from differentiation.

The same polynomial controls each initial Wronskian across all intervals. Indeed, the rank of any initial block of columns of $D_m$ is unchanged on extending scalars from $\R(x)$ to meromorphic functions. Right multiplication of $D_m$ by an invertible upper triangular fundamental matrix also preserves each such rank. Since independent analytic functions have a nonzero Wronskian somewhere, this rank counts the independent scalar functions in the block. Hence the retained indices are independent of the interval, and the diagonal factors never vanish.

By Lemma~\ref{lem:oscill}, on each interval the number of strict-sign pieces of a nonzero density is at most $m$ plus twice the sum of the zero counts of its initial Wronskians. There are at most $m+1$ intervals, so the total is at most
\[
          t(t+1)+2\sum_{k=1}^t
          \left(t(k-1)-\binom k2-R_n(k)\right)
          = C_n(t)+1 .
\]
Extending the sum to $t$ adds only nonnegative terms. Since $n\ge2$, each facet has positive dimension and its squared-norm levels have zero $(n-1)$-dimensional measure. Thus $\nu$ has no atoms. Ignoring zero gaps and isolated levels, a nonzero $\nu$ has at most $C_n(t)$ sign changes.

\emph{From sign changes to zeros.}
If $\nu\ne0$ and its density changes sign $s$ times, then $\int u^{p/2}\dd\nu$ has at most $s$ real zeros counted with multiplicity. Otherwise choose $s+1$ corresponding powers and exponent derivatives, starting at order zero for each repeated root. With $u=\exp v$ these become exponential polynomials with real exponents. A nontrivial combination has at most $s$ zeros counted with multiplicity. Indeed, divide by the first exponential and differentiate to reduce the number of terms, then apply induction and Rolle's theorem.

Vanishing at the $s$ separating points imposes $s$ homogeneous conditions on $s+1$ coefficients. For a nonzero solution these zeros are simple and exhaust all roots. Up to a global sign, the combination has the sign of the density. Its integral against $\nu$ is therefore nonzero, contradicting the choice of tests. Finally, the factor $p$ in the facet identity supplies one zero at $0$ in addition to the multiplicities in (iii).
\end{proof}

\begin{proposition}[A bound on crossings]\label{prop:bound}
For $n\ge2$ put $K_n=C_n(2t_n)$. If two lattices have different distance laws, their probability moments agree at most $K_n-1$ times on $p>0$, counted with multiplicity. The covolumes may differ.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{th:propertests}(iii), using the fact that division by $p$ preserves multiplicities on the positive axis.
\end{proof}

Thus $K_n=O(t_n^3)=n^{O(n)}$. For consecutive even measurements starting at $2$, part (i) gives the smaller count $K_{n,0}(2t_n)$.

\subsection{A finite polynomial description}

We use standard facts from \cite{BCR,BPR}. Semialgebraic sets partition into finitely many connected real analytic semialgebraic manifolds. Projections preserve semialgebraicity and cannot increase dimension. A semialgebraic subset of a manifold has smaller dimension if it has empty relative interior. For a semialgebraic map, the locus of fibers of dimension at least $j$ has dimension at most the domain dimension minus $j$. Zero-dimensional semialgebraic sets are finite. Quantifier elimination and dimension computations are effective for rational input.

\begin{lemma}\label{lem:atlas}
A finite disjoint union $\mathcal D$ of semialgebraic sets over $\Q$ of dimension at most $d$ parametrizes $\cX$ with finite fibers. A single finite partition of $\mathcal D$ makes every even moment polynomial on each piece, with rational coefficients. Equality of shapes and equality of laws are semialgebraic on $\mathcal D$. Sets of dimension below $d$ represent null sets of shapes.
\end{lemma}
\begin{proof}
Even on the noncompact shape space, only finitely many facet normals are needed in frame coordinates. Choose a matrix $D$ of independent relevant columns maximizing $|\det D|$. By the simplex argument in Proposition~\ref{prop:finite}, $m=|\det D|\le J_n=2^n n!$ is an integer. Only finitely many intermediate groups satisfy
\[
          \Z^n\subseteq H=D^{-1}L\subseteq m^{-1}\Z^n,\qquad
          [H:\Z^n]=m .
\]
By Cramer's rule, all relevant vectors have coordinates in $S_H=(H\cap[-1,1]^n)\setminus\{0\}$ in this frame. Use $Q=D^TD>0$, $\det Q=m^2$, as parameter for each $(m,H)$. In coordinates $z=D^Tx$ form
\[
 P_Q=\{z:2v^T z\le Q[v]\ \text{for all }v\in S_H\}.
\]
The inequalities for $\pm e_i$ bound this polytope. Retain $Q$ precisely when $\vol P_Q=m$ and each $e_i$ defines a facet. Every maximizing frame passes. Conversely, for $L=DH$ the true cell in $z$ coordinates lies in $P_Q$ and has volume $m$. Strict containment would increase volume, so the cells coincide. The facet test therefore certifies relevance of every frame column without testing maximality.

Intersecting independent bounding hyperplanes gives candidate vertices linear in $Q$ over the rationals. Polynomial sign tests decide feasibility, coincidences and incidences. On each incidence piece triangulate by flags of faces using their vertex averages. Once the simplex orientations are fixed, the volume and all integrals
\[
             M_{2j}=m^{-1}\int_{P_Q}(z^TQ^{-1}z)^j\,\dd z
\]
are polynomial in the entries of $Q$. Indeed $Q^{-1}=\operatorname{adj}(Q)/m^2$, and monomial integrals over the standard simplex are rational. Thus the volume test is semialgebraic. Adding the degrees from the simplex Jacobian, the linear vertices and the adjugate gives a homogeneous polynomial for $M_{2j}$ of degree $n+(n+1)j$ in the ambient entries.

Two retained frames represent the same shape precisely when $Q'=U^TQU$ and $UH'=H$ for a frame change $U$. The columns of $U$ lie in $H$ and its entries have absolute value at most $J_n/m$ by Cramer's rule, since replacing a column of $D$ by another relevant vector preserves the simplex bound. Thus finitely many rational $U$ suffice, and each shape has finitely many representations. Proposition~\ref{prop:bound} tests equality of laws using the first $K_n$ even moments.

Finally, a basis matrix $C$ of $H$ gives the marked form $C^TQC$ by an invertible linear change. The countable integral changes of marking preserve null sets. This proves the assertion about dimension.
\end{proof}

\subsection{Choosing the powers}

\begin{proof}[Proof of Theorem~\ref{th:even}, except for the probability estimate]
We need to separate only pairs with different laws. Let $E_0\subseteq\mathcal D^2$ be the set of these pairs. After choosing $j$ increasing even powers, let $E_j$ consist of the pairs in $E_0$ that agree on all $j$ moments. We require
\begin{equation}\label{eq:dimtest}
                        \dim E_j\le 2d-j ,
\end{equation}
where negative dimension means the empty set. Lemma~\ref{lem:atlas} makes each test decidable.

All sufficiently large even powers pass the next test. Partition $E_j$ into finitely many connected analytic semialgebraic manifolds respecting the common polynomial pieces. Choose one pair per piece. By Proposition~\ref{prop:bound} each pair agrees at only finitely many powers. At every other power the moment difference is nonzero at the chosen point and thus cannot vanish identically on that piece. Excluding the finitely many exceptions across all pieces gives a lower-dimensional zero set on each by analyticity and semialgebraicity, proving \eqref{eq:dimtest}. We may choose the least admissible even power above the last, even within a prescribed infinite subset of the positive even integers.

We may start with $2$. Indeed, any $2k$ with $n\nmid k$ passes the first test. Otherwise the moments would agree on a product of open patches in the determinant slices. The polynomial for $M_{2k}$ would be a positive constant on one patch. By homogeneity its $n$th power would equal a constant times $(\det Q)^{n+(n+1)k}$ on an open cone, hence identically. Substituting $\diag(t,1,\ldots,1)$ contradicts this because $n$ does not divide the resulting exponent of $t$.

The first projection of $E_d$ has finite fibers outside a set of dimension at most $d-1$. By Theorem~\ref{th:radial}, equal-law competitors add only finitely many shapes. Thus the $d$-moment fibers are finite almost everywhere. Proposition~\ref{prop:dichotomy} gives regularity and parity since its open set $C$ must be empty. All shorter prefixes therefore have independent differentials almost everywhere.

At $j=d+1$ the first projection of $E_{d+1}$ is null. Proposition~\ref{prop:rigid} rules out competitors with the same law almost everywhere. The proof of Theorem~\ref{th:main}(i) gives uniqueness on an open conull set and the local inverse estimate. At $j=2d+1$ we have $E_j=\varnothing$, as required. For $n=3$ apply Theorem~\ref{th:three}.
\end{proof}

Theorem~\ref{th:even}(iii) follows from a general count in Section~\ref{sec:grid}. We treat unknown volume and adaptive measurements first to select orders for both scale conventions at once.
\section{Planar recovery, stability and scale}\label{sec:moreplane}

To prove Theorem~\ref{th:moreplane}, order the conorms of a unit-area lattice as $0\le p\le q\le r$. By Section~\ref{sec:plane}, the triples satisfying $pq+pr+qr=1$ parametrize the shapes bijectively. We keep the notation $a=p+q+r$, $b=pqr$, $c=a-b$ and $s=a+b$. Then $a\ge\sqrt3$ and $b\le 1/(3\sqrt3)$.

\subsection{Which two powers suffice?}

\paragraph{Variation of a moment.}
Fix the moment of smaller order. If its level set is connected and the moment of larger order varies strictly monotonically along it, the pair determines the shape. The differential of a single moment will let us verify both conditions. Write
\[
 (x_1,x_2,x_3)=(p+q,p+r,q+r),\qquad
 (h_1,h_2,h_3)=(r,q,p),\qquad v_i=x_i/c=1/(1+h_i^2).
\]
For $t>0$ put $A_t(v)=\int_0^1 [v+(1-v)z^2]^t\dd z$ on $0\le v\le1$. Along any smooth variation in the interior $0<p<q<r$ we have
\begin{equation}\label{eq:planevariation}
 \dd M_{2t}=\tfrac12(c/4)^t\sum_{i=1}^3 A_t(v_i)w_i,\qquad
 w_i=h_i\dd x_i,\qquad \sum_{i=1}^3 w_i=\dd(pq+pr+qr)=0.
\end{equation}
The two edges indexed by $i$ each have support distance $\sqrt{x_i}/2$ and length $h_i\sqrt{x_i}$. Parametrize either edge from its midpoint by the signed fraction $z\in[-1,1]$ of its half-length. At that point the squared norm is $(x_i+(c-x_i)z^2)/4$.

Each edge contributes the integral of its normal velocity against $\norm{x}^{2t}$ to first order. Adjacent swept strips overlap or leave gaps only near vertices, over areas of second order. Rotation adds an odd function of $z$, which integrates to zero. The even velocity is the derivative of the support distance. Multiplying by twice the edge length and the average weight gives \eqref{eq:planevariation}. This covers both equal-conorm boundaries with $p>0$ and the rectangular boundary $p=0$, where the third edge pair disappears.

\paragraph{The Jacobian.}
Let $0<f<g$ with $f\le1$. The curve $(A_f(v),A_g(v))$ is the graph of a strictly convex function on $0<v<1$. Since $A'_t>0$, it suffices to show that the slope $A'_g/A'_f$ increases strictly. For $g\ge1$, differentiating the integrand twice shows that $A_f$ is concave and $A_g$ convex, with at least one strict inequality. For $g<1$, put $Y=v+(1-v)z^2$ and let $\mathbb E_t$ denote expectation under the density proportional to $(1-z^2)Y^{t-1}$ on $[0,1]$. Then
\[
 \frac{A''_t}{A'_t}=(t-1)\mathbb E_t[(1-z^2)/Y].
\]
Passing from $f$ to $g$ multiplies the density by the increasing function $Y^{g-f}$ before renormalization. The expectation of $(1-z^2)/Y$ can only decrease because this function decreases in $z$ and oppositely monotone functions have nonpositive covariance. Hence $A''_g/A'_g>A''_f/A'_f$, as required.

In the interior, $v_1<v_2<v_3$ and the map from tangent vectors to $w$ in \eqref{eq:planevariation} is an isomorphism onto the plane $\sum_i w_i=0$. Indeed the map to the $x_i$ is invertible linear and all $h_i$ are positive. Consequently the Jacobian of $(M_{2f},M_{2g})$ is nonsingular by strict positivity of
\begin{equation}\label{eq:planeorientation}
 \det\bigl(1,A_f(v_i),A_g(v_i)\bigr)_{i=1}^3.
\end{equation}

\paragraph{Connected level sets.}
Use coordinates $p,H=q+r$. Since $qr=1-pH$, the domain is
\[
 0\le p\le1/\sqrt3,\qquad
 2(\sqrt{1+p^2}-p)\le H\le(1+p^2)/(2p),
\]
with upper endpoint $+\infty$ at $p=0$. The lower bound ensures real roots $q\le r$ and the upper bound expresses $q\ge p$. At fixed $p$ every $M_{2t}$ increases strictly with $H$. Indeed for $q<r$ we have $q_H=-(p+q)/(r-q)<0$ and $r_H=1-q_H>0$. Thus $w_1<0$, $w_2>0$ and $w_3\ge0$ for increasing $H$, and the assertion follows from \eqref{eq:planevariation} and $v_1<v_2\le v_3$.

At both endpoints the moment decreases strictly with $p$ up to the hexagon. On $q=r$ we have $x_1=x_2<x_3$ and $\dd x_3/\dd p=2(p/\sqrt{1+p^2}-1)<0$. On $p=q$ we have $x_1<x_2=x_3$ and $\dd x_1/\dd p=2$. Thus \eqref{eq:planevariation} gives the claim for $0<p<1/\sqrt3$ and continuity covers finite endpoints. By Lemma~\ref{lem:proper}, bounded $M_{2t}$ implies bounded $M_2$ and hence bounded $H$, so the moment diverges at the infinite end.

Each endpoint inequality restricts $p$ to an interval. Since $M_{2f}$ increases strictly with $H$, every nonempty level is a graph $H=H(p)$ over the intersection of these intervals. Compactness gives continuity. Unless the intersection is a singleton, strict decrease at both endpoints puts the interior of the graph in $0<p<q<r$. By \eqref{eq:planeorientation}, the derivative of $M_{2g}$ along this connected arc never vanishes, so its sign is constant. Strict monotonicity extends to the endpoints, proving uniqueness.

\paragraph{A pair that fails.}
For $f=21$, $g=22$ the determinant \eqref{eq:planeorientation} takes both signs in the interior. At the hexagon the three $v_i$ coincide at $3/4$. For an integer $m$ the expansion
\[
 A_m(v)=\sum_{j=0}^m\binom mj\frac{v^{m-j}(1-v)^j}{2j+1}
\]
gives by differentiation
\[
 \frac{A''_{21}(3/4)}{A'_{21}(3/4)}
 =\frac{1240655998016}{132209947593}
 >\frac{469}{50}>
 \frac{4182191627943}{445999307903}
 =\frac{A''_{22}(3/4)}{A'_{22}(3/4)} .
\]
The curve is therefore strictly concave near $3/4$, giving a negative determinant near the hexagon. As $r\to\infty$, we have $(v_1,v_2,v_3)\to(0,1,1)$. Dividing \eqref{eq:planeorientation} by $v_3-v_2$ gives a limit of
\[
 (1-A_f(0))A'_g(1)-(1-A_g(0))A'_f(1)>0,
\]
since $A_t(0)=1/(2t+1)$ and $A'_t(1)=2t/3$.

By \eqref{eq:planevariation} the Jacobian changes sign with \eqref{eq:planeorientation}. Since $\partial_H M_{42}>0$, use coordinates $(M_{42},p)$. In a small coordinate rectangle, injectivity forces strict monotonicity of $M_{44}$ in $p$ at fixed $M_{42}$. The direction cannot reverse by continuity, since two distinct points would then have equal values. Overlapping rectangles give a common direction throughout the connected interior, contradicting the sign change.

\subsection{A sharp global inverse estimate for the second and fourth moments}

Let $\rho$ be the sup norm distance between ordered conorm triples and $\Delta$ the sup norm distance between the pairs $(M_2,M_4)$. We prove
\begin{equation}\label{eq:planeestimate}
             \rho\le C(\Delta^{1/3}+\Delta^{1/2})
\end{equation}
with an absolute constant $C$. We use $X\lesssim Y$ or $Y\gtrsim X$ for $X\le C Y$, allowing the constant to depend on the neighborhood in local arguments, and $X\asymp Y$ for two-sided bounds. Recall that
\[
 s=12M_2,\qquad b^2=\tfrac34s^2-60M_4-\tfrac23 .
\]

\paragraph{Local estimates.}
On bounded $s$-sublevels the data distance is comparable to the sup norm distance in $(s,b^2)$. Near a point with $b>0$ the coefficients of $X^3-aX^2+X-b$ thus vary by $O(\Delta)$. At each root of either cubic, the product of distances to the other cubic's roots is $O(\Delta)$, so some root in the other triple lies within $O(\Delta^{1/3})$. This controls both extremes, and the sum $a$ controls the middle root. For distinct roots the implicit function theorem gives local Lipschitz continuity. At a double root the simple root is smooth and the quadratic formula gives exponent $1/2$ for the pair.

At $p=0$ the simple root $p$ is smooth in $(s,b)$ with $p(s,0)=0$ and $p_b(s,0)=1$, by the cubic. Write
\[
 H=q+r=s-b-p,\qquad D=(r-q)^2=H^2-4+4pH.
\]
At the rectangular boundary $p$ and $H$ may vary by $O(\sqrt\Delta)$. A direct square-root estimate in the quadratic formula would halve the exponent again. The cancellation $D_b(s,0)=0$ for every $s$ prevents this loss. Indeed $|D_b|\lesssim b$ locally for $b\ge0$, so integration gives Lipschitz continuity of $D$ in $(s,b^2)$. Taking $\sqrt D$ gives exponent $1/2$ even at the square. On a compact sublevel of $s$, a finite cover gives exponent $1/3$ for nearby pairs. Compactness and injectivity handle the rest.

\paragraph{Uniformity at infinity.}
Put $u=p+q$ and $\alpha=4pq/u^2\in[0,1]$. Then
\begin{align*}
 (p,q)&=\tfrac u2(1-\sqrt{1-\alpha},1+\sqrt{1-\alpha}),&
 r&=\frac1u-\frac{\alpha u}4,\\
 s&=\frac1u+u-\frac{\alpha^2u^3}{16},&
 b&=\frac{\alpha u}4\left(1-\frac{\alpha u^2}4\right).
\end{align*}
Since $q\le r$ implies $q\le1$, we have $u\le2$. For all sufficiently large $s$ and every $\alpha\in[0,1]$, the equation for $u$ has a unique solution in $(0,2]$, with $u\asymp 1/s$. Indeed, $s$ decreases strictly in $u$ near zero and is uniformly bounded when $u$ stays away from zero. The resulting $r$ exceeds $q$. Implicit differentiation gives the uniform bounds
\[
 |u_s|\lesssim s^{-2},\qquad |u_\alpha|\lesssim s^{-5},\qquad
 b_\alpha=\frac{u}{4}+O(s^{-3}),\qquad |r_\alpha|\lesssim s^{-1}.
\]
For fixed $s$ and $0\le\alpha\le\beta\le1$, integration of $\partial_\alpha b^2\gtrsim \alpha/s^2$ gives
\[
 b(s,\beta)^2-b(s,\alpha)^2\gtrsim(\beta^2-\alpha^2)/s^2.
\]
Also $(\sqrt{1-\alpha}-\sqrt{1-\beta})^2\le\beta^2-\alpha^2$, since $\beta-\alpha\le(1-\alpha)(\beta+\alpha)$. The displayed conorm formulas now imply
\[
 \rho\big((s,\alpha),(s,\beta)\big)
 \lesssim\frac{\sqrt{\beta^2-\alpha^2}}s
 \lesssim\min\big\{s^{-1},\,|b(s,\beta)^2-b(s,\alpha)^2|^{1/2}\big\}.
\]
Here $(s,\alpha)$ denotes the shape in these coordinates.

If $\Delta\le1$ and $s$ is sufficiently large, the other value $s'$ differs by at most $12\Delta$ and is comparable to $s$. At fixed $\beta$, the $s$-derivatives of the three conorms and of $b^2$ are bounded by the above formulas. Changing $s'$ to $s$ therefore costs $O(\Delta)$ in $\rho$ and changes $b^2$ by $O(\Delta)$. The moment formulas bound the original difference of squared products by $O(s\Delta)$. Consequently
\[
 \rho\lesssim\Delta+\min\{s^{-1},\sqrt{s\Delta}\}
 \lesssim\Delta^{1/3},
\]
where the minimum is bounded by the geometric mean with weights $1/3,2/3$. For $\Delta\ge1$, boundedness of $b$ gives $|s-s'|^2\le|s^2-(s')^2|\lesssim\Delta$ by the fourth moment formula. Since $p,q\le1$ and $r=s-p-q-b$, this yields $\rho\lesssim\sqrt\Delta$. This proves \eqref{eq:planeestimate}.

\paragraph{Sharpness.}
Near the hexagon compare the two triples
\[
 \sqrt{(1+t^2)/3}\,(1,1,1)+t v,\qquad
 v\in\big\{(-1,0,1),\,(-1,-1,2)/\sqrt3\big\},\qquad t\downarrow0.
\]
Both satisfy the unit-area constraint. Their sums agree, their products differ by $2t^3/(3\sqrt3)$, and $\rho\asymp t$. Thus $\Delta\asymp t^3$. For comparison to the hexagon itself one has exponent $1/2$, since $a-\sqrt3=O(\Delta)$ there and $\sum_{x=p,q,r}(x-a/3)^2=2(a^2-3)/3$ with multiplicities.

With the base point fixed at a repeated root, the local exponent $1/2$ is sharp. Add $-t,t$ to two equal positive conorms, divide all three by $\sqrt{1-t^2}$ and reorder. This gives $\rho\asymp t$ and $\Delta=O(t^2)$. At a nonsquare rectangle keep $s$ fixed, take $p=t$, and solve $q+r=(s-2t)/(1-t^2)$, $qr=1-t(q+r)$. The roots remain positive and distinct and again $\rho\asymp t$, $\Delta=O(t^2)$.

The exponent $1/3$ is necessary even among arbitrarily thin shapes. Compare $(s,1)$ with $(s',0)$ for $s'=\sqrt{s^2-4b(s,1)^2/3}$ as $s\to\infty$. Their fourth moments agree, $\Delta\asymp s^{-3}$, and the smallest conorms differ by order $s^{-1}$. Finally, comparing the square to $(s,0)$ as $s\to\infty$ gives $\rho\asymp s$ and $\Delta\asymp s^2$, proving sharpness also for large errors.

\subsection{Recovery without knowing the area}

Let $L$ have area $D>0$ and write $M_j$ for the moments of the unit-area lattice $D^{-1/2}L$. Scaling gives $\mu_{2m}=D^m M_{2m}$ for probability moments on the torus and $K_{2m}=D^{m+1}M_{2m}$ for unnormalized Voronoi integrals. Both recovery arguments use the same sixth-moment formula.

The derivation of \eqref{eq:planeint} applies with $m=3$. Using $S_4=a^3+7a^2b-3a-5b$, obtained by expanding $\sum_{\rm cyc}r(a-r)^4$ and using $r^3=ar^2-r+b$, gives
\begin{align*}
 17920 M_6&=16S_4+8cS_3+6c^2S_2+5c^3S_1,\\
 2240 M_6&=5s^3-20s b^2+16b^3-8s.
\end{align*}
In the first line one substitutes $r^2=c/(p+q)-1$ in the inner sum of \eqref{eq:planeint}.

\paragraph{Probability moments.}
Put $S=12\mu_2=Ds$ and $B=Db$. Since $b/a\le1/9$ we have $0\le B\le S/10$. The identities for $M_4,M_6$ give
\[
 1440\mu_4=18S^2-24B^2-16D^2,\qquad
 2240\mu_6=5S^3-20SB^2+16B^3-8SD^2 .
\]
Eliminating $D^2$ yields
\[
 B^2(S-2B)=90S\mu_4-280\mu_6-S^3/2.
\]
The left side is strictly increasing on $[0,S/10]$ since its derivative is $2B(S-3B)$. This determines $B$ and then $D>0$. Theorem~\ref{th:plane} recovers the normalized lattice.

\paragraph{Unnormalized integrals.}
Now put $S=12K_2=D^2s$, $U=K_4/S^{3/2}$ and $t=b/s$. The same identities give
\[
 t^2=\tfrac34-60U/\sqrt s-2/(3s^2),\qquad
 2240K_6/S^2=F(s)=s(5-20t^2+16t^3)-8/s.
\]
At fixed $U>0$ the first right side increases strictly with $s>0$, so $0\le t^2\le1/100$ specifies an interval and we take $t\ge0$. There $s\,\dd(t^2)/\dd s=3/8-t^2/2+1/s^2$. Substitution gives
\[
 F'(s)=-(1-2t)\big(2(1-t)^2+1/2+12/s^2\big)<0
\]
in the interior. Thus the data determine $s$, then $b=st$ and $D=\sqrt{S/s}$. The cubic in Section~\ref{sec:plane} gives the normalized shape.

\paragraph{Optimality.}
Both conventions require three measurements. Adjoining $D>0$ to the analytic shape charts of Lemma~\ref{lem:rank} gives three parameters. For order $j$, the factor $D^{j/2}$ or $D^{1+j/2}$ preserves real analyticity. For any two fixed positive exponents the maximal-minor argument gives locally constant rank at most two almost everywhere. The constant rank theorem gives positive-dimensional local fibers.

\section{The sharp threshold at unknown covolume}\label{sec:scale}

In Theorem~\ref{th:scale} lattices with bounded data may collapse to lower-dimensional tori. We identify where compactness can fail. Write $\mathcal Y_j=(0,\infty)\times\mathcal X_j$ for $j$-dimensional lattices up to isometry, retaining scale. Here $(a,L)$ represents $aL$ for a unit-covolume lattice $L$. Use the product measure class and let $\mathcal Y_0$ be a point with all moments zero. The probability moment of order $p$ on $\mathcal Y_j$ is $a^p M_p(L)$, so Lemmas~\ref{lem:c1} and~\ref{lem:rank} extend to the positive parameter $a$. For fixed exponents denote the moment map on $\mathcal Y_j$ by $G_j$.

\begin{lemma}\label{lem:collapse}
For a nonempty list put $Z_n=\bigcup_{0\le j<n}G_j(\mathcal Y_j)$. This set is closed, has Hausdorff dimension at most $n(n-1)/2$, and $G_n$ has compact preimages of compact sets disjoint from $Z_n$.
\end{lemma}
\begin{proof}
We induct on $j$. For any sequence in $\mathcal Y_j$ with bounded data, we seek a subsequence with lattices converging in $\mathcal Y_j$ or data converging to those of a lower-dimensional torus. The case $j=0$ is immediate. For $j>0$ the radius estimate in Lemma~\ref{lem:proper} scales to $\mu_p\ge 2^{-j-1-p}R^p$. Thus radii and covolumes are bounded above. If covolumes stay bounded away from zero, normalize and apply that lemma to extract a convergent subsequence.

Otherwise pass to a subsequence with covolumes tending to zero. For each lattice choose a shortest nonzero vector $v$. The open ball of radius $\norm{v}/2$ lies in the cell, so $\norm v\to0$. Extend the primitive vector $v$ to a basis and project onto $v^\perp$ to obtain a lattice of dimension $j-1$. The induced map of tori preserves uniform probability. A point and its projection have distances $D,D'$ from zero satisfying
\[
                        D'\le D\le\sqrt{(D')^2+\norm{v}^2/4}.
\]
Indeed, lift a minimizing representative on the projected torus and shift it by a multiple of $v$ to bound its parallel component by $\norm{v}/2$ in absolute value. By uniform continuity of each power on the bounded radius interval, the two moment lists differ by $o(1)$. Apply induction to the projected tori.

This subsequence property proves closedness of the finite union $Z_n$ and the claimed compactness. The dimension bound follows from the countable locally Lipschitz parametrizations of the lower-dimensional images, since $\dim\mathcal Y_j=j(j+1)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:scale}]
\emph{Separation.}
Small-radius probabilities determine covolume. By Theorem~\ref{th:radial} a law therefore determines finitely many lattices and a unique one for almost every source. Common scaling preserves moment and law equalities, so normalize only the first lattice. The graph argument of Lemma~\ref{lem:graphs} uses $(N-1)+N=2N-1$ pair parameters. Projection to the first normalized lattice and exponents has null image for $k>N$, and to the exponents alone for $k>2N-1$. Restoring scale gives almost-everywhere and simultaneous separation.

\emph{Parity and the lower bound.}
For a list of length $k$ put $\Omega_k=\R^k\setminus Z_n$. Shrinking a fixed lattice sends its data to zero while it leaves every compact subset of $\mathcal Y_n$, so properness fails on the full target. By Lemma~\ref{lem:collapse} the restriction $G_n:G_n^{-1}(\Omega_k)\to\Omega_k$ is proper. Thus for closed $C\subseteq\mathcal Y_n$, $G_n(C)\cap\Omega_k$ is closed in $\Omega_k$, or equivalently $Z_n\cup G_n(C)$ is closed in $\R^k$.

For $k=N$ exclude the set
\[
            Z_n\ \cup\ G_n\big((0,\infty)\times\Sigma\big),
\]
where $\Sigma$ is the singular shape locus of Section~\ref{sec:geometry}. This union is closed by the preceding observation. Lemmas~\ref{lem:collapse} and~\ref{lem:quotient} cover both parts by countably many locally Lipschitz images of dimension at most $N-2$. The ray argument of Lemma~\ref{lem:degree} makes the complement path connected.

Choose a regular value of $G_n$ on the nonsingular locus outside $Z_n$ and the singular image. Join it to the negative orthant by a path $\gamma$ in this complement. Avoiding $Z_n$ makes the preimage compact, and avoiding the singular image keeps it in the nonsingular manifold. The coincidence set is closed in $G_n^{-1}(\gamma([0,1]))\times[0,1]$, hence compact. Since the final fiber is empty, the mod-two degree argument of Lemma~\ref{lem:degree} gives a finite even fiber at the initial value.

In Proposition~\ref{prop:dichotomy} now take $U$ to be the nonsingular full-rank locus on $\mathcal Y_n$ and replace the excluded target set by
\[
                       Z_n\cup G_n(\mathcal Y_n\setminus U).
\]
It is closed by relative properness and null by the constant-rank proof there and Lemma~\ref{lem:collapse}. On $U$ its preimage is null by local invertibility. The proof on open patches of lower rank and the removal of any prescribed null set are unchanged. This proves the full lower bound, padding shorter lists as before.

\emph{Generic regularity and stability.}
For a successful $(N+1)$-tuple the local rank argument gives rank $N$ almost everywhere. On the full-rank locus the preimage of $Z_n$ is null by local projection to $N$ independent coordinates and the dimension bound on $Z_n$. Small closed target balls disjoint from $Z_n$ have compact preimages. As in Theorem~\ref{th:main}(i), the inverse on the image of an open conull set is locally Lipschitz. The analytic-minor argument of \eqref{eq:jacobian} gives full rank almost everywhere for almost every $N$-tuple. The preceding parity argument gives regular fibers of positive even cardinality almost everywhere.

\emph{Even powers.}
Use $\mathcal D\times\mathcal D\times(0,\infty)$ to parametrize two unit lattices and the relative scale $a$. Each equality $M_{2j}(L)=a^{2j}M_{2j}(L')$ is piecewise polynomial. Proposition~\ref{prop:bound} applies to probability laws at arbitrary scales, since dividing each cell's face functions by its volume preserves the triangular system. Equivalently, the radial distribution is evaluated at $u/a^2$ under dilation by $a$. Thus pairs with unequal laws still form a semialgebraic set.

Start in dimension $2N-1$ and impose $\dim E_j\le 2N-1-j$ by the witness argument of Section~\ref{sec:even}. At $j=N$ the projection to the first normalized lattice, of dimension $N-1$, has finite fibers almost everywhere. At $j=N+1$ its image is null, and at $j=2N$ no unequal laws remain. Equal laws have the same scale and finitely many representatives. Restore the common scale and apply the preceding regularity and parity arguments.
\end{proof}

\subsection{Stability on compact families of three-tori}

\begin{corollary}\label{cor:3stable}
Fix the eleven even powers from Theorem~\ref{th:even} in dimension three at unit covolume, or the twelve from Theorem~\ref{th:scale} at arbitrary covolume. Denote the corresponding probability moment map by $G$. For $R>1$ there are constants $C,\alpha>0$ depending on $R$ and the powers such that whenever two Gram matrices $Q,Q'$ in the indicated domain satisfy $R^{-1}I\le Q,Q'\le RI$, there is a $U\in\GL_3(\Z)$ with
\[
       \norm{Q'-U^TQU}_{\mathrm F}
             \le C \norm{G(Q')-G(Q)}^\alpha .
\]
Here the matrix norm is the Frobenius norm. The estimate includes shapes with symmetries and changes of Voronoi type.
\end{corollary}
\begin{proof}
The domain is compact and semialgebraic. In \eqref{eq:cube}, eigenvalue bounds and comparison with the zero translate leave finitely many candidates uniformly. For even powers the integral is semialgebraic. Indeed, for fixed $Q$ the minimizing regions are polytopes defined by affine inequalities with coefficients polynomial in $Q$. Partition by vertex and face incidences and integrate on flag simplices as in Lemma~\ref{lem:atlas}, using rational functions for the vertices. Boundary ties are null.

If $G(Q')=G(Q)$, universal recovery gives $Q'=U^TQU$. Then $R^{-1}\norm{U}_{\mathrm F}^2\le\tr Q'\le3R$. Thus minimizing the left side over the fixed finite set $\norm U_{\mathrm F}\le\sqrt3R$ of unimodular matrices gives a continuous semialgebraic function vanishing wherever the data distance vanishes. The compact semialgebraic \L{}ojasiewicz inequality \cite{BCR} gives the estimate.
\end{proof}

\section{The exact number of adaptive measurements}\label{sec:adaptive}

An adaptive policy chooses each positive exponent deterministically from preceding exact answers. We count only moments and may pad a policy to its maximum length. Put $b=d$ at unit volume and $b=N$ for probability moments at arbitrary volume. We seek the distance law. Whether it determines every lattice remains open in some dimensions.

\begin{extension}[Adaptive threshold]\label{th:adaptive}
Let $n\ge3$.
\begin{enumerate}
\item[(i)] A policy using $b+1$ moments recovers the law of every lattice. Starting at order $2$, it uses semialgebraic tests to choose strictly increasing even orders from a finite menu.
\item[(ii)] No deterministic policy with at most $b$ measurements recovers all laws. For Borel policies of this length, almost every lattice has a competitor with the same transcript and a different law, even when competitors are restricted to any prescribed conull set.
\end{enumerate}
In dimension three the exact adaptive counts for universal isometry recovery are six at fixed volume and seven at unknown volume. In all dimensions $n\ge3$ the policy in (i) identifies almost every lattice among all competitors.
\end{extension}

\begin{proof}
\emph{Upper bound.}
Use the atlas of Lemma~\ref{lem:atlas}, adjoining a positive scale if necessary. Even moments and comparison of laws are semialgebraic. At arbitrary volume the law determines the scale by its small-ball coefficient. Thus each law has only finitely many representatives by Theorem~\ref{th:radial} and the atlas lemma.

Let $S$ be the parameters consistent with the answers so far. When $\dim S=r>0$ we choose a power reducing dimension for every possible answer. Partition $S$ into finitely many connected analytic semialgebraic manifolds refining the atlas, with all even moments analytic on each. Each $r$-dimensional piece contains two points with distinct laws. By Proposition~\ref{prop:bound} at most $K_n-1$ positive orders per pair fail to distinguish them. Outside this finite union, each even moment is analytic and nonconstant on every top-dimensional piece, so its levels have smaller dimension.

The first order may be $2$ by the homogeneity argument in Section~\ref{sec:even} or by variation of scale. Once $S$ is finite, the same argument gives one more even power separating its distinct laws. Any padding may use larger even orders.

A finite menu requires a bound on forbidden orders independent of the answers. For a fixed exponent prefix, decompose the moment graph into cylindrical semialgebraic cells, placing answer coordinates first and respecting the atlas pieces. Splitting algebraic root branches by multiplicity gives analytic cells. This uniformly bounds the number of connected analytic pieces per fiber and the size of every finite fiber. Analytic cell decomposition for semialgebraic sets \cite{BCR,BPR} gives the same bounds.

Each prefix thus has a uniform bound on the number of forbidden even orders. Both the dimension test and separation on finite fibers are first-order semialgebraic conditions. Choose the least larger even order passing the relevant test. Equivalently, quantifier elimination can find a cutoff valid for all feasible answers. Induction on depth gives a finite menu. After $b$ measurements the remaining set is finite. The last test determines its law.

\emph{Lower bound.}
Shrink the prescribed conull set to a Borel conull set $E$ on which distinct shapes give distinct laws, using Theorem~\ref{th:radial} and the small-ball coefficient. Fix a deterministic policy of length $b$ and \emph{any} positive-measure Borel set $S\subset E$. We construct a branch on which some point of $S$ shares its transcript with another point of $E$. Either a positive-dimensional ambiguity survives or parity applies to the final fiber.

On the open nonsingular locus of lattices with nondegenerate Voronoi vertices all powers are analytic regardless of rank, by the proof of Lemma~\ref{lem:rank}. Cover this conull manifold by countably many charts. In marked coordinates treat points off the manifold or outside $E$ as exceptional. For variable volume include the lower-dimensional spaces of Section~\ref{sec:scale} down to the point of dimension zero. These exceptional sets have zero $b$-dimensional Hausdorff measure. Each scalar moment is locally Lipschitz in the corresponding charts.

Intersect $S$ with the common analytic locus, retaining positive measure. After $j$ regular choices we maintain an analytic slice of dimension $r=b-j$ consisting of all points on the manifold giving the chosen answers. Its intersection with $S$ must have positive $\mathcal H^r$ measure, and the remaining exceptional sets must be $\mathcal H^r$-null. The answers so far fix the next exponent.

If the next moment is constant on a connected open patch of this slice meeting $S$ in positive measure, take that answer and restrict to the patch. This step costs no dimension. At each later step we retain a positive-measure portion of $S$ in the current slice while losing at most one dimension. Either take another constant patch or use Fubini in a submersion chart meeting $S$ in positive measure. These cases exhaust the possibilities because the critical set of a nonconstant analytic function on a connected manifold is null. The final slice has dimension at least one and thus contains two distinct points of $S$.

Otherwise a submersion chart gives a positive-measure set of next answers whose slices meet $S$ in positive measure. By Sard's theorem we can avoid all critical values on the \emph{whole} current analytic slice. We also need each remaining exceptional set to have an $\mathcal H^{r-1}$-null slice.

To see that almost every answer meets this last requirement, cover an $\mathcal H^r$-null set in a Lipschitz patch by balls of arbitrarily small radii $\rho_i$ with $\sum_i\rho_i^r$ arbitrarily small. Each ball contributes at most $O(\rho_i^{r-1})$ to the sliced content over an interval of length $O(\rho_i)$. Integrating and passing to the limit proves the assertion, including when $r=1$. Countably many patches suffice.

Suppose all $b$ choices were regular. Since $\mathcal H^0$ counts points, no exceptional point remains. Freeze the selected exponents along this branch. At every preimage, the tangent space after $j$ answers is the common kernel of the first $j$ moment differentials. Regularity on the whole slice means the next differential is nonzero on this kernel. Thus the fixed list gains one rank at each step and has rank $b$ at every preimage.

All preimages lie in $E$, and at variable volume the value avoids $Z_n$. Lemma~\ref{lem:degree} or the parity argument of Section~\ref{sec:scale} gives a positive even number of preimages. One belongs to $S$. All follow the same branch because identical answers force identical subsequent choices. This proves the collision claim for every deterministic policy, regardless of measurability.

For a Borel policy the transcript is Borel by joint continuity in shape and exponent. Points of $E$ with a distinct competitor in $E$ form a projection of a Borel subset of a product of standard Borel spaces. The analytic set theorem gives universal measurability using countably many charts. The complement in $E$ contains no Borel set of positive measure by the preceding argument, hence is null. Theorems~\ref{th:three} and~\ref{th:radial} give the conclusions.
\end{proof}

The policy chooses each new power on the fiber of the actual answers. Whether a single fixed list of six powers works for every three-torus of prescribed volume remains open.
\section{Recovery from a prescribed set of orders}\label{sec:selection}
Write $N=n(n+1)/2$, $d=N-1$ and
\[
 (b,s)=\begin{cases}
 (N-1,2N-1)&\text{at fixed covolume},\\
 (N,2N)&\text{at variable covolume}.
 \end{cases}
\]
We assume $n\ge3$. Here $b$ counts free parameters, and $s$ measurements suffice to test equality of laws for all pairs at once. As in Section~\ref{sec:intro}, we use the smooth measure class in marked Gram coordinates and count isometry classes in each fiber.

\begin{theorem}[Every sublist of the appropriate size works]\label{th:sequence}
Every infinite set $\mathcal P\subset (0,\infty)$ contains a sequence of distinct orders with the following guarantees for \emph{every} sublist of the indicated size.
\begin{enumerate}
\item For $b$ orders, almost every source has a finite regular fiber of positive even cardinality.
\item For $b+1$ orders, almost every source is unique among all competitors. For each list the inverse on the image is locally Lipschitz in local coordinates on an open conull set.
\item For $s$ orders, two lattices have the same moments exactly when they have the same distance law.
\end{enumerate}
One sequence and one conull set suffice for both scale conventions and all sublists. In dimension three the $s$ orders recover every lattice. For $\mathcal P=\{2,4,6,\ldots\}$, real quantifier elimination constructs a sequence starting at $2$. We make no efficiency claim.
\end{theorem}

The location of the orders plays no role. They may lie in an arbitrarily short interval, tend to zero or belong to any prescribed infinite set of nonintegral powers.

\begin{lemma}[Fixed real orders]\label{lem:power}
On the finite atlas of Lemma~\ref{lem:atlas}, with or without a positive scale parameter, each moment of fixed positive real order is definable in the o-minimal structure $\R_{\mathrm{an},\exp}$. All these moments are real analytic in the parameters on the pieces of a single finite semialgebraic partition.
\end{lemma}
\begin{proof}
For a frame $D$ write $Q=D^TD$ and $m=|\det D|$. The unit-covolume cell becomes the polytope $P_Q$ in coordinates $z=D^Tx$, with volume $m$ and integrand $m^{-1}(z^T Q^{-1} z)^{p/2}$. Set the quadratic form to one outside the polytope and at zero, then multiply the integrand by the indicator of the punctured polytope. The base is positive and semialgebraic, so the integrand is real power-constructible. Its parameter integral is definable by \cite[Remark 2.3 and Theorem 2.4]{CCRS}. A scale $a$ contributes the definable factor $a^p$. This treats each $p$ separately.

To prove analyticity, fix the face incidences and triangulate by flags, using the origin as cell center. Each simplex has a nonsingular vertex matrix $Y(Q)$ with entries linear in $Q$. The integrand on the standard simplex is a determinant factor times
\[
 \norm{z}^p\left(\frac{z^TY^TQ^{-1}Yz}{\norm{z}^2}\right)^{p/2}.
\]
Near each parameter the quotient on real unit directions stays in a common right half-plane after complexification. Integration preserves the local holomorphic extension, with domination by a constant times $\norm{z}^p$. Refinement into analytic manifold pieces gives the claim, including lower-dimensional incidences.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sequence}]
We must reduce ambiguity for every earlier sublist, including those that omit the first order. Work in the normalized shape atlas. When the scale varies, homogeneity lets us normalize the first lattice and retain only the relative scale of the second. Under either convention, the space of pairs then has dimension $s-1$ and the first lattice has $d$ free parameters.

For a finite set $J$ of orders let $E_J$ consist of pairs with distinct laws and equal $J$-data. Proposition~\ref{prop:bound} and Section~\ref{sec:scale} test equality of laws by finitely many even moments, a semialgebraic condition. By Lemma~\ref{lem:power}, $E_J$ is definable. For every selected subset of size at most $s$ we require
\[
                  \dim E_J\le s-1-|J|,\qquad \dim\varnothing=-\infty .
\]
The empty list satisfies the bound. Assume it holds for all current sublists of size at most $s$. For each $E_J$ with $|J|<s$, take a finite partition into connected analytic cells refining the common pieces of the lemma. This uses analytic cell decomposition for $\R_{\mathrm{an},\exp}$ \cite{DM}. Choose one pair in each nonempty cell. By Proposition~\ref{prop:bound} each pair agrees at only finitely many orders, even at arbitrary scales by Section~\ref{sec:scale}.

Across all current sublists and both scale conventions we have excluded only finitely many orders, including those already chosen. Every remaining order in $\mathcal P$ gives an analytic moment difference nonzero at each witness. Its zero set has smaller dimension on each cell. This proves the bound for every sublist containing the new order.

At size $b$ the pair set has dimension at most $d$, hence finite fibers outside a set of first parameters of dimension below $d$. Small-radius probabilities determine volume, so equal laws add only finitely many representatives by Theorem~\ref{th:radial} and Lemma~\ref{lem:atlas}. Restoring the common scale preserves finiteness. Thus positive-dimensional fibers are exceptional and the regularity and parity argument of Proposition~\ref{prop:dichotomy} and Section~\ref{sec:scale} applies.

At size $b+1$ the first projection has dimension below $d$, and equal-law ambiguities are null by Proposition~\ref{prop:rigid}. Local inversion follows as in Theorems~\ref{th:main} and~\ref{th:scale}. At size $s$ no pair with distinct laws remains. Intersecting over the countably many sublists gives the common conull set.

For any effectively enumerated infinite set of positive even orders, scan for a larger order passing the semialgebraic tests. Only finitely many fail. If $2\in\mathcal P$, it passes the first test by homogeneity (Section~\ref{sec:even}) at fixed scale and strict variation of relative scale otherwise.
\end{proof}

\begin{corollary}[Exact correction of corrupted measurements]\label{cor:errors}
Suppose up to $e$ measurements may be changed arbitrarily and up to $a$ others erased, with the erasure locations known. Among fixed lists the sharp count for unique recovery on a conull set is
\[
                         b+1+2e+a .
\]
The upper bound compares almost every source to \emph{all} other lattices. For simultaneous testing of the law on all sources, $s+2e+a$ suffice. Both upper bounds can use orders from any prescribed infinite set.
\end{corollary}
\begin{proof}
Choose a list from Theorem~\ref{th:sequence}. Two sources consistent with the same observations agree outside the erased positions and the union of their error sets. Removing these at most $2e+a$ positions leaves a sublist of the required length.

Conversely, retain any $\max(0,k-2e-a)$ positions of a shorter list of length $k$. By Theorems~\ref{th:main} and~\ref{th:scale}, two distinct sources in any prescribed measurable conull set agree there. We can take the sources in a conull subset where the law determines the shape. If no positions remain, any two such sources suffice. Erase up to $a$ other positions, leaving at most $2e$ unretained positions. Split these into two groups of at most $e$ each and copy one source per group. The resulting observations are consistent with either source.
\end{proof}

\begin{corollary}[Restricted adaptive experiments]\label{cor:adaptive}
With either scale convention, the sharp adaptive count for universal recovery of the law remains $b+1$ when orders are restricted to any infinite $\mathcal P\subset(0,\infty)$. A deterministic policy with a finite menu suffices.
\end{corollary}
\begin{proof}
For a fixed prefix, decompose its answer graph into analytic cylindrical cells with answer coordinates first, respecting the atlas pieces. This uniformly bounds the number of connected analytic pieces per feasible fiber. In each positive-dimensional fiber, choose two points with different laws per top-dimensional piece, possible since each law has finitely many representatives. At most $K_n-1$ orders per pair fail to distinguish them, with $K_n$ from Proposition~\ref{prop:bound}. All other orders give a nonconstant analytic function on each piece, so the dimension drops for \emph{every} next answer. For finite fibers test all pairs with different laws.

For each prefix a sufficiently long fixed list from $\mathcal P$ therefore contains a suitable unused order for every feasible answer. Choose the first by the definable dimension or separation test. Induction on depth gives finitely many prefixes, hence a finite menu. After $b$ steps the remaining set is finite. One more order separates its laws. The unrestricted lower bound of Theorem~\ref{th:adaptive} applies.
\end{proof}
\section{An integer sampling bound for all fixed real orders}\label{sec:grid}
Draw $B_H$ uniformly from the nonsingular $n$ by $n$ integer matrices with entries in $[-H,H]$ and put $L_H=|\det B_H|^{-1/n}B_H\Z^n$. All real unit-covolume lattices may compete. We fix the dimension and the exceptional set or list of powers throughout.

\begin{theorem}\label{th:grid}
Let $n\ge3$. If a null set $\mathcal E$ of shapes is definable on the atlas of Lemma~\ref{lem:atlas} in an o-minimal expansion of the real field, then
\[
              \Pr\{L_H\in\mathcal E\}\ll_{n,\mathcal E}
                          \frac{\log(2H)}{H}.
\]
In particular each of the three probability conclusions of Corollary~\ref{cor:integer} holds with this failure bound for the lists specified there. It holds also for the fixed-volume conclusions of Theorem~\ref{th:sequence}, for any \emph{fixed finite} collection of its sublists, and for the successful lists in Theorems~\ref{th:even} and~\ref{th:initial}.
\end{theorem}

We count grid points one determinant scale at a time, which accounts for the logarithm. Within a scale we group frames by column lengths. When the lengths differ widely, two angular constraints keep the sum over these groups bounded.

\subsection{Frames at the original scale}
Write $B=B_H/H$, $\delta=|\det B|$ and $M=n^2$. Among all grid points, including singular matrices, the proportion with $\delta<1/H$ is $O_n(H^{-1})$. First bound the volume of $|\det B|\le t$ in a bounded cube by $O_n(t)$. Factor the absolute determinant into successive distances of columns from earlier spans. Distance to a fixed codimension-$j$ subspace has sublevel volume $O_n(s^j)$ at $s\le1$. Thus the first $n-1$ reciprocal distances have bounded conditional means. Integrating the last slab estimate gives the volume bound. Thicken grid points by disjoint cubes of side $1/H$ and use the bounded derivative of the determinant.

For $\delta\ge1/H$ take independent Voronoi-relevant columns $v_i$ in order of increasing length, always taking a shortest one outside the preceding span. Write
\[
 D=[v_1,\ldots,v_n]=BU,\qquad l_i=\norm{v_i},\qquad A=U^{-1}.
\]
At each step $l_i$ is the minimum length among \emph{all} lattice vectors outside that span. Indeed, any nonzero nonrelevant vector $w$ splits into two strictly shorter vectors. The midpoint criterion gives $z\ne0,w$ with $\norm{w-2z}\le\norm{w}$, so $\norm{z}^2+\norm{w-z}^2\le\norm w^2$. At least one summand remains outside. In particular $l_i\ll_n1$ by the input basis, and comparison with $v_j\pm v_i$ gives
\[
                   |v_i^Tv_j|\le l_i^2/2 \qquad (i<j).
\]
In an orthonormal basis adapted to the successive spans, divide coordinate $i$ by $l_i$. A lattice vector with last nonzero coordinate $j$ has length at least $l_j$. Since $l_i\le l_j$ for $i\le j$, its transformed length is at least one. Packing disjoint half-unit balls gives
\[
              \delta\le |\det D|\le \prod_i l_i\ll_n\delta .
\]
In particular $U$ is integral of bounded nonzero determinant. The normalized columns $v_i/l_i$ constitute a matrix with bounded inverse, hence row $i$ of $A=D^{-1}B$ has length $O_n(1/l_i)$.

Use dyadic numbers $\rho_i/2<l_i\le\rho_i$, with $\rho_1\le\cdots\le\rho_n$, and put $\Delta=\prod_i\rho_i\asymp_n\delta$. The number of possible $A$ at these scales is
\[
                              O_n(\Delta^{1-n}).
\]
These matrices have entries with bounded denominators and $|\det A|\asymp_n1$. The sets $A\mathcal B$ are disjoint for a sufficiently small fixed neighborhood $\mathcal B$ of the identity. Indeed, an intersection would put $A^{-1}A'$ close to the identity. Its denominators are uniformly bounded since $A^{-1}=U$ is integral, so it must be the identity.

Each set has volume bounded below. The union has row lengths $O_n(1/\rho_i)$ and bounded absolute determinant. Scaling row $i$ by $\rho_i$ places the union in a bounded box with determinant $O_n(\Delta)$ and multiplies its volume by $\Delta^n$. The determinant slab bound gives the count.

\subsection{Uniformly bounded fibers along coordinate lines}
A fixed enlargement of the atlas accommodates these frames. Any $n$ relevant columns have absolute determinant at most $2^n n!\,\delta$ by Proposition~\ref{prop:finite}. Cramer's rule bounds each relevant vector's $D$-coordinates by $2^n n!$. As in Lemma~\ref{lem:atlas}, the group $D^{-1}B\Z^n$ has finitely many possibilities. Enlarge the coordinate box accordingly and apply the same volume and incidence tests. The determinant bound again reduces comparison with an original frame to finitely many rational congruences. Membership in $\mathcal E$ remains definable.

For fixed $U$ and group type the pullback of this exceptional set to $B$ uses
\[
                     \delta^{-2/n} U^T B^T B U.
\]
The pullback is null by smooth decomposition into scale, orthogonal part and normalized Gram matrix, followed by invertible congruence. For each of the finitely many index types, the pullbacks form a definable family with parameter $U$. Cylindrical decomposition with parameters first partitions each null fiber into a uniformly bounded number of cells. Each cell has dimension below $M$, so at least one matrix coordinate is a function of its predecessors. Deleting that coordinate projects the cell injectively and reduces the grid count by one dimension.

\subsection{Two near-orthogonality constraints and a grid projection}
Put $X=D\operatorname{diag}(\rho_i^{-1})$, with columns $x_i$. These matrices and their inverses are bounded. Write
\[
 s_0=(\rho_1/\rho_n)^{1/2},\qquad
 B=\mathcal T(X)= X\operatorname{diag}(\rho_i)A .
\]
The angular inequalities give $|x_i^Tx_j|\le \rho_i/(2\rho_j)$ for $i<j$. We want two small inner products sharing one column. Besides $(1,n)$ use $(1,2)$ if $\rho_2\ge\sqrt{\rho_1\rho_n}$, and $(2,n)$ otherwise. Both inner products are $O(s_0)$. The pairs share exactly one index since $n\ge3$.

The possible $X$ lie in $O_n(s_0^{2-M})$ balls of radius $O_n(s_0)$. Thicken the bounded set by a small constant times $s_0$. The common column retains a positive lower length bound. Fixing it confines the other two columns to independent slabs of width $O_n(s_0)$. Thus the thickened volume is $O_n(s_0^2)$. A maximal separated set gives the cover.

The linear map $\mathcal T$ has absolute determinant $\asymp_n\Delta^n$ on matrix space. Its largest singular value is bounded by the row estimates on $A$. Its smallest singular value is $\gg_n\Delta$, since the underlying right multiplication matrix has determinant of order $\Delta$ and bounded norm. Suppose first that $s_0\ge 1/(H\Delta)$. The image of each covering ball projects, after dropping any one entry, to a set of $(M-1)$-volume
\[
                         O_n(s_0^{M-1}\Delta^{n-1})
\]
even after thickening by $O_n(1/H)$. Indeed the smallest semiaxis before projection is $\gg_n s_0\Delta$, and the product of the largest $M-1$ semiaxes gives the displayed bound. Thickening increases it by at most a constant factor. Count the projected grid points with disjoint $(M-1)$-cubes of side $1/H$ and use the preceding bounded-fiber decomposition. Summing the balls, then the $O_n(\Delta^{1-n})$ frames, and dividing by the grid size gives
\[
                         O_{n,\mathcal E}(H^{-1}s_0)
\]
for the current length scales. For each dyadic $\Delta$, summing $s_0$ over all these scales costs only a constant. Indeed if $\rho_n/\rho_1=2^k$, the integer offsets from the smallest exponent have at most $(k+1)^n$ choices, and the product determines the smallest exponent once the offsets are fixed. Now sum $(k+1)^n2^{-k/2}$.

\subsection{Very unequal lengths}
If $s_0<1/(H\Delta)$, the preceding projection estimate loses precision at the grid scale. Instead, a single short vector lets us count \emph{all} length choices for the given $\Delta$ at once. We have
\[
 l_1^n\le\rho_1^n\le\Delta\,\rho_1/\rho_n
        \le (H^2\Delta)^{-1}=T^n .
\]
Consequently some nonzero $z\in\Z^n$ satisfies $\norm{Bz}\le T$ and $\norm z\ll_n T/\Delta$ by the adjugate bound for $B^{-1}$. For fixed $z$, expose each grid row apart from a coordinate of maximum $|z_i|$. The probability of the required slab for that row is
\[
 O_n(T/\norm z+1/H)=O_n(T/\norm z)
\]
since $\Delta\ge\delta\ge1/H$. Row independence and a sum over $z$ give a bound
$O_n(T^n\log(2H))$ on the proportion, since $T/\Delta\ll_n H$.
Summing $1/(H^2\Delta)$ over dyadic $\Delta\ge 1/H$ gives $O(1/H)$.
There are $O_n(\log(2H))$ scales for the previous case. Conditioning on nonsingularity now proves the first assertion of Theorem~\ref{th:grid}.

\subsection{Application to the moment maps}
We verify definability of the exceptional sets. For failure of uniqueness among all real shapes, use Lemma~\ref{lem:power}, frame comparison and projection. For the square map with $d$ measurements we construct a definable subset of the regular-fiber locus. Discard lower-dimensional atlas pieces, singular shapes and points of deficient rank on open pieces. The finite frame comparison detects stabilizers larger than $\{\pm I\}$, and limits define derivatives on each open piece.

The discarded points have null image by the constant-rank argument of Proposition~\ref{prop:dichotomy} or, for lower-dimensional pieces, local Lipschitz continuity. A regular source may share data with a discarded point, so exclude those values too. Their full-rank preimages form a null set by local invertibility. Every remaining fiber is regular with finite even cardinality.

For arbitrary fixed lists of length at most $d$, also retain the open regions where the rank at the source is locally constant and below $d$. Their fibers have positive dimension. These regions are definable, and their union with the retained full-rank set is conull by Lemma~\ref{lem:rank} and Proposition~\ref{prop:dichotomy}. For successful square lists the lower-rank regions are empty. For successful longer lists, discarding the definable null sets where uniqueness or full rank fails gives local stability. Every shape has finitely many representatives in the atlas. The lower-dimensional pieces and their equivalent representatives are null. This proves the applications in Theorem~\ref{th:grid}.
\section{Which pairs of even orders determine a planar lattice?}\label{sec:classification}

Which pairs of moments determine a planar lattice of unit area? The threshold depends on the logarithmic derivative $\kappa_t=A_t''(v_*)/A_t'(v_*)$ of $A_t'$ from Section~\ref{sec:moreplane}, evaluated at the regular hexagon $v_1=v_2=v_3=v_*=3/4$.

\begin{extension}[Planar classification]\label{th:class}
There is a unique $\tau\in(12,13)$ with $\kappa_\tau=8$. Fix $f>0$. The orders $(2f,2g)$ determine every planar shape of unit area for \emph{every} $g>f$ if and only if $f\le\tau$. If $f>\tau$, injectivity fails for all sufficiently large $g$.

For positive integers $f<g$, injectivity holds exactly when $g\le g_{\max}$ in the table. A dash means that no $g>f$ works.
\[
\begin{array}{c|cccccccccc}
 f&1\text{--}12&13&14&15&16&17&18&19&20&\ge21\\ \hline
 g_{\max}&\infty&63&41&33&29&27&25&23&22&\text{---}
\end{array}
\]
\end{extension}

\subsection{Reduction to one-dimensional comparisons}
Fix an interior shape, so $0<v_1<v_2<v_3<1$, and set
\[
 D_{ij}(t)=A_t(v_j)-A_t(v_i),\qquad R_t=D_{23}(t)/D_{12}(t).
\]
The determinant in \eqref{eq:planeorientation} has the sign of $R_g-R_f$. If it is positive throughout the interior, the connected level sets of Section~\ref{sec:moreplane} give global injectivity. Their connectedness requires only $f>0$. A single negative value rules out injectivity, since the limiting sign at the cusp is positive for every $0<f<g$ and injectivity forces a constant direction of monotonicity.

For $0\le y\le1$ let $F_i(y)=\sqrt{(y-v_i)_+/(1-v_i)}$. Integration by parts gives
\[
 D_{ij}(t)=t\int_0^1 y^{t-1}(F_i-F_j)\dd y .
\]
Thus $R_t$ is a weighted average of $R(y)=(F_2-F_3)/(F_1-F_2)$ on $(v_1,1)$. This function vanishes up to $v_2$, then increases strictly up to $v_3$ because $F_2/F_1$ increases. For $y>v_3$ rationalization gives
\[
 R(y)=R_\infty\frac{F_1+F_2}{F_2+F_3},\qquad
 R_\infty=\frac{(v_3-v_2)(1-v_1)}{(v_2-v_1)(1-v_3)} .
\]
Since $F_1/F_2$ decreases and $F_3/F_2$ increases, $R(y)$ decreases strictly to $R_\infty$ on this last interval. Comparing any initial interval with a fixed subinterval closer to $1$ shows that the weights concentrate at $1$ as $t\to\infty$. Hence $R_t\to R_\infty$.

If $R_f\le R_\infty$, then $R(y)-R_f$ changes sign just once, from negative to positive. Multiplying the weight by $y^{g-f}$ therefore gives $R_g>R_f$ for every $g>f$ and the reverse strict inequality for $0<g<f$. More generally,
\begin{equation}\label{eq:unimodal}
 t_1<t_2<t_3\quad\Longrightarrow\quad R_{t_2}>\min(R_{t_1},R_{t_3}) .
\end{equation}
It remains to treat $R_{t_2}>R_\infty$. In this case $R(y)-R_{t_2}$ has two crossings and sign pattern $-,+,-$. Choose $\alpha,\beta>0$ so that
$\alpha y^{t_1-t_2}+\beta y^{t_3-t_2}-1$
vanishes at both crossings. Solving the two equations gives positive coefficients because one power decreases and the other increases. Strict convexity in $\log y$ gives the opposite sign pattern. Integration against $y^{t_2-1}(F_1-F_2)$ gives a strictly negative sum of positive multiples of $R_{t_i}-R_{t_2}$ for $i=1,3$, proving \eqref{eq:unimodal}.

\subsection{The sharp real threshold}
Put $H_t(v)=(1-v)A_t(v)$. In divided-difference notation,
\[
 (v_3-v_1)[v_1,v_2,v_3]H_t
 =\frac{(1-v_3)D_{23}(t)}{v_3-v_2}
  -\frac{(1-v_1)D_{12}(t)}{v_2-v_1}.
\]
The right side has the sign of $R_t-R_\infty$. By the one-crossing argument, injectivity for all $f\le\tau$ follows once we prove $R_\tau<R_\infty$ at every interior shape. We first locate $\tau$. The main step is then to control a divided difference throughout the chamber using concavity and an inequality for the three nodes.

For $k_t(y)=(1-y)^2 y^{t-1}$, differentiating under the integral and changing variables to $y=v+(1-v)z^2$ gives
\[
 J_t(v):=\frac{2(1-v)^{3/2}}{t}H_t''(v)
          =\int_v^1 k_t'(y)(y-v)^{-1/2}\dd y .
\]
For $s,t>0$ subtraction and integration by parts give
\[
 J_t(v)-v^{t-s}J_s(v)=\frac12\int_v^1
       \frac{k_s(y)(y^{t-s}-v^{t-s})}{(y-v)^{3/2}}\dd y .
\]
The boundary term at $v$ vanishes because the numerator has a first-order zero. The sign is that of $t-s$. At $v_*$ the sign of $J_t$ is that of $\kappa_t-8$. The exact polynomial test below gives $\kappa_{12}<8<\kappa_{13}$. Hence $\tau$ exists and is unique. For $f>\tau$, $H_f''$ is positive near $v_*$. Thus at interior shapes sufficiently close to the hexagon, $R_f>R_\infty$. Since $R_g\to R_\infty$, all sufficiently large $g$ fail.

A direct rational computation gives
\[
               12.0834389815<\tau<12.0834389816 .
\]
At each rational endpoint test the sign of $(t-1)I(2,t-2)-8I(1,t-1)$, where
$I(k,p)=\int_0^1 (1-z^2)^k(1-(1-z^2)/4)^p\dd z$.
The degree-$30$ binomial truncation gives negative and positive signs, respectively. Both persist with an error of $4/3$ times the magnitude of the first omitted integrated term, since successive absolute term ratios are at most $1/4$ in each tail. See \texttt{planar\_certificates.py} for the exact rational tests.

\paragraph{Concavity in the eleventh power.}
Write $H=H_\tau$. The function $w\mapsto H''(w^{1/11})$ is strictly concave on $(0,1)$. Indeed its second derivative has the sign of $D(v)=vH^{(4)}(v)-10H^{(3)}(v)$ for $w=v^{11}$. We have $D^{(10)}(v)=vH^{(14)}(v)<0$. To see this, the integrand of $H^{(14)}$ is
\[
 \tau(\tau-1)\cdots(\tau-12)(1-z^2)^{13}Y^{\tau-14}
        \bigl((\tau-13)-(\tau+1)Y\bigr),\quad Y=v+(1-v)z^2 .
\]
For $0\le j\le12$ the derivatives at zero satisfy
\[
 a_j=\frac{A_\tau^{(j)}(0)}{j!}
   =\tfrac12\binom{\tau}{j}\mathrm{B}(\tau-j+\tfrac12,j+1),\qquad
 \frac{a_j}{a_{j-1}}=\frac{\tau-j+1}{\tau-j+1/2}>1\quad(j\ge1),
\]
where $\mathrm B$ is the beta integral. Thus $H^{(j)}(0)>0$ for $1\le j\le12$. Also $vH^{(13)}(v)\to0$, since its potentially singular derivative before multiplication by $v$ is bounded by a constant times
$1+\int_0^1(v+z^2)^{\tau-13}\dd z=O(1+|\log v|+v^{\tau-25/2})$.
Hence $D^{(j)}(0)=(j-10)H^{(j+3)}(0)<0$ for $0\le j\le9$. Successive integration proves $D<0$. Since $H''(0)>0$ and $H''(v_*)=0$, the concave function is strictly decreasing beyond $v_*^{11}$.

\paragraph{An inequality for the three nodes.}
To use this concavity we express the divided difference as an average. Let $X$ be a convex combination of the three $v_i$ with weights uniform on the two-simplex. Two applications of the fundamental theorem of calculus in barycentric coordinates give
$[v_1,v_2,v_3]H=\mathbb E[H''(X)]/2$.
For the complete homogeneous polynomial $h_j(u,v,w)=\sum_{i+k+\ell=j}u^iv^kw^\ell$, simplex integration gives
\begin{equation}\label{eq:eleven}
 \mathbb E X^{11}=\frac{h_{11}(v_1,v_2,v_3)}{78}\ \ge\ (3/4)^{11}.
\end{equation}
To prove the inequality, write $\theta_i=\arctan h_i$ with the $h_i$ of Section~\ref{sec:moreplane}. Then $\theta_1\ge\theta_2\ge\theta_3$, the unit-area constraint gives their sum as $\pi/2$, and $v_i=\cos^2\theta_i$. Put $s=\sin\theta_3$, $x=\cos(\theta_1-\theta_2)$ and $c=v_3=1-s^2$. Then
\[
 v_1+v_2=1+sx,\qquad v_1v_2=(s+x)^2/4,\qquad
  \sin(3\theta_3)\le x\le1 .
\]
For fixed $s$ differentiate the generating function
$\prod_i(1-v_i t)^{-1}$.
With $W=(v_1,v_1,v_2,v_2,c)$ and the same complete homogeneous notation for five variables this gives
\[
 \partial_x h_{11}(v_1,v_2,c)=s h_{10}(W)-\tfrac12(s+x)h_9(W)\le0 .
\]
Indeed $10h_{10}(W)\le14c h_9(W)$, by removing a variable from each degree-ten monomial with its exponent as multiplicity and using $\max W_i=c$. Also $(s+x)/2\ge 2sc$ by the triple-angle identity. The minimum is thus attained at $x=1$. There $v_1=v_2=1-r/4$ and $c=r(1-r/4)$ with $r=2(1-s)\in[1,2]$. It remains to minimize
\[
       (1-r/4)^{11}\sum_{k=0}^{11}(12-k)r^k.
\]
Its derivative has the sign of $\sum_{k=0}^{11}(-3k^2+39k-88)r^k$. The coefficients change sign twice. The polynomial vanishes at $1$ with derivative $858$. Descartes' rule allows at most one further positive root, so the minimum on $[1,2]$ is at an endpoint. The endpoint values $78(3/4)^{11}$ and $8178/2^{11}$, in increasing order, prove \eqref{eq:eleven}.

For an independent integer check and for the tests below, rescale the conorms to $p=1$, $q=1+y$, $r=1+y+x$ with $x,y\ge0$. Use the following local notation for the rest of this section.
\[
 a=p+q,\quad b=p+r,\quad c=q+r,\quad K=pq+pr+qr,\quad D=abc .
\]
Then $(v_1,v_2,v_3)=(K/D)(a,b,c)$ by undoing the normalization. The polynomial
\[
 (4K)^{11}h_{11}(a,b,c)-78(3D)^{11}
\]
has 526 positive coefficients and no negative ones. For an integer check, initialize $h_0=1$, $h_1=\cdots=h_{11}=0$. For each $u=a,b,c$ in turn, replace $h_i$ by $h_i+u h_{i-1}$ for $i=1,\dots,11$ in ascending order. Multiply by $(4K)^{11}$ and subtract the indicated term. The script \texttt{planar\_certificates.py} implements this calculation.

Since the nodes are distinct, $X^{11}$ is nonconstant. Strict Jensen's inequality for $w\mapsto H''(w^{1/11})$, followed by \eqref{eq:eleven} and monotonicity beyond $v_*^{11}$, gives
$\mathbb E H''(X)<0$. Thus $R_\tau<R_\infty$. The one-crossing comparison yields $R_f<R_\tau$ for $f<\tau$ and then $R_g>R_f$ for all $0<f\le\tau$, $g>f$. This proves the real threshold.

\subsection{Exact boundary tests for integer orders}
For integer $m$, expanding $(z^2+v(1-z^2))^m$ and integrating termwise shows that $A_m(v)$ is a positive constant times
$\sum_{j=0}^m\binom{2j}j(4v)^{m-j}$.
In particular, with $c_i=\binom{2(m-i)}{m-i}3^i$,
\[
 \kappa_m=\frac{4\sum_i i(i-1)c_i}{3\sum_i i c_i}.
\]
For each finite entry $g$ in the table of Theorem~\ref{th:class}, the formula gives $\kappa_f>\kappa_{g+1}$. It also gives $\kappa_{21}>\kappa_{22}$. The second derivative of $A_{g+1}$ as a function of $A_f$ thus gives negative orientation at interior shapes near the hexagon. By \eqref{eq:unimodal}, once $R_f>R_{g+1}$, every larger partner also fails at that shape. In particular the drop from $21$ to $22$ forces strict decrease from $22$ onward.

It remains to prove positivity for the eight boundary pairs. Put
\[
 S_m(w)=\sum_{j=0}^m\binom{2j}j D^j(4Kw)^{m-j},\quad
 L_m=[a,b]S_m,\qquad T_m=[a,b,c]S_m .
\]
Column elimination in \eqref{eq:planeorientation} gives the sign of $L_fT_g-T_fL_g$, since the Vandermonde factor and both normalization factors are positive. Start from $S_0(a)=1$, $L_0=T_0=0$ and use the simultaneous updates
\begin{align*}
 S_m(a)&=4Ka S_{m-1}(a)+\binom{2m}m D^m,\\
 L_m&=4K(bL_{m-1}+S_{m-1}(a)),&
 T_m&=4K(cT_{m-1}+L_{m-1}).
\end{align*}
The last two follow by taking divided differences of multiplication by $w$. The exact coefficient checks in the two variables $x,y$ are
\[
\begin{array}{c|rrrrrrrr}
 f&13&14&15&16&17&18&19&20\\ \hline
 g&63&41&33&29&27&25&23&22\\
 \#\text{ positive}&22725&11826&8977&7876&7525&7182&6847&6847\\
 \#\text{ negative}&0&0&0&0&0&0&0&0
\end{array}
\]
Each column has positive constant coefficient. To verify the table the script multiplies nonnegative polynomials by packing $x^iy^j$ into slot $i+Wj$ with $W$ exceeding both product degrees in $x$. The radix exceeds both products of coefficient sums, preventing carries. Trapping rounding and unpacking before subtraction gives an integer certificate for each boundary pair. By \eqref{eq:unimodal} all intervening partners also give positive orientation, proving Theorem~\ref{th:class}.

\section{Consecutive orders and the body-centered cubic lattice}\label{sec:jets}

Write $P_k=(\mu_2,\mu_4,\ldots,\mu_{2k})$. At any prescribed covolume these data differ from the unit-volume convention by known factors.

\begin{extension}[Consecutive initial powers in dimension three]\label{th:initial}
Let $b=5$ for fixed covolume and $b=6$ for variable covolume. Almost everywhere, $P_b$ has a finite regular fiber of positive even cardinality. For every sufficiently large integer $j$, $(P_b,\mu_{2j})$ identifies almost every lattice among all competitors and has a locally Lipschitz inverse there. At fixed volume the exceptional probability for normalized integer bases is $O_j(\log(2H)/H)$.
\end{extension}

\begin{extension}[Sharp stability at the body-centered cubic lattice]\label{th:bcc}
Fix a marked Gram matrix of a body-centered cubic lattice. In a sufficiently small bounded neighborhood of this matrix, $P_8$ at fixed volume and $P_9$ at variable volume determine the lattice up to isometry. In either case any two Gram matrices in the neighborhood, subject to the stated volume condition, satisfy
\[
 \min_{U\in\GL_3(\Z)}\norm{Q'-U^TQU}_{\mathrm F}
 \le C \norm{P_k(Q')-P_k(Q)}^{1/4},\qquad k=8\text{ or }9\text{ respectively}.
\]
No finite fixed list of positive real powers permits a larger exponent on a neighborhood, even at fixed volume.
\end{extension}

The same Taylor coefficients at the body-centered cubic lattice serve two purposes. For Theorem~\ref{th:initial}, analyticity reduces generic rank to full rank at one point. For Theorem~\ref{th:bcc}, we invert the moment map in invariant coordinates and bound the change in the lattice in terms of the change in those coordinates.

\subsection{Coordinates and invariants}
Normalize the positive edge weights of the complete graph in Section~\ref{sec:allthree} to have mean one. For $\{i,j,k\}=\{1,2,3\}$ write
\[
 p_{0i}=1+x_i+y_i,\qquad p_{jk}=1+x_i-y_i,\qquad \sum_i x_i=0 .
\]
The Gram matrix $Q$ of $b_1,b_2,b_3$ has determinant $\Delta$. At zero its diagonal entries are $3$, the off-diagonal entries are $-1$, and $\Delta=16$. For example take the three vectors $(1,1,1),(1,-1,-1),(-1,1,-1)$. They generate the body-centered cubic lattice at this scale. Use
$\lambda(16/\Delta)^{1/3} Q$
as the actual Gram matrix. Fixing $\lambda=1$ fixes covolume $4$, equivalent by dilation to any prescribed volume.

In the positive chamber the pair-cut line is the unique zero-weight line in \eqref{eq:fano}. Thus two descriptions of the same isometry class differ only by a permutation of the four superbase indices. On $x,y$ they permute the three slots simultaneously and change an even number of signs in $y$. Permutations fixing $0$ give all slot permutations, and the three double transpositions give the three two-sign changes.

Near zero, the minimum Gram distance in Theorem~\ref{th:bcc} is comparable to the minimum sup norm distance in these coordinates, including $\lambda$, modulo this group. The coordinate map and inverse are smooth. Only finitely many integral congruences give bounded distance in a compact neighborhood. After shrinking, only the center's stabilizer can minimize. It permutes the four singleton classes, whose shortest representatives are precisely the superbase vectors up to sign. Uniqueness of the sum relation forces a common sign.

Put $z_i=y_i^2$. The following eight polynomials generate the invariant ring on the centered subspace.
\begin{align*}
 A&=\sum x_i^2,& B&=\sum z_i,& C&=\sum x_i^3,& D&=\sum x_i z_i,\\
 E&=y_1y_2y_3,& F&=\sum x_i^2 z_i,& G&=\sum z_i^2,& H&=\sum x_i z_i^2 .
\end{align*}
By sign invariance the three $y$-exponents in each monomial have the same parity. Remove a possible factor $E$. The remaining simultaneous permutation invariants are generated by $\sum x_i^a z_i^b$ for $1\le a+b\le3$. Expanding products of power sums and inducting on the number of distinct indices gives every symmetrized monomial. For higher power sums apply Newton's identities to the entries $t x_i+u z_i$ and compare coefficients in $t,u$. Finally $\sum z_i^3$ follows from $B,G$ and $\prod z_i=E^2$. This is the characteristic-zero multisymmetric argument, cf.~\cite{Vaccarino}. The invariants separate orbits since the product of squared distances to an orbit's points is invariant and vanishes exactly there.

\subsection{A rational computation of the Taylor coefficients}
For the unscaled weights write $I_{k,j}=\int_F\norm{x}^{2j}\dd x/j!$ on a $k$-face $F$, using counting measure at a vertex. With the projection notation of Lemma~\ref{lem:volume}, the divergence of $(x-a_F)\norm{x}^{2j}/j!$ within the face gives
\[
 (k+2j)I_{k,j}=2h_F I_{k,j-1}+\sum_{G\prec F}\delta_{FG}I_{k-1,j}(G),
\]
where negative subscripts give zero and $G\prec F$ runs over the facets of $F$. The left side and the first term on the right refer to the same face.

For positive weights the zonotope of Lemma~\ref{lem:cuts} has $24$ vertices indexed by strict orders of the four labels. A generic support functional orders the dual vectors by decreasing evaluation. Each difference's sign selects an endpoint of a nonzero segment. Exactly the cuts at initial segments are tight. The three proper nonempty initial segments give independent active normals whose six orderings give the six flags at the vertex. For cuts $S,T$ the Gram entries of the normals are
\[
 M_{ST}=\sum_{i<j} p_{ij}
  (\mathbf1_S(i)-\mathbf1_S(j))(\mathbf1_T(i)-\mathbf1_T(j)).
\]
The three normals form a unimodular basis, as one sees by taking successive differences of the nested cut sums. In the chosen flag order factor $M=L\diag(d_i)L^T$ with $L$ unit lower triangular and put
\[
 c=L^{-1}(M_{11}/2,M_{22}/2,M_{33}/2)^T,\qquad
 h_i=\sum_{\ell=1}^i c_\ell^2/d_\ell .
\]
Orthogonalizing the three equations shows that the successive signed offsets are $c_i/\sqrt{d_i}$ and $h_i$ are the squared projection lengths. Their offset product is $c_1c_2c_3/\sqrt\Delta$.

Factoring out the offsets in the face recurrence gives the following recursion for each flag.
\[
 v_j=h_3^j/j!,\qquad
 w_j=\frac{v_j+2h_2w_{j-1}}{1+2j},\qquad
 u_j=\frac{w_j+2h_1u_{j-1}}{2+2j}.
\]
At $\lambda=1$ the probability moment is therefore
\begin{equation}\label{eq:jetformula}
 \mu_{2j}=j!(\Delta/16)^{-j/3}
       \frac{\sum_{\rm flags}c_1c_2c_3u_j}{(3+2j)\Delta}.
\end{equation}
Scale contributes a factor $\lambda^j$. To see that the moments are analytic in the eight invariants near zero, observe that the rational denominators are nonzero there. Multiplying their group translates gives a common invariant denominator, hence an invariant numerator. Express both polynomials and $\Delta$ in the generators and take the analytic branch of the power near $16$.

The script \texttt{bcc\_certificate.py} carries out the following exact calculation. Work in $\mathbb F_{1000003}[t]/(t^6)$ and set $(x_1,x_2,y_1,y_2,y_3)$ equal to $t$ times each row below, with $x_3=-x_1-x_2$.
\[
\begin{pmatrix}
10&-9&3&6&4\\-5&-9&-5&-1&6\\1&-1&-4&-6&7\\5&-10&9&4&1\\
2&1&3&9&1\\7&-3&2&-9&8\\-9&9&-7&7&2\\9&8&-1&1&-10
\end{pmatrix}.
\]
Evaluate \eqref{eq:jetformula} for $1\le j\le9$, using the equal contributions of opposite vertices. For a series $a$ with constant term one, compute $b=a^{-j/3}$ from $3ab'=-ja'b$ and $b_0=1$. Every divisor has invertible constant term. The table lists the monomials in the order used for each homogeneous degree.
\[
\begin{array}{c|l|c}
\text{degree}&\text{monomials}&\text{evaluation rank}\\\hline
2&A,B&2\\
3&C,D,E&3\\
4&F,G,A^2,AB,B^2&5\\
5&H,AC,AD,AE,BC,BD,BE&7
\end{array}
\]
Each list spans its homogeneous component by generation, and full rank modulo the prime proves independence in characteristic zero. Thus the eight linear coefficients are unique even in degrees containing products of generators. Solve using the evaluation matrices with rows in generator order and columns in increasing moment order starting at $2$. The optional scale row comes last with entries $j\mu_{2j}(0)$ at $\lambda=1$. The leading square determinants reduce to
\[
\begin{array}{c|c|r}
\text{generator rows}&\text{scale row}&\text{determinant modulo }1000003\\\hline
 A,\ldots,E&\text{no}&306853\\
 A,\ldots,E&\text{yes}&437931\\
 A,\ldots,H&\text{no}&917030\\
 A,\ldots,H&\text{yes}&705075
\end{array}
\]
All four residues are nonzero, proving that the corresponding rational determinants are nonzero.

As an independent check, \texttt{bcc\_independent\_review.py} integrates directly over the $144$ flag simplices. Coning successively from the projections onto the nested affine hulls gives orthogonal increments of squared lengths $\gamma_i=c_i^2/d_i$. In the coordinates along these increments the simplex has $0<s_3<s_2<s_1<1$, and the signed Jacobian divided by the unscaled cell volume is $c_1c_2c_3/\Delta$. Expanding and integrating first in $s_3$, then in $s_2$ and $s_1$, gives
\[
 \int_{0<s_3<s_2<s_1<1}\!\!\!
 \Big(\sum_{i=1}^3\gamma_i s_i^2\Big)^j\dd s_3\dd s_2\dd s_1
 =\sum_{a+b+c=j}
 \frac{\binom{j}{a,b,c}\gamma_1^a\gamma_2^b\gamma_3^c}
 {(2j+3)(2b+2c+2)(2c+1)} .
\]
Weighting by the normalized Jacobians, summing over flags and multiplying by $(\Delta/16)^{-j/3}$ at $\lambda=1$ reproduces all four residues using nine other integer directions.

\subsection{Global generic rank}
\begin{proof}[Proof of Theorem~\ref{th:initial}]
The differentials of the first five generators are generically independent. The pair $A,C$ has independent derivatives on the centered plane when the $x_i$ are distinct. With $x=(-1,0,1)$ and $y=(1,2,3)$ the $y$-derivatives of $B,D,E$ are independent. In the exterior product of the first five moment differentials the lowest possible nonzero homogeneous part is therefore the first determinant above times
$\dd A\wedge\dd B\wedge\dd C\wedge\dd D\wedge\dd E$.
A nonzero term in the exterior product needs five distinct generator differentials. The five smallest degrees are $2,2,3,3,3$, and nonconstant terms in the coefficients only raise the degree. At variable volume we also expand along $\dd\lambda$ at $\lambda=1$ and use the second determinant.

Thus the differential has full rank at some positive weights and, by analyticity, almost everywhere in the connected positive chamber. Its boundary has smaller dimension. Since superbases cover all shapes and scaling preserves rank, the regularity and parity arguments of Sections~\ref{sec:parity} and~\ref{sec:scale} apply.

To choose the last power, use the semialgebraic atlas, adjoining scale if needed. Restrict the first lattice to the conull set where the entire $P_b$ fiber is finite. This set is semialgebraic by the fiber dimension test and finiteness of representation. Hence pairs with equal prefixes and different laws form a set of dimension at most $b$ by finiteness of fibers. Partition it into connected analytic pieces compatible with the moment formulas.

By Proposition~\ref{prop:bound}, a witness pair on each top-dimensional piece disagrees at all but finitely many orders. For every sufficiently large $j$ the new equality therefore cuts each such piece down in dimension. The remaining pairs project onto a null set. Equal-law competitors are already negligible. Local inversion follows as in Theorems~\ref{th:main} and~\ref{th:scale}. At fixed volume Theorem~\ref{th:grid} bounds the exceptional probability.
\end{proof}

At known volume a finite test selects a sixth order after $2,4,6,8,10$. Generic rank alone leaves open whether $12$ works.

\subsection{A sharp orbit estimate}

\begin{lemma}\label{lem:orbit}
On bounded sets of the centered variables $(x,y)$, the distance between two orbits under simultaneous permutations and even sign changes of $y$ is at most a constant times the fourth root of the maximum difference of $A,\ldots,H$.
\end{lemma}
\begin{proof}
Suppose the estimate fails. Take a sequence of pairs, using primes for the second member, with sup norm orbit distance $\delta>0$ and maximum invariant difference $\epsilon=o(\delta^4)$. Compactness and separation give $\delta\to0$ along a subsequence. Comparing polynomial roots first matches the $x$ and $y$ triples separately. To contradict the definition of the orbit distance we must attain error $o(\delta)$ in both matches with a single permutation and the allowed signs.

Bounded monic degree-$m$ polynomials whose coefficients differ by at most $\epsilon$ admit a matching of complex roots within $O(\epsilon^{1/m})$. Take the union of disks of radius $C\epsilon^{1/m}$ about the first roots. On its boundary the first polynomial dominates the difference for large $C$, so each component has the same root count by Rouch\'e's theorem. Each has diameter at most $2mC\epsilon^{1/m}$. For real roots sorted matching does at least as well.

The cubic for $x$ has coefficients determined polynomially by $A,C$. For $y$ take the four linear forms $\pm y_1\pm y_2\pm y_3$ with sign product $+1$. The polynomial with these roots is
\[
 T^4-2BT^2-8ET+2G-B^2 .
\]
The group acts faithfully on these four forms and has order $24$, so it induces every permutation. The linear map to the forms is injective. Thus $x$ and $y$ match separately within $o(\delta)$, possibly by different permutations. In particular the sorted absolute values of $y$ match to this accuracy.

It suffices to find a common permutation matching $x$ and $|y|$ this closely. Indeed, if the sign products disagree, the separate signed matching forces some coordinate to have size $o(\delta)$. Reversing its sign corrects the parity within the error bound. A zero coordinate causes no problem.

Write
\[
 u_i=z_i-B/3,\quad a=\norm{x}_2,\quad b=\norm u_2,\quad Y=\max_i|y_i|.
\]
Here $b$ is local to this proof. If $a=o(\delta)$ we may use the matching for $y$. If $Y=o(\delta)$ or $b=o(\delta Y)$ we may use the matching for $x$, since in the latter case
$Y-\min_i|y_i|\le 2b/Y$ when $Y>0$. Accordingly, passing to subsequences, assume $a\gtrsim\delta$, $Y\gtrsim\delta$ and $b\gtrsim\delta Y\gtrsim\delta^2$. All constants below are uniform along this subsequence. Centered power sums such as $\sum x_i^2u_i$ and $\sum x_i u_i^2$ are polynomials in the given invariants, so their errors are $O(\epsilon)$.

\paragraph{Case $b\le a^2$.}
Scale both triples by the same denominators, $X=x/a$, $U=u/a^2$, and likewise for the primes. They are bounded since the squared norms before division differ by $O(\epsilon)$. Write $v=\delta/a$. The five quantities
\[
 \sum X_i^2,\quad\sum X_i^3,\quad\sum U_i^2,\quad
 \sum X_iU_i,\quad\sum X_i^2U_i
\]
differ by $O(\epsilon/a^4)=o(v^4)$, with constants depending only on the original bound. Denote this error bound by $e$.

We match one slot first. In a centered unit triple at least one gap between consecutive sorted entries exceeds an absolute positive constant. Relabel so that this gap separates $X_1$ from both other entries. The simple-root estimate then bounds the error in the corresponding root of the perturbed cubic by $O(e)$ uniformly. The interpolation formula
\[
 U_1=\frac{\sum_i(X_i-X_2)(X_i-X_3)U_i}{(X_1-X_2)(X_1-X_3)}
\]
has error $O(e)$ since the symmetric functions of $X_2,X_3$ are known to this accuracy and the denominator stays away from zero.

For the other two slots, the norms, inner product and isolated entries determine the outer product of $(X_2-X_3,U_2-U_3)$ with itself to within $O(e)$. The two difference vectors therefore agree up to sign within $O(\sqrt e)$. Indeed, choose the sign making their inner product nonnegative. Expanding the squared Frobenius distance of the outer products gives a lower bound of half the fourth power of the vector distance. Swapping the two slots implements this sign. Their sums are already fixed by centering and the isolated entries. Hence $x$ matches to $o(av^2)=o(\delta)$ and $z$ to $o(a^2v^2)+O(\epsilon)=o(\delta^2)$. Taking square roots finishes this case.

\paragraph{Case $b\ge a^2$.}
Now normalize $X=x/a$, $U=u/b$ using each triple's own norms. Set $v=\delta/a$ and $w=\delta^2/b$. Both are bounded. The relative errors in the norms are $O(\epsilon/a^2+\epsilon/b^2)=O(\epsilon/(a^2 b))$, since $b\ge a^2$ and $b$ is bounded. The latter bound also controls the differences of
\[
 d_0=\sum X_i U_i,\qquad f_0=\sum X_i^2 U_i .
\]
If $b\le a$ it holds also for $c_0=\sum X_i^3$, and if $b\ge a$ it holds for $h_0=\sum X_i U_i^2$. The identities
\[
 c_0+h_0=2d_0 f_0,\qquad \sum U_i^3+f_0=2d_0 h_0
\]
therefore give all these quantities with error $e=O(\epsilon/(a^2b))=o(v^2w)$. For the identities write $U=d_0X+\sqrt{1-d_0^2}\,V$ with $V$ a perpendicular centered unit vector. Then $X_i^2+V_i^2=2/3$ because they span the centered plane. Expand the first identity and interchange the two triples for the second.

First match by sorted $|y|$. Then the $U_i$ match within $o(1)$ by $b\gtrsim\delta Y$. Isolate an extreme $U_1$ as above, leaving the other two sorted in the same direction for both triples. Its cubic gives error $O(e)$ and the interpolation formula with $U,X$ interchanged gives $X_1$ within $O(e)$.

We must decide whether to swap the last two slots. Write $l=X_2-X_3$, $m=U_2-U_3$. As in the first case, the differences in $l^2$ and $lm$ are $O(e)$. Thus $||l|-|l'||=o(v)$, since $\sqrt e=o(v)$. If $l,l'$ have the same sign or both are $o(v)$, the current matching gives the desired $x$ error by $|a-a'|=O(\epsilon/a)$.

Otherwise pass to a subsequence on which the signs differ and both magnitudes are bounded below by a positive constant times $v$. Since $m,m'$ have the same weak sign, the two mixed products have opposite weak signs. Their difference therefore gives $|m|+|m'|=O(e/v)=o(w)$. The two remaining $z$ values within each triple differ by $o(\delta^2)$, so swapping them in one triple preserves the $o(\delta)$ accuracy for $|y|$ and aligns $x$ as well. All cases contradict the definition of $\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:bcc}]
The last two Taylor determinants give an invertible derivative in the eight ambient invariant variables, with $\lambda$ as a ninth when needed. We apply the inverse function theorem before restricting to the invariant image. The resulting Lipschitz bound on the invariants and scale holds in particular for pairs of lattices. Lemma~\ref{lem:orbit} and the coordinate comparison now give the stated exponent.

For sharpness, take $x=0$ and compare $y=t(1,0,0)$ with $y'=t(1/\sqrt2,1/\sqrt2,0)$ at $\lambda=1$. Their orbit distance is at least a positive multiple of $t$ for $t>0$. For every positive real power the moment is analytic here by the nondegenerate vertex construction in Lemma~\ref{lem:rank}. Its Taylor polynomials are invariant. All generators through degree three agree, so any finite fixed moment vector differs by $O(t^4)$. This rules out exponents above $1/4$.
\end{proof}
\tocgroupentry{Face data, orthogonal products and explicit moment lists}
\section{Recovering face data from the radial law}\label{sec:flags}

Koyama \cite{Koyama} relates the rank of a holonomic system for the Gaussian probability of a polyhedron to its number of nonempty faces. Varying the Gaussian scale alone gives a recurrence for face integrals. Iteration records the face order in a finite flag invariant even for coincident or rationally dependent levels.

For a saturated flag $V=F_0\supset F_1\supset\cdots\supset F_n$ ending at a vertex, let $\delta_i=\delta_{F_{i-1}F_i}$ and $d_i=h_{F_i}-h_{F_{i-1}}=\delta_i^2$. Omit flags with a zero offset. To a word of positive real numbers attach the real coefficient
\[
 P_V(d_1,\ldots,d_n)
   =\sum_{\text{flags with these successive gaps}}\delta_1\cdots\delta_n .
\]
We also use $P_V$ for the formal sum of these words of length $n$ with their nonzero coefficients. The signs account for projections that fall outside a face.

\begin{extension}[Complete flag data]\label{th:flag}
In fixed dimension the distance law and $P_V$ determine each other. For each squared facet distance $h$, the law determines the function
\[
                 u\longmapsto\sum_{F:\,h_F=h}W_F(u),\qquad u\ge0,
\]
where the sum runs over facets. For any two prescribed levels the law also determines the total clipped ridge volume, counting each facet--ridge incidence. In particular, it determines the total facet area at each distance in every dimension.
\end{extension}

\begin{proof}
For a $k$-face set
\[
 f_F(t)=t^k\int_F e^{-t^2\norm{x}^2}\dd x,\qquad t\ge0 .
\]
The divergence theorem within $F$ applied to $(x-a_F)e^{-t^2\norm{x}^2}$ yields
\[
 f_F'(t)+2h_Ft f_F(t)=\sum_{G\prec F}\delta_{FG} f_G(t).
\]
At a vertex $f_F(t)=e^{-h_Ft^2}$. Let $I_{\varnothing}=1$ and, with $dw$ denoting a letter $d$ followed by a word $w$, put
\[
 I_{dw}(t)=\int_0^t e^{-ds^2} I_w(s)\dd s .
\]
For positive dimension $f_F(0)=0$. Multiplying by the integrating factor $e^{h_Ft^2}$ and iterating gives
\begin{equation}\label{eq:gaussword}
                  f_V(t)=\sum_w P_V(w)I_w(t).
\end{equation}
Starting at any face gives the analogous expansion for $e^{h_Ft^2}f_F(t)$.

\paragraph{Independence of the iterated integrals.}
To distinguish words even with additive relations among letters, we adapt the differential independence argument of \cite{Deneuf}. Fix finitely many distinct positive letters. Let $K$ be the fraction field of finite sums of $a_\gamma(t)e^{-\gamma t^2}$ with $a_\gamma\in\mathbb C(t)$ and rates in the additive group generated by the letters. Exponentials of distinct rates are independent over $\mathbb C(t)$ since the least rate dominates along the positive real axis. The field is meromorphic, so its constants are precisely $\mathbb C$.

No nonzero constant linear combination of $e^{-dt^2}$ has a primitive in $K$. To see this, expand any field element formally by rate. Factor out the denominator's least-rate term and invert $1+S$ by a geometric series. The finitely many rates in $S$ are strictly positive, so the expansion has a lower bound on its rates and only finitely many terms in any bounded range, even if the rate group is dense.

Multiplication by the denominator proves uniqueness. Formal products and termwise differentiation are valid. At rate $d$ differentiation acts by $a'-2dt a$. A primitive would require $a'-2dt a=c$ in $\mathbb C(t)$ for some $d>0$ and nonzero constant $c$. At a finite pole the derivative has strictly higher pole order, while degree excludes polynomial solutions.

Suppose the $I_w$ satisfy a nontrivial $K$-linear relation. Minimize first the maximum word length, then the number of terms of that length. The maximum is positive since the empty word gives one. Normalize one leading coefficient to one and differentiate. Differentiating a word shortens it, so the normalized term disappears at the top length. By minimality every coefficient in the new relation vanishes.

In particular the leading coefficients of the original relation are constant. For each tail $w$ one letter shorter, the derivative of its coefficient must cancel the sum of the leading coefficients at $dw$ weighted by $e^{-dt^2}$. The primitive obstruction forces all these coefficients to vanish, a contradiction.

\paragraph{Inverting the face sums.}
The small-radius probability gives the covolume, hence $f_V$. Independence on the union of two alphabets in \eqref{eq:gaussword} recovers every word coefficient. Conversely, the coefficient of $t^n$ in $f_V$ gives the volume. Uniqueness of the Laplace transform for compactly supported measures then recovers the law.

To recover face sums, keep words beginning with $(d_1,\ldots,d_j)$, delete this prefix and evaluate the suffixes by $I$. This sums over the corresponding initial flags the quantities
\[
 (\delta_1\cdots\delta_j)e^{(d_1+\cdots+d_j)t^2}f_{F_j}(t).
\]
The first offset is positive since zero is interior, the second since the foot lies in the relative interior of each facet. For $j=1,2$ the factors are therefore known and common to all terms. Divide by them and by $t^{n-j}$ for $t>0$, then invert the Laplace transform. We use $j=2$ only for $n\ge2$. For large $u$ the facet sums give the full areas.
\end{proof}

\section{Universal recovery for orthogonal products}\label{sec:products}

\begin{extension}[Products of factors of dimension at most three]\label{th:product}
Two orthogonal sums of lattices of dimension at most three are isometric if their distance laws agree. The law determines the multiset of indecomposable factors, even when their number, dimensions and volumes are unknown.
\end{extension}

Factors may repeat and the total dimension is unrestricted. Both competitors must belong to this class. Here the simultaneous even lists of Theorems~\ref{th:even} and~\ref{th:scale} give universal recovery for $n\ge3$.

\subsection{Factorization of flag data}
For words $u,v$ let $u\star v$ sum all order-preserving interleavings with multiplicity. Partitioning the product of integration simplices by merged order gives $I_u I_v=I_{u\star v}$ by linear extension. Orthogonal sums have Cartesian product cells, so Fubini and Theorem~\ref{th:flag} give
\[
                 P_{V_1\times V_2}=P_{V_1}\star P_{V_2}.
\]
For any alphabet order Radford's theorem \cite[p.~589]{MRshuffle} identifies the real shuffle algebra with the polynomial algebra on Lyndon words, a unique factorization domain. We need only finite unions of alphabets. Comparing extreme word lengths in a product shows that factors of homogeneous elements are homogeneous.

To restrict possible linear factors, let $d$ denote a letter and $\partial_d$ delete an initial $d$, annihilating all other words. Since the first letter comes from exactly one factor, this is a locally nilpotent derivation for $\star$. For a nonzero element the largest $k$ for which $\partial_d^k$ acts nontrivially is additive under multiplication by Leibniz's rule in characteristic zero. Hence every letter in a linear factor starts some word of the product.

A line gives an irreducible linear polynomial. An indecomposable planar lattice has a strictly obtuse superbase and a hexagonal cell. Its elementary empty triangles are acute with angles $A\le B\le C$ and circumradius $R$. The side lengths and circumcenter give first gaps $R^2\sin^2\theta$ and second gaps $R^2\cos^2\theta$. All offsets are positive. Since $A+C>\pi/2$, the smallest second gap is below the smallest first gap. The coefficient array is therefore asymmetric, ruling out a shuffle of two linear factors.

\subsection{The three-dimensional factor}
For an indecomposable three-dimensional lattice with cell $V$, write $P_{hga}=P_V(h,g,a)$ and let $h_0$ be a quarter of the smallest nonzero squared lattice length. Every first gap is at least $h_0$. Reducibility of $P_V$ would force a linear factor $c$ and quadratic cofactor $Q$. Comparing the three positions of the lone letter gives
\begin{equation}\label{eq:antisym}
 P_{hga}-P_{gha}=(Q_{hg}-Q_{gh})c_a=0\qquad(0<a<h_0)
\end{equation}
by the deletion argument. We will contradict this symmetry by weighting the first two gaps antisymmetrically. The weights will cancel rectangular contributions and isolate triangles whose last gap is small enough for the identity to apply.

\paragraph{Planes perpendicular to edges.}
In the zonotope description of Lemma~\ref{lem:cuts}, Lemma~\ref{lem:missing} excludes trees and triangles with a pendant edge, which give orthogonal decompositions. This leaves the four-cycle and the complete graph with at most one edge removed. Each edge is parallel to some generator $d_i-d_j$ with $p_{ij}>0$. Each direction occurs by choosing a support functional perpendicular to that generator alone. The perpendicular plane $U$ is spanned by $b_r,b_s$ for the complementary indices. Extending them to a basis of $L$ shows they generate $L\cap U$. The planar superbase $b_r,b_s,-b_r-b_s$ has conorms
\[
                 p_{rs},\quad p_{ri}+p_{rj},\quad p_{si}+p_{sj}.
\]
The last two conorms are positive by minimum degree two. The planar cell is rectangular for $p_{rs}=0$ and hexagonal otherwise. In the latter case we call the plane \emph{triangular}, referring to its empty triangles. The triangular planes have common intersection $\{0\}$. Indeed, the pairs $ij$ with $p_{ij},p_{rs}>0$ include a spanning cycle, and membership in the corresponding planes forces all four coefficients of $\sum t_i b_i$ to agree.

An interior point of a cell edge projects to a planar Voronoi vertex in $U$. Its nearest sites include zero and two independent active normals perpendicular to the edge. All nearest sites lie in $L\cap U$ since the equalities hold throughout the edge. The planar nearest sites form a rectangle or an acute triangle at the planar covering radius $R$. Indeed, for an obtuse planar superbase $u,v,-u-v$ the diagonal $u+v$ divides the basis parallelogram into triangles with sides $\norm u,\norm v,\norm{u+v}$. They are acute for positive conorms and right in the rectangular case. Their circumdisks are empty by the planar Voronoi inequalities, with the fourth corner also nearest exactly in the right case. These triangles tile the plane, giving the asserted covering radius.

Group origin-cell edges by translations in $L$. Translating a representative by the negatives of its nearest sites gives exactly the class members incident with the origin cell. They are distinct since a bounded segment admits no nontrivial translation symmetry.

In a transverse section, adjacent corners of the nearest-site polygon give common walls since infinitesimal displacements compare the sites' linear functionals. Each side thus gives two facet incidences, one per end. Corresponding endpoints of translated edges have equal signed last offsets since translations lie in $U$. For a triangular side opposite $\theta$ the first two gaps are
\[
                h=R^2\sin^2\theta,\qquad g=R^2\cos^2\theta .
\]
The first is one quarter of the side length squared, and their sum is the squared distance to the edge line. In the rectangular case the two types of sides exchange $h$ and $g$, with equal multiplicities.

\paragraph{An antisymmetric weight.}
Fix $R$ and take a function $\phi(h,g)=-\phi(g,h)$ on positive pairs with $h+g=R^2$. For a fixed last gap $a>0$ consider
\[
          \sum_{h+g=R^2}\frac{\phi(h,g)}{\sqrt{hg}}P_{hga},
\]
summing over the finite support and its transposes. By \eqref{eq:antisym} this sum must vanish for $a<h_0$. We seek a weight that makes it strictly positive for some such gap.

Rectangles cancel in pairs. In each triangular edge class an endpoint of squared last offset $a$ contributes twice its signed last offset times the sum of $\phi$ over the three sides. We choose $\phi$ so that this side sum is positive for every triangular plane omitting a shortest vector of $L$ and zero otherwise.

For $\theta=\arcsin(\sqrt h/R)$ the initial choice $\phi=4\theta/\pi-1$ is antisymmetric and sums to one on each triangle. Let $s$ be the dimension of the span of all shortest vectors.
\begin{itemize}
\item For $s=3$ use the initial choice.
\item For $s=2$ there is at most one plane containing all shortest vectors. If it occurs as a triangular plane at this $R$, let $k\ge2$ be its number of shortest sides. Subtract
$(\mathbf1_{h=h_0}-\mathbf1_{g=h_0})/k$
from the initial choice. All shortest vectors in a triangular plane are represented by sides up to sign, by the planar superbase description. There cannot be two complementary side angles in an acute triangle. Here $R^2\ne2h_0$, since two angles of $\pi/4$ would force a right angle. Thus the designated plane has sum zero and any other has positive sum, since it has at most one shortest side. If there is no designated plane leave the initial choice unchanged.
\item For $s=1$ and $R^2\ne2h_0$ make the same subtraction with $k=1$. A triangle containing the shortest direction as a shortest side has no complementary angle, and its sum becomes zero. When $R^2=2h_0$, all angles are at least $\pi/4$. Use $\phi=\sin(8(\theta-\pi/4))$ instead. For the three angles $\theta_i$ the sum equals
$4\prod_i\sin(4(\theta_i-\pi/4))$,
since $\sum_i(\theta_i-\pi/4)=\pi/4$. It is positive exactly when no angle is $\pi/4$, as required.
\end{itemize}

\paragraph{The last offset.}
Since the triangular planes intersect only at zero, some triangular plane omits a shortest vector. Fix its radius $R$ and the weight above. For each plane with positive side sum let $H$ be the spacing of layers of $L$ parallel to $U$. A shortest vector outside $U$ gives $H\le2\sqrt{h_0}$. Equality would make this vector perpendicular to $U$ and a generator of the quotient by $L\cap U$. The resulting orthogonal decomposition is impossible.

At signed height $t$ above $U$, an edge point has squared distance $R^2+t^2$ to zero. By the planar covering radius, the adjacent layer on the same side contains a site within squared distance $R^2+(|t|-H)^2$. Thus $|t|\le H/2<\sqrt{h_0}$, including at the endpoints.

Among the edges at this $R$ with positive side sum choose the largest squared endpoint height $a$. It is positive because the edges have positive length. At every endpoint attaining the maximum, the signed last offset is positive since the other endpoint lies no farther from height zero. Thus all surviving contributions have the same sign. The sum is positive at $a<h_0$, contradicting \eqref{eq:antisym} and proving irreducibility in dimension three.

\begin{proof}[Proof of Theorem~\ref{th:product}]
Decompose both lattices into orthogonally indecomposable factors. Unique factorization matches their flag polynomials, with multiplicity, up to order and nonzero scalars. Matched factors have the same dimension $k$ by word length. The scalars are fixed by
\[
 \lim_{t\to\infty} f_F(t)=\int_{\R^k}e^{-\norm{x}^2}\dd x=\pi^{k/2}
\]
for a full factor cell $F$, by dilation about the interior point zero. Thus matched factors have identical distance laws by Theorem~\ref{th:flag}. In dimension one the law gives length. In dimension two it gives area, so Theorem~\ref{th:plane} applies. In dimension three use Theorem~\ref{th:three}. Taking orthogonal sums proves the claim.
\end{proof}
\section{Explicit moment lists for all flat three-tori}\label{sec:ordertest}

Write $\mu_p$ for the $p$th moment of the distance between two independent uniform points of a flat torus. Thus, for a cell $V$ of volume $c$,
$\mu_p=c^{-1}\int_V\norm{x}^p\dd x$.
Theorem~\ref{th:sequence} selects short lists by testing candidate orders. The following two lists require no search.

\begin{theorem}\label{thm:explicitorders}
Each of the following lists of distance moments determines every three-dimensional Euclidean lattice up to isometry, including its covolume.
\begin{enumerate}
\item The first $240$ even orders $2,4,\ldots,480$.
\item For any real $p_0>0$, the $254$ orders $p_0+2j$, $0\le j\le253$.
\end{enumerate}
\end{theorem}

We convert successive moment equalities into decay of a Cauchy transform at infinity. Each equality gives one more power of decay. Clearing the facet poles leaves at most one integral per edge direction. A differential equation for these integrals bounds how fast a nonzero transform can decay. Both lists exceed that bound.

\subsection{Reduction to edge directions}

For two lattices put $D(u)=\Pr(X_1\le u)-\Pr(X_2\le u)$, where $X_i$ is the squared distance on the corresponding torus. Set
\[
 G=3D-2uD',\qquad F=G''
\]
in the distributional sense on $u>0$. Both $G$ and $F$ vanish near zero and infinity. Indeed, each distribution function is proportional to $u^{3/2}$ near zero and equals one for large arguments.

Write $h$, $g$, $v$ for the squared distances from zero to a facet plane, an edge line and a vertex, respectively. Let $\mathcal H$ and $\mathcal V$ collect the distinct facet and vertex levels across both cells, and put $m=|\mathcal H|$, $b=|\mathcal V|$.

\begin{lemma}\label{lem:ordersource}
We have $m\le14$ and $b\le6$. The finite signed measure $F$ consists of atoms supported on $\mathcal H$ and a density of the form
\[
 \sum_{i=1}^{r_0}
 \left(\sum_{h\in\mathcal H_i}\frac{c_{ih}}{u-h}\right)
 \sum_{\substack{v\in\mathcal V\\v>g_i}}
 d_{iv}\,\frac{\mathbf1_{(g_i,v)}(u)}{\sqrt{u-g_i}},
 \qquad r_0\le12,\quad
 \mathcal H_i\subseteq\{h\in\mathcal H:h<g_i\}.
\]
A summand is zero outside its indicated support. The coefficients are real and the $g_i$ may repeat.
\end{lemma}

\begin{proof}
\emph{Counting levels.}
By Sections~\ref{sec:allthree}, \ref{sec:jets} and~\ref{sec:products}, each cell is a zonotope with at most six generator directions and seven opposite facet pairs. For strictly positive conorms its $24$ vertices correspond to permutations of the four superbase vectors. Cyclic shifts translate the nearest-site tetrahedron and reversal negates it up to translation. Hence the $24$ squared vertex lengths take at most three values.

The bound persists when conorms vanish. Perturb them to positive values and choose a linear functional exposing each limiting vertex uniquely. As the zonotopes converge, the vertices maximizing each functional converge to its exposed vertex. Four distinct limiting levels would remain distinct after a small perturbation.

\emph{Atoms and density.}
For a cell with unnormalized clipped volume $W(u)$, the face divergence identity gives
$3W-2uW'=\sum_A\sqrt{h_A}W_A$,
where $A$ runs over facets and $W_A$ is the area clipped by the ball of squared radius $u$. At $h_A$ the area derivative jumps by $\pi$. Above $h_A$ it equals half the angular measure of the portion of the circle in the polygon and is continuous. Away from the face levels, each incidence of $A$ with an edge $E$ contributes the following term to the second derivative of the sum
\[
 -\frac{\sqrt{h_A(g_E-h_A)}}{4(u-h_A)\sqrt{u-g_E}}\,m_E(u)
 \qquad (u>g_E),
\]
and contributes zero below $g_E$. Here $m_E(u)$ counts points on $E$ of squared norm $u$. The formula follows from \eqref{eq:partial}. The singularities are locally integrable, so only the facet jumps supply atoms. We have $h_A<g_E$ because the foot lies in the relative interior of the facet.

\emph{Grouping parallel edges.}
Within a cell, $m_E$ depends only on the edge direction. Project a relative interior point of $E$ onto the perpendicular plane $U$. Two independent active site vectors lie in $U$ and all planar inequalities hold, so the projection is a vertex of the planar cell for $L\cap U$. For generator $ij$, the complementary superbase vectors span $U$ and generate $L\cap U$.

All vertices of a planar lattice cell are equivalent under lattice translations and negation. This follows by dividing a basis parallelogram along its obtuse-superbase diagonal into two centrally opposite empty triangles, or directly for a rectangle.

A translation between such vertices matches their planar nearest sites. Since zero is nearest to the second vertex, the translation subtracts a nearest site of the first. That site ties with zero along the whole segment of the origin cell above the first vertex. Thus translation maps that segment into the segment above the second vertex. The inverse translation gives equality. Negation also preserves the cell. These maps preserve height up to sign, and the planar vertices have equal norm.

On the edge line the squared norm is $g_i+t^2$ at signed height $t$. Splitting at zero if needed expresses $m_E$, up to endpoint values, as a linear combination of the indicators $\mathbf1_{(g_i,v)}$ for the two endpoint levels. Each edge lies in two facets. Let $\mathcal H_i$ collect their levels over all parallel edges of direction $i$ in the cell. Summing the incidence coefficients with their signs and probability normalizations gives the formula.
\end{proof}

For every real $s>1$, integration by parts gives
\begin{equation}\label{eq:ordertransfer}
 \int u^s\,\dd F(u)
 =s(s-1)(2s+1)\int u^{s-2}D(u)\dd u
 =-s(2s+1)(\mu_{2s-2}^{(1)}-\mu_{2s-2}^{(2)}).
\end{equation}
Two moments vanish automatically, $\int\dd F=\int u\dd F=0$. To recover the law it suffices to prove $F=0$. Compact support then forces $G=0$, hence $(D/u^{3/2})'=-G/(2u^{5/2})$ vanishes. Since the quotient is zero near infinity, $D=0$.

\subsection{A bound on vanishing at infinity}

For $a=0$ or $a>1$ let
\[
 T_a(x)=\int\frac{u^a}{x-u}\,\dd F(u),\qquad
 P(x)=\prod_{h\in\mathcal H}(x-h),\qquad A(x)=P(x)T_a(x),
\]
initially for $x$ larger than the support and all face levels. Write $d=m-1$. Partial fractions in Lemma~\ref{lem:ordersource} give
\begin{equation}\label{eq:ordercauchy}
 A(x)=P_0(x)+\sum_{i=1}^r P_i(x)J_i(x),\qquad
 J_i(x)=\sum_{v>g_i} e_{iv}\int_{g_i}^v
 \frac{u^a}{(x-u)\sqrt{u-g_i}}\dd u ,
\end{equation}
where $v\in\mathcal V$, $r\le12$ and all polynomial degrees are at most $d$. Indeed
$1/((u-h)(x-u))=(1/(u-h)+1/(x-u))/(x-h)$.
For each distinct level $g_i$, choose a basis among the corresponding polynomials $P_i$ and absorb the change of coefficients into the integrals $J_i$. The functions
$f_i(x)=P_i(x)/\sqrt{x-g_i}$
are linearly independent over the constants. Indeed, continuation around a single $g_i$ reverses only the signs of its group. Subtracting the continued relation isolates that group, whose members are independent by construction.

\begin{lemma}\label{lem:orderjet}
If the first $K$ moments of $u^a\dd F$, starting at degree zero, vanish, then $F=0$ provided
\[
 K>(r+1)d+r\bigl(b+\mathbf1_{\{a>1\}}\bigr).
\]
\end{lemma}
\begin{proof}
We use a Wronskian to remove the square-root singularities at the edge levels. The resulting rational function has so few possible poles that the assumed decay forces it to vanish. A second Wronskian argument then rules out a nonzero solution of the homogeneous equation.

\emph{Degree of the differential operator.}
The convergent expansion of the Cauchy kernel gives $A=O(x^{d-K})$ at infinity. If $r=0$, this forces the polynomial $A$ to vanish. Otherwise define
\[
 \mathcal L[B]=
  \left(\prod_{i=1}^r(x-g_i)^{r+1/2}\right)
  \operatorname{Wr}(f_1,\ldots,f_r,B)
 =\sum_{j=0}^r a_j(x)B^{(j)}(x).
\]
The rows of the Wronskian correspond to successive derivatives. Multiplying column $i$ by the indicated factor gives polynomial entries. More precisely,
\begin{equation}\label{eq:orderdeg}
 \deg a_j\le rd+j.
\end{equation}
Before scaling, use invertible constant column operations on the $f_i$. Each has a convergent series in $1/x$ times $x^{d-1/2}$. Echelon form gives distinct leading exponents with sum at most $r(d-1/2)-\binom r2$. In the cofactor for $a_j$ the derivative orders sum to $\binom{r+1}2-j$. Adding $r(r+1/2)$ from the prefactor gives \eqref{eq:orderdeg}. The Vandermonde determinant of the leading exponents also shows that the Wronskian is nonzero.

\emph{An equation for each integral.}
For one integral $J$ in \eqref{eq:ordercauchy}, put $g=g_i$ and $w(u)=u^a/\sqrt{u-g}$. Integrating the derivative of $u(u-g)w(u)/(x-u)$ gives
\[
 J'+\left(\frac{1}{2(x-g)}-\frac a x\right)J
 =
 -\frac{(a+1/2)\int_g^v w(u)\dd u+v^{a+1}\sqrt{v-g}/(x-v)}
 {x(x-g)}.
\]
When $a=0$ the right side simplifies to $-\sqrt{v-g}/((x-g)(x-v))$, with no pole at zero. Denote the corresponding linear combination of right sides by $R_i$. Thus
\[
 (x^{-a}\sqrt{x-g_i}J_i)'=x^{-a}\sqrt{x-g_i}R_i.
\]
\emph{Cancellation of the edge poles.}
We claim that $B=x^a\mathcal L[x^{-a}A]$ is rational and has poles of order at most $r$ only at levels in $\mathcal V$ and, for $a>1$, possibly at zero.

In the last Wronskian column, apply the product rule to $x^{-a}P_iJ_i=f_i(x^{-a}\sqrt{x-g_i}J_i)$. The terms in which all derivatives fall on $f_i$ give a duplicate column. In row $j$, multiplication by the outer factor $x^a$ makes all remaining terms rational, with denominator dividing
\[
 (x-g_i)^j x^{j\mathbf1_{\{a>1\}}}
 \prod_{v\in\mathcal V,\ v>g_i}(x-v)^j .
\]
At $g_i$ the function $R_i$ has at most a simple pole. On a local branch, $x^{-a}\sqrt{x-g_i}R_i$ is therefore $(x-g_i)^{-1/2}$ times a holomorphic function. Termwise integration expresses $J_i$ as a constant multiple of $x^a/\sqrt{x-g_i}$ plus a holomorphic function. The singular term gives a duplicate column. The remaining last column is holomorphic, and the prefactor clears the singularities at $g_i$ in the first $r$ columns.

This cancellation applies to each $i$ separately. If another direction has an endpoint at $g_i$, its vertex pole may remain. The polynomial term $P_0$ can introduce a pole only at zero.

By \eqref{eq:orderdeg}, $B=O(x^{(r+1)d-K})$ at infinity. By the assumed moment count, clearing the remaining poles leaves a polynomial tending to zero. Hence $B=0$.

\emph{Excluding a nonzero homogeneous solution.}
Near infinity the differential equation expresses $x^{-a}A$ as a constant combination of the $f_i$. If nonzero, $x^{-a}A$ could replace one $f_i$ in the $r$-column Wronskian, multiplying it by a nonzero constant. Before replacement, scaling by $\prod_i(x-g_i)^{r-1/2}$ gives a nonzero polynomial. After replacement, put the other $r-1$ columns in echelon form at infinity. The same scaled determinant is then
\[
 O\left(x^{\,r(r-1/2)+(r-1)(d-1/2)-\binom{r-1}2+d-K-a-\binom r2}\right)
 =
 O\left(x^{rd+r-1/2-K-a}\right).
\]
Since $b\ge1$, this tends to zero, a contradiction. Thus $A=0$. All moments of the compactly supported signed measure $u^a\dd F$ vanish. Polynomial approximation and the separation of the support from zero give $F=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:explicitorders}]
For the first list take $a=0$. The two automatic zeros at degrees zero and one together with \eqref{eq:ordertransfer} give $K=242>13\cdot13+12\cdot6$. For the second take $a=1+p_0/2$, giving $K=254>13\cdot13+12\cdot7$. In either case Lemma~\ref{lem:orderjet} forces the signed measure to vanish, hence $D=0$. Theorem~\ref{th:three} gives isometry.
\end{proof}

\subsection{Separating the critical levels}\label{sub:generic}
Section~\ref{sec:order2} first treats pairs of cells with distinct levels. We show that such pairs are dense. Before volume normalization the linear equations for the projected feet express each squared level as a rational function of the positive conorms. Take the weights $(p_{01},p_{02},p_{03},p_{12},p_{13},p_{23})=(1,2,4,5,8,10)$. For a list of independent tight site vectors with Gram matrix $M$, four times the squared level is $\ell^TM^{-1}\ell$, where $\ell$ is the diagonal of $M$. This gives the three lists of fourfold levels
\[
 \begin{array}{ll}
 \text{facets}&7,\ 14,\ 17,\ 19,\ 20,\ 21,\ 22,\\
 \text{edges}&1862/97,\ 476/23,\ 539/23,\ 1666/71,\ 1540/61,\ 3553/137,\\
 \text{vertices}&6076/233,\ 18308/699,\ 5996/233 .
 \end{array}
\]
For the edges use $b_r,b_r+b_s$ in lexicographic order of $rs$. For the vertices use the initial sums in cyclic orders $0123,0132,0213$. All sixteen levels are distinct.

Thus ties within a cell lie in proper algebraic subsets. To exclude persistent ties between cells of prescribed volumes, vary one weight while fixing the other positive weights. The Gram matrix changes by a rank-one term, so its determinant is affine and nonconstant. Its cube root cannot be a rational function of the varying weight, whereas the unnormalized level is rational. Thus every normalized level varies, and pairs with distinct levels are dense.
\section{Arbitrary moment orders in dimension three}\label{sec:order2}

Retain the notation $\mu_p$ for the probability moment of distance on a flat three-torus. Set $\Phi_L(p)=(\mu_p(L)-1)/p$ and extend through $p=0$. The extension is real analytic for $p>-3$ because the density near zero is proportional to the square of the distance.

\begin{theorem}\label{th:order2}
For two nonisometric three-dimensional lattices the difference of their functions $\Phi$ has at most $731$ zeros on $(-3,\infty)$ counted with multiplicity. For equal covolumes the bound is $730$. In particular any $732$ distinct positive moment orders suffice for universal recovery at unknown volume, and any $731$ at prescribed volume. The same counts hold for the initial positive integer moments of log distance.
\end{theorem}

For arbitrary orders we count sign changes. At edge levels new terms enter, and at vertex levels coefficients change. We bound the increase in sign variations at each transition.

\subsection{Sign variations across transitions}

The number of \emph{sign pieces} is the maximum length of an alternating sequence of nonzero values at increasing arguments. We ignore a prescribed finite set of exceptional points and gaps of zeros. The zero function has no sign pieces. For a signed measure we use the sign of the mass at each specified atom and the sign of the density elsewhere.

For a positive integer $m$ use a block of $m$ functions at each distinct real level $g$,
\[
                   (u-g)^{j-1/2},\qquad 0\le j<m .
\]
Each block is active to the right of $g$. Between successive levels concatenate the active blocks in any order, with powers decreasing within each block. All initial Wronskians are nonzero. Indeed, for distinct $g_i$ the Wronskian of $(u-g_i)^{m-3/2}$ is a nonzero constant times the product of these powers and the Vandermonde in $(u-g_i)^{-1}$. Divide by the parameter Vandermondes within blocks and coalesce the parameters. This gives successive derivatives in $g$ with nonzero Wronskian, including for a final partial block.

Write the resulting functions as $f_1,\ldots,f_N$ and change their individual signs in sequence so that $W_j=\operatorname{Wr}(f_1,\ldots,f_j)>0$ for each $j$, with $W_0=1$. For any output $y$ in their span, form
\[
 D_j y=\frac{\operatorname{Wr}(f_1,\ldots,f_j,y)}{W_{j+1}},
 \qquad 0\le j<N .
\]
Differentiating the quotient and expanding the Wronskian minors gives
\[
 (D_jy)'=\frac{W_jW_{j+2}}{W_{j+1}^2}\,D_{j+1}y\qquad (0\le j<N-1),
\]
and $D_{N-1}y$ is constant. Let $V$ count the sign variations in the sequence of $D_jy$ at a point where none vanish. Each sign change of $y$ decreases $V$ by at least one as $u$ increases.

Consider a string of consecutive entries that vanish together. Just to the right, integration with positive factors gives each entry the sign of the first nonzero entry following the string. Just to the left, the signs alternate backwards from that entry. The preceding entry can offset at most one lost variation. A string starting at $D_0$ has no such offset. Thus $V$ never increases while the coefficients stay fixed. We justify generic nonvanishing below.

\begin{lemma}\label{lem:order2budget}
Start with $r\ge1$ blocks. Until the next reset of the derivative sequence, the number of sign pieces of a piecewise output is bounded by $mr$ plus the following charges.
\begin{enumerate}
\item At a new level $g$, prepend its block and add any combination of that block to the old output. Charge $2m$.
\item At a regular point, change coefficients only in the first $k$ columns. Charge $2\lceil k/2\rceil$.
\end{enumerate}
At each reset we may reorder the blocks and start a new count.
\end{lemma}

\begin{proof}
Initially $N=mr$, so the bound counts the first piece and at most $N-1$ variations. At a transition we must account for any increase in $V$ and for a possible change of sign across the transition.

\emph{Changes at regular points.}
The signs from $D_k$ onwards stay fixed since those rows annihilate the modified columns. If a suffix survives, the increase in variations plus the sign change at the transition is even and at most $k+1$. Indeed, follow the first sequence of signs to the common suffix, return along the second sequence, and close the walk by the step between the two leading signs. A closed walk has an even number of sign changes. When $k=N$, the increase plus that step is at most $k$. This proves the second charge.

\emph{Insertion of a new block.}
Put $s=u-g$ and let $\beta$ run over the new exponents $-1/2,1/2,\ldots,m-3/2$. For $j\ge0$ the leading term of the Wronskian of the $m$ new columns followed by $j$ old analytic columns is the Wronskian of the new columns times
\[
 s^{-mj}\,\operatorname{Wr}(\text{old columns})(g)
 \,\prod_{q=0}^{j-1}\prod_\beta(q-\beta),
\]
provided the old Wronskian at $g$ is nonzero. Expand the old columns in Taylor series. The smallest total degree uses powers $0,\ldots,j-1$, and the Vandermonde for these powers cancels the Taylor factorials. The remaining cross factors give the displayed product.

Use the old signed basis and normalize the new block to have positive initial Wronskians. To normalize the subsequent initial Wronskians, multiply old column $j+1$ by
\[
       \epsilon_j=\operatorname{sign}\prod_\beta(j-\beta)
                    =(-1)^{\max(0,m-1-j)}.
\]
Row $D_{m+j}$ annihilates the new terms. Repeating the expansion with the old output as last column shows that the sign just to the right is $\epsilon_j$ times the sign of $D_jy$ just to the left. The multipliers change sign at most $m-1$ times, so the suffix gains at most $m-1$ variations. The first $m$ positions add at most $m$ more. A possible sign change at the insertion brings the bound to $2m$.

\emph{Vanishing entries.}
Fix finitely many strict sign witnesses away from the transitions. Perturb the initial, entering and modified coefficients generically, preserving these witnesses. At each stage the coefficients can vary freely. Requiring nonzero old Wronskians with the output column at regular changes and just before insertions excludes only finitely many proper linear subspaces. Also take the last coefficient on each interval nonzero. Near each insertion the functions have convergent half-integer power expansions with at most finite pole orders. Hence every nonzero row has definite one-sided signs. The bound for the perturbed coefficients therefore applies to the original witnesses.
\end{proof}

\subsection{Application to the edge and vertex levels}

\begin{proof}[Proof of Theorem~\ref{th:order2}]
\emph{Geometry of the changes.}
Let $D(u)$ denote the difference of the distribution functions of squared distance. As before, put $G=3D-2uD'$ and $F=G''$ on $u>0$. Both $G$ and $F$ vanish near zero and infinity. We use Lemma~\ref{lem:ordersource} first for two strictly obtuse superbases whose levels are distinct except for repetitions forced by symmetry and translation. Together the two cells have 14 facet levels $h$, 12 edge-line levels $g_i$ and six vertex levels $v_1<\cdots<v_6$, all squared distances to the corresponding affine hulls. The measure $F$ has atoms at facet levels and density
\[
 \sum_{i:\,g_i<u}\frac{n_i(u)}{\sqrt{u-g_i}}
          \sum_{h\in H_i}\frac{c_{ih}}{u-h}.
\]
Here $n_i(u)$ counts points of squared norm $u$ on a representative edge. Parallel edges in a cell have the same radial profile by planar translation and inversion. Differentiating the clipped facet areas twice shows that each cell contributes atoms of one sign and density of the opposite sign.

The set $H_i$ collects facet levels over all parallel edges. A cut contains direction $ab$ precisely when it keeps $a,b$ together. Writing $c,d$ for the remaining labels, the possibilities up to complementation are the singletons $c,d$ and the pair $ab$. All occur because the conorms are positive and each such facet has a generating segment in this direction. Thus a single edge lies in two facets, but its parallel family accounts for three distinct facet levels below $g_i$.

The three vertex levels of each cell correspond to cyclic orders of the four labels modulo reversal. Each of the six edge directions joins the two levels whose cycles place its labels side by side. Thus each vertex event changes four direction coefficients, and at least four edge-line levels precede $v_1$.

At the second vertex event in a cell, the two directions joining its first two levels cease to contribute. The remaining four directions form a cycle. Its sides use at most four singleton cuts and two pair cuts, hence at most six facet levels.

\emph{Clearing the facet denominators.}
On an interval involving at most $m$ specified facet levels, multiply the density by the product of $u-h$ over these levels. Each direction contributes one block of Lemma~\ref{lem:order2budget}, since the numerator has degree at most $m-1$. Insert the block at $g_i$, possibly with zero coefficient. Thereafter only vertex events can change its coefficients.

Restoring the signs and atoms costs at most one sign piece per included facet level. Start with alternating witnesses for the original measure. At each $h$, delete any witness at $h$ and flip all signs on one side. If the atom was used, its neighbors had equal signs and now alternate. Otherwise at most one alternation is lost. Inspecting adjacent signs gives the same bound for any sign string, so the operation can be repeated. Levels outside the interval contribute only constant signs.

\emph{Counting in four intervals.}
Let $r,p,q,k$ count the edge-line levels before $v_1$, between $v_1,v_2$, between $v_2,v_3$ and after $v_3$, respectively. Thus $r+p+q+k=12$. Write $g_*$ for the second smallest line level. Restarting the count at $g_*$, $v_1$ and $v_3$ lets us reorder the blocks and omit expired directions. We count the atoms in the first interval immediately and add the others at the end.

\begin{enumerate}
\item Before $g_*$ the density has at most one sign. With $h_0$ atoms there are at most $1+h_0+4$ sign pieces. Each atom before the first line level adds at most one. Between the first two line levels only atoms from the first contributing cell can oppose the density. At most four remain, since three of its seven facet levels precede its first line level. Each can add one extra piece.
\item From $g_*$ to $v_1$ use $m=14$, starting with two blocks and inserting $r-2$ more. The scaled density costs at most
\[
                          28+28(r-2)=28r-28 .
\]
\item Between $v_1$ and $v_3$ start with $r$ blocks and $m=14$. Put the existing directions affected at $v_2$ first. After $p$ insertions, the columns changing at $v_2$ lie among the first $14(4+p)$, or all columns if fewer. Thus the regular change costs at most $14(4+p)$, giving a bound of
\[
                   14r+28(p+q)+14(4+p).
\]
\item After $v_3$ at least one cell has passed its second vertex event. If either cell is exhausted, the remaining density has only one sign. Otherwise discard the two expired directions of the cell past its second event and work up to $v_5$ with $m=13$. There are at most $10-k$ initial directions and at most $k$ insertions. Again place the directions affected at $v_4$ first among the initial blocks. The charge at $v_4$ is at most $2\lceil 13(4+k)/2\rceil\le52+14k$. The total up to $v_5$ is at most
\[
                 13(10-k)+26k+52+14k=182+27k.
\]
Beyond $v_5$ the remaining density has only one sign.
\end{enumerate}

The second and third intervals use all 14 factors. In the fourth we may omit the pair cut corresponding to the two expired directions. Its level precedes both of their edge-line levels, so it contributes no later atom. After $v_5$ neither cell has any remaining atom, since every line level in a cell precedes its second vertex level.

If one cell is already exhausted at $v_3$, the other may still contribute atoms. The entire tail then has at most $1+2\cdot14$ pieces, less than the bound for the fourth interval alone.

Adding $14-h_0$ for the remaining atoms, we obtain at most
\[
\begin{aligned}
 &(1+h_0+4)+(28r-28)+14r+28(p+q)+14(4+p)\\
 &\hspace{25mm}{}+182+27k+1+14-h_0\\
 &\qquad=230+42(r+p)+28q+27k\le734
\end{aligned}
\]
sign pieces of $F$. In particular $F$ has at most $733$ sign changes.

\emph{Integrating the sign bound.}
Both $G$ and $G'$ vanish near both ends. Each integration removes at least one sign change if the primitive is nonzero, leaving at most $731$ for $G$. Indeed, append zeros at both ends of an alternating sequence of witnesses for the primitive. The integrals of its derivative over the successive intervals alternate in sign, giving one more sign piece than the primitive. The same argument applies to a measure derivative by choosing witnesses at continuity points. Now
\[
                    (D/u^{3/2})'=-G/(2u^{5/2}).
\]
The quotient vanishes near infinity, so $D$ has at most $731$ sign changes. Equal covolumes give one more endpoint condition. The quotient then also vanishes near zero, reducing the bound to $730$.

This argument extends to every pair. The required separation of levels holds on a dense set of pairs even at prescribed volumes (Section~\ref{sub:generic}). By pointwise convergence, any finite set of strict sign witnesses for the limiting difference persists along all sufficiently close approximants.

\emph{From sign changes to zeros.}
To transfer the sign bound to moment functions, suppose the lattices are nonisometric. Then $D$ is nonzero by Theorem~\ref{th:three}. Integration by parts gives
\[
 \Phi_{L_1}(p)-\Phi_{L_2}(p)
          =-\frac12\int_0^\infty u^{p/2-1}D(u)\,\mathrm du .
\]
Suppose $D$ changes sign $s$ times but the difference has $s+1$ zeros counted with multiplicity. Choose the corresponding tests $u^{p/2-1}(\log u)^j$, starting at derivative order zero for each exponent.

By the argument in Theorem~\ref{th:propertests}(iii), a nontrivial combination of these tests has at most $s$ positive zeros counted with multiplicity. Imposing zeros at the $s$ separating points of $D$ gives a nonzero solution with simple zeros there and no others. Its integral against $D$ has strict sign, a contradiction. Expanding $\Phi_L$ at zero gives the claim for log moments.
\end{proof}
\addtocontents{toc}{\protect\addvspace{.8em}}
\section{Further questions}\label{sec:questions}

\noindent\textit{Small powers.}
Do the first $N$ even orders $2,4,\ldots,2N$ determine almost every lattice of known covolume in every dimension? For three-tori of fixed volume, the first five even moments together with any sufficiently large even order suffice almost everywhere (Theorem~\ref{th:initial}). Can we take the sixth order to be $12$? In the plane, which nonintegral pairs $\tau<f<g$ give injectivity in Theorem~\ref{th:class}?

\smallskip
\noindent\textit{Universal recovery.}
How many fixed orders determine every three-torus? The count lies between six and eleven at known volume and between seven and twelve at unknown volume. Can fixed orders attain the adaptive bounds of Theorem~\ref{th:adaptive}?

In higher dimensions, does the radial law determine every lattice? Theorem~\ref{th:product} proves this for orthogonal sums of factors of dimension at most three, with competitors restricted to the same class. Is the flag polynomial of every orthogonally indecomposable lattice irreducible in the shuffle algebra?

\smallskip
\noindent\textit{Conditioning and sampling.}
Theorems~\ref{th:stability} and~\ref{th:bcc} give sharp exponents near $A_3^*$. Which other shapes govern the uniform exponent in Corollary~\ref{cor:3stable}? How fast can the failure probability in Theorem~\ref{th:even}(iii) decay? How sensitive is recovery to sampling error?

\smallskip
\noindent\textit{Unordered data.}
In dimension three, can two moments ever suffice given the covolume and unordered vonorms? Corollary~\ref{cor:persistence} rules out neighborhoods of three pairs of orders. Does the $1/4$ bound for the data of Theorem~\ref{th:hybrid} extend to compact sets on which the partition of the seven values varies?

\subsection*{Computational verification}
\begingroup\small
For Sections~\ref{sec:seven}--\ref{sec:sharp}, \texttt{certify\_moments.py} and \texttt{certify\_six.py} derive the moment polynomials and verify elimination and existence by rational arithmetic and outward rounding. The scripts \texttt{check\_deletions.py}, \texttt{check\_cells.py} and \texttt{check\_pairs.py} check the deletion bounds and the integral example.

For Theorem~\ref{th:stability}, \texttt{check\_split\_identities.py} verifies the matching identities, orbit sizes, $3\tau$ discrepancy over all $168$ binary isomorphisms, optimal class matching, both Gram comparisons, the cubic for $\lambda$ and the sharp distortion inequalities.

The scripts \texttt{verify\_geometry.py}, \texttt{planar\_certificates.py} and \texttt{bcc\_certificate.py} check the examples, planar inequalities and Taylor ranks. Direct integration in \texttt{bcc\_independent\_review.py} independently confirms the ranks. The other scripts check face counts and test lengths.
\par\endgroup

\subsection*{AI disclosure}
The author used ChatGPT (OpenAI) to formulate and refine results, develop and check proofs, explore examples and counterexamples, write verification code, review the literature, and draft and edit the paper. The author is responsible for the mathematical claims, computations and references.

\begingroup
\small
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \originalbibliography{#1}%
  \raggedright
  \interlinepenalty=10000
  \setlength{\itemsep}{3pt}%
  \setlength{\parskip}{0pt}%
}
\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\newcommand{\etalchar}[1]{$^{#1}$}

\endgroup
\end{document}